\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\input{umsa.fd}
\input{umsb.fd}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\usepackage{microtype,booktabs,graphicx,array,enumitem,needspace,placeins}
\usepackage[dvipsnames]{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{hyperref}
\usepackage{bookmark}
\hypersetup{colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
pdftitle={Sharp inequalities and stability for real profiles on arithmetic progressions},
pdfauthor={Brice Pouly}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\dist}{dist}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\setlist{topsep=4pt,itemsep=2pt}
\title{Sharp inequalities and stability for real profiles\\on arithmetic progressions}
\author{Brice Pouly}
\date{}

\ifdefined\XeTeXrevision
  \input{ot1lmr.fd}
  \DeclareFontShape{OT1}{lmr}{bx}{n}{<->rm-lmbx10}{}
\fi
\begin{document}
\maketitle
\begin{abstract}
Real bounded observables obey extremal laws that differ from those of complex polynomial phases.
We prove that a centred real observable on a totally ergodic system satisfies
$\|F\|_{U^3}^{8}\leq 1/3$. Equality holds precisely for signs of semicircles on a
Kronecker circle factor, and near equality forces proximity in $L^1$ to this class,
uniformly over all systems. For four such signs at consecutive times we classify the
maximising frequencies and phases, and obtain a gap to $1/4$ when no relation with
coefficients in $\{-1,1\}$ is present. We then determine the exact range of four-term
averages with prescribed horizontal projections and realise every value in one
totally ergodic extension with an enlarged Kronecker factor. For seven real profiles on a common quadratic Haar
progression, we determine both the lower convex boundary at two fixed anchor
means and the boundary attainable by a single tuple when those means vanish.
Their separation has optimal coefficient $(4-\sqrt2)/3$. Finally, an explicit
continuous family of four-profile configurations retains correlation $1/3$ while its
interior profiles cease to be semicircle signs. The proofs combine connected-group
rearrangement, an autocorrelation tail inequality, compactness of ordered Fourier
coefficients, and exact finite lattice checks.
\end{abstract}

\begingroup
\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

\section{Introduction}
\label{sec:introduction}

The sign of a semicircle is a simple real function with substantial additive
structure. Put
\[
 S(t)=\sgn\cos(2\pi t),\qquad t\in\T=\R/\Z.
\]
Its mean is zero, its values are $\pm1$ almost everywhere, and its
autocorrelation is the triangular function
\begin{equation}
 R_S(t)=\int_\T S(x)S(x+t)\,dx=1-4\|t\|_\T.
 \label{eq:intro:triangular}
\end{equation}
In particular, $|R_S(t)|$ is uniformly distributed on $[0,1]$ when $t$ is Haar
distributed. This elementary profile accounts for several sharp constants below.
The main issue is to determine which extremal problems force it, and which allow
other profiles with the same value.

We work with real measurable functions bounded in absolute value by one.
On an invertible probability-preserving system $(X,\mu,T)$, write
$T^nF=F\circ T^n$ and
\begin{equation}
 \Lambda(F_0,F_1,F_2,F_3)
 =\lim_{N\to\infty}\frac1N\sum_{n=1}^N
       \int_X\prod_{i=0}^3 T^{in}F_i\,d\mu.
 \label{eq:intro:Lambda}
\end{equation}
The limit exists by the characteristic-factor theory of Host and Kra
\cite{HostKra}. A system is \emph{totally ergodic} if $T^r$ is ergodic for every
nonzero integer $r$. Its Kronecker factor is a rotation on a compact connected
abelian group. This connectedness is essential: a nonconstant sign character
on a finite group can have mean zero and every Gowers norm equal to one.

\subsection{One observable, four profiles, and seven profiles}

Our first result concerns a single observable. For a centred real $F$ on a
totally ergodic standard system,
\begin{equation}
 \|F\|_{U^3}^{8}\leq\frac13.
 \label{eq:intro:U3}
\end{equation}
The equality and stability statements in Section~\ref{sec:u3} identify precisely
the signs $S(\chi+b)$, where $\chi$ is a nonzero character of the Kronecker
factor. Stability is uniform in the following sense: for every $\eps>0$ there is
an $\eta>0$, independent of the system, such that a deficit at most $\eta$ in
\eqref{eq:intro:U3} implies $L^1$ distance less than $\eps$ from one of these
signs. We do not assign a numerical value or a power law to this modulus.

The proof first controls the distribution of an autocorrelation by its second
moment. Near equality then forces the observable onto its Kronecker factor.
A Fourier argument reduces exact extremisers to a circle; a bounded-variation
argument makes their jumps equally spaced. To obtain a uniform statement when
the systems vary, we compactify the ordered Fourier data and prove that no
$L^2$ mass is lost.

Four possibly different observables require a separate analysis. If each is a semicircle
sign, Theorem~\ref{arc:main} proves that their average at times $0,1,2,3$ has
absolute value at most $1/3$. Equality requires both an exact relation between
the four character directions and an alignment of their phases. Without a
relation with coefficients $\pm1$, the absolute value is at most $1/4$.
The phase deficit is quadratic, with explicit uniform bounds.

The same classification does not hold for four arbitrary centred profiles.
Section~\ref{sec:nonrigidity} constructs functions $g_a$, $0\leq a\leq1/12$,
for which
\begin{equation}
 \int_{\T^2}g(x)g_a(x+h)g_b(x+2h)g(x+3h)\,dx\,dh
       =\frac13-32(a-b)^2,
 \label{eq:intro:nonrigidity}
\end{equation}
where $g=2\1_{[0,1/2)}-1$. Every point on the diagonal $a=b$ gives $1/3$,
although $g_a$ is not a semicircle sign for $0<a<1/12$.
Thus the rigidity of \eqref{eq:intro:U3} is a statement about one observable,
and the rigidity of Theorem~\ref{arc:main} is a statement within a specified
four-profile class. Neither identifies all four-profile configurations with
average $1/3$.

Between these questions lies an exact optimisation at fixed Kronecker
projections. Section~\ref{sec:central} gives upper and lower envelopes
$U_0$ and $U_{1/2}$ for the central fibres of a four-term progression.
Theorem~\ref{central:realization} constructs one totally ergodic extension in
which every value between the integrated envelopes occurs. Consequently the
envelopes retain all the freedom available in the central variable, while
preserving the prescribed horizontal functions. The construction enlarges
the full Kronecker factor from $K$ to $K\times\T$; the prescribed
functions remain $m_i(x)$, independent of the added coordinate.

Our seven-profile problem makes a different distinction visible. For seven
numbers $z_i\in[-1,1]$, set
\begin{equation}
 D_\sigma(z)=
 \frac{2-\sigma(z_0z_2z_4z_6+z_0z_1z_2z_3+z_3z_4z_5z_6-z_1z_5)}4,
 \qquad \sigma\in\{-1,1\}.
 \label{eq:intro:defect}
\end{equation}
We evaluate seven functions on the \emph{same} quadratic Haar progression
$Q_i=z+it+\binom i2v$ in a compact connected abelian group. If $\mu_i$ are their
means, then $D=D_\sigma(\mu)$ is the defect of the means and
$d=\E D_\sigma(F_i(Q_i))$ is the actual central defect. The word \emph{anchor}
will refer only to positions $1$ and $5$.

When both anchor means vanish, the lower convex boundary of the pairs $(D,d)$ is
\begin{equation}
 L(D)=\max\left\{\frac14,\,2D-\frac34\right\},
 \qquad \frac14\leq D\leq\frac34.
 \label{eq:intro:convex}
\end{equation}
Let $F_{\rm nc}(D)$ denote the minimum over a single seven-tuple, with no
mixing of tuples. We compute this function exactly and prove
\begin{equation}
 F_{\rm nc}(D)\geq L(D)+\frac{4-\sqrt2}{3}
   \dist\left(D,\left\{\frac14,\frac12,\frac34\right\}\right),
 \label{eq:intro:separation}
\end{equation}
with the best possible coefficient. For example,
\[
 L(2/3)=\frac7{12},\qquad
 F_{\rm nc}(2/3)=\frac34-\frac{\sqrt6}{27}.
\]
The first number can be attained by mixing two tuples with different values of
$D$; the second is attained by one tuple with $D=2/3$. Knowing only $\E D$
allows the first construction. The stronger bound therefore requires that
the relevant constraints hold together within each fibre.

\subsection{Relation to earlier work}

The Gowers--Host--Kra seminorms and their nilsystem factors are supplied by
Host--Kra theory \cite{HostKra}; we use the progression measure in the explicit
Hall--Petresco form recorded by Frantzikinakis and Host
\cite[Proposition~4.7 and Appendix~B]{FrantzikinakisHost}.
These structural results are inputs to the paper. We verify below how their
central fibres enter our real optimisation problem.

Eisner and Tao \cite[Theorems~1.3 and~1.8]{EisnerTao} study large
Gowers--Host--Kra seminorms in the complex class, including near equality at
the upper endpoint and the appearance of quadratic phases above a specified
$U^3$ threshold. Their conclusions do not state
\eqref{eq:intro:U3}, its real centred equality classification, or the
seven-profile boundaries considered here. Our proof uses the real constraint
through the exact fixed-mean second-order inequality and through the
subadditivity of $1-|R|$.

For varying compact groups, we use the Fourier compactness method
developed by Szegedy \cite{SzegedyLimits}, which records ordered
coefficients together with the relations among their characters.
The additional step here is to derive the absence of $L^2$ mass loss
from near extremality. This permits passage to the $U^3$ cube integral
and yields stability uniformly over the underlying systems.

Christ and Iliopoulou \cite[Theorems~1.5 and~1.6]{ChristIliopoulou} prove
the relaxed Riesz--Sobolev inequality and its quantitative stability on compact
connected abelian groups. We use both results with their hypotheses intact.
The direct inequality has no strict-admissibility restriction; the stability
theorem does. Our stability applications have masses in a compact subset of
the strictly admissible region. The four-function rearrangement, the
compatibility of three quartic maxima, and the optimisation at fixed anchor
means are the explicit steps that connect those inputs to our conclusions.
The sumset inequality used in the autocorrelation argument is Kneser's
\cite{Kneser}; it is also stated in \cite[(1.2)]{ChristIliopoulou}.

The cosine-sign agreement problem studied by Dou et al.\ \cite{DouEtAl}
and Zang et al.\ \cite{ZangEtAl} provides a nearby extremal question
in one variable. The translation-and-doubling argument in
\cite[Proposition~3.9]{ZangEtAl} supplies an earlier lower bound
$-1/3$ in zero-phase odd-frequency cases. We give its precise
transfer to a subclass of our progression model in
Section~\ref{sec:arcs}. The full conclusion of Theorem~\ref{arc:main}
also treats arbitrary phases and directions, both signs of the
correlation, and the equality and gap classifications.

For the Fourier analysis of four semicircle signs we use the
Genocchi--Hermite formula for divided differences
\cite{deBoor}. The compact quadratic models considered here are also related
to the continuous model of complexity-two configurations developed by
Candela and Szegedy \cite{CandelaSzegedy}. Their approximation theorem concerns
configurations on large prime cyclic groups. Our realisation theorem instead
prescribes four horizontal functions and gives their attainable interval in
one explicit dynamical extension.

In the Boolean application, the Walsh sum is the classical noise
stability at parameter $-1/5$ \cite[Section~2.4, Theorem~2.49]{ODonnell}.
The finite torsion certificate provides the geometric inequality to
which that spectral identity is applied.

These results are intended to be reusable analytic inputs for questions about
multiplicative correlations. We state their interface with such applications
in Section~\ref{sec:interfaces}. No arithmetic distribution of the horizontal
profiles is assumed or established here.

\subsection{Conventions and organisation}

Table~\ref{tab:domains} records the constraints that distinguish the
optimisation problems. In particular, the value $1/3$ has different
roles for a single observable and for a quartet of profiles.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}p{.22\linewidth}>{\raggedright\arraybackslash}p{.46\linewidth}@{}}
\toprule
Objects & Quantity & Constraints and conclusion\\
\midrule
One observable $F$ & $\|F\|_{U^3}^8$ & Real, centred, $|F|\leq1$, totally ergodic; sharp bound $1/3$ with equality and stability.\\[5pt]
Four semicircle signs & $|\Lambda|$ & Arbitrary nonzero character directions and phases; bound $1/3$ and exact classification.\\[5pt]
Four real profiles & Range of $\Lambda$ & Prescribed horizontal projections; exact interval realised with full Kronecker factor $K\times\T$.\\[5pt]
Seven profiles & Pairs $(D,d)$ & One common quadratic Haar jet; convex boundary at fixed anchor means, single-tuple boundary for zero anchors.\\[5pt]
General centred quartets & Values of $\Lambda$ & An explicit nonrigid family attains $1/3$; no global optimum for this unrestricted class is claimed.\\[5pt]
Boolean middle profile & Horizontal defect & Characters independent modulo five and two centred anchors; restricted margins from a finite certificate.\\
\bottomrule
\end{tabular}
\caption{The optimisation domains used in the paper. All real profiles are
bounded in absolute value by one.}
\label{tab:domains}
\end{table}

All compact groups below are abelian and their Haar measure has total mass
one. They are metrizable whenever a standard dynamical system or a sequential
compactness argument is involved. Functions and identities are understood up
to null sets. We use $\widehat f(\chi)=\int f(x)e^{-2\pi i\chi(x)}\,dx$ for
additively written characters $\chi:K\to\T$. A nonzero character of a connected
compact group maps onto $\T$, and multiplication by every nonzero integer
preserves Haar measure.

The proof for one observable occupies Section~\ref{sec:u3}.
Section~\ref{sec:arcs} treats four semicircle signs.
Section~\ref{sec:central} determines the central envelopes and constructs
their realisations. Sections~\ref{sec:seven} and~\ref{env:single} treat the
convex and single-tuple seven-profile boundaries.
Section~\ref{sec:nonrigidity} gives the continuous family
\eqref{eq:intro:nonrigidity}. The last sections record the geometric interfaces
and the precisely restricted Boolean application. The finite computations
used in the semicircle classification are specified in
Appendix~\ref{app:finite}.

\FloatBarrier
\section{The sharp real \texorpdfstring{$U^3$}{U3} inequality}\label{u3:section}\label{sec:u3}

The example of a half-circle has a useful feature: its correlation with a translate is
a triangular wave.  We first show that this wave also controls the upper tails of
the autocorrelation of every centred real profile.  Combining this fact with a
sharp \(U^2\) estimate gives the \(U^3\) bound.  Equality requires two further
steps: the observable must lie on the Kronecker factor, and its sign changes
must be equally spaced on one circle.

Throughout this section, a system is an invertible probability-preserving
transformation \(T\) of a standard probability space \((X,\mu)\).
The system is \emph{totally ergodic} if \(T^q\) is ergodic for every nonzero
integer \(q\).  We use the Host--Kra normalisation
\begin{equation}\label{u3:recursion}
 \|F\|_{U^1(T)}=\left|\int F\,d\mu\right|,
 \qquad
 \|F\|_{U^{s+1}(T)}^{2^{s+1}}
 =\lim_{H\to\infty}\frac1H\sum_{h=1}^{H}
       \|F\,\overline{T^hF}\|_{U^s(T)}^{2^s}.
\end{equation}
Here \(T^hF=F\circ T^h\).  These limits and the associated cube measures
are those of \cite{HostKra}.  All observables used below are real, so conjugation
can be omitted.

Write \(\pi:X\to K\) for the Kronecker factor.  Thus \(K\) is a compact
metrizable abelian group, its measure is normalised Haar measure, and
\(\pi(Tx)=\pi(x)+\theta\).  Total ergodicity makes \(K\) connected:
a torsion character would give a nonconstant root-of-unity eigenfunction.
Conversely, the rotation by \(\theta\) and each of its nonzero integer
multiples are ergodic.  A character is written additively as
\(\chi:K\to\mathbb T\), and its complex representative is
\(e(\chi(x))=\exp(2\pi i\chi(x))\).

\begin{theorem}[Sharp real bound and equality]\label{u3:main}
Let \(T\) be totally ergodic and let \(F:X\to[-1,1]\) be real with
\(\int F\,d\mu=0\).  Then
\begin{equation}\label{u3:bound}
                  \|F\|_{U^3(T)}^8\le \frac13.
\end{equation}
Equality holds if and only if, up to a null set,
\[
 F(x)=\operatorname{sgn}\cos\bigl(2\pi(\chi(\pi(x))+b)\bigr)
\]
for a nonzero character \(\chi\) of \(K\) and \(b\in\mathbb T\).
The values assigned at the two boundary points are immaterial.
\end{theorem}

The exponent eight in \eqref{u3:bound} is part of the statement.  The
corresponding bound for the seminorm itself is \(3^{-1/8}\).
We prove the estimate first, then the equality statement, and finally a
stability theorem whose constants do not depend on the system.

\subsection{An autocorrelation inequality from connectedness}

\begin{lemma}[Upper tails of a real autocorrelation]\label{u3:autocorrelation}
Let \(K\) be a compact connected abelian group and let
\(f:K\to[-1,1]\) be real with \(\int_K f=0\).  Put
\[
 R(t)=\int_K f(x)f(x+t)\,dx,\qquad
 Y=|R(t)|\quad(t\text{ Haar distributed}),\qquad
 e=\int_K|R(t)|^2\,dt.
\]
Then, for every \(0\le a\le1\),
\begin{equation}\label{u3:tail}
       \mathbb E(Y-a)_+^2\le (1-a)^3e.
\end{equation}
In particular,
\begin{equation}\label{u3:thirdmoment}
                   \mathbb E Y^3\le \frac34e.
\end{equation}
If \(f(t)=\operatorname{sgn}\cos(2\pi t)\) on \(\mathbb T\), equality
holds in \eqref{u3:tail} for every \(a\).
\end{lemma}

\begin{proof}
The pointwise inequality
\[
 1-uw\le (1-uv)+(1-vw)\qquad(-1\le u,v,w\le1)
\]
follows from \(v(u+w)\le |u+w|\le1+uw\).  Apply it to three translates of
\(f\), choosing the signs of the middle and last translates to make the
first two averaged products nonnegative.  Integration gives
\[
 |R(s+t)|\ge |R(s)|+|R(t)|-1.
\]
Consequently
\[
             d(s+t)\le d(s)+d(t),\qquad d(t)=1-|R(t)|.
\]

The function \(R\) is continuous, \(R(0)=\|f\|_2^2\), and
\(\int_K R=0\).  Unless \(f=0\), connectedness therefore implies that
\(R\) vanishes somewhere.  For \(0<v<1\), the open set
\[
                    B_v=\{t:d(t)<v\}
\]
has measure \(b(v)<1\): a neighbourhood of a zero of \(R\) lies outside
\(B_v\).  Subadditivity gives \(B_s+B_t\subseteq B_{s+t}\).
The connected-group form of Kneser's inequality
\cite{Kneser}, applied to nonempty open sets, yields
\[
 b(s+t)\ge b(s)+b(t)\qquad(s,t>0,\ s+t<1).
\]
Indeed, the alternative lower bound \(1\) is excluded by \(b(s+t)<1\).
If one of the sets is empty, the same inequality follows from monotonicity.

Set \(B(v)=\int_0^v b(u)\,du\).  Integrating
\(b(v)\ge b(u)+b(v-u)\) over \(0<u<v\) gives
\(vb(v)\ge2B(v)\).  Thus \(B(v)/v^2\) is nondecreasing on \((0,1)\).
For \(0<s\le1\), integration against the positive weight \(v^2\,dv\)
now gives
\begin{equation}\label{u3:integratedgrowth}
       \int_0^s B(v)\,dv\le s^3\int_0^1 B(v)\,dv.
\end{equation}
For clarity, dividing each side by its respective integral of \(v^2\)
compares the weighted average of the increasing function \(B(v)/v^2\)
on \((0,s)\) with that on \((0,1)\).

Layer integration gives
\[
 \mathbb E(Y-a)_+^2=2\int_0^{1-a}B(v)\,dv,\qquad
 \mathbb E Y^2=2\int_0^1B(v)\,dv.
\]
This proves \eqref{u3:tail}, including the endpoints by continuity.
Integration with respect to \(a\in[0,1]\) gives \eqref{u3:thirdmoment}.
For the half-circle,
\(R(t)=1-4\|t\|_{\mathbb T}\), and \(|R(t)|\) is uniform on \([0,1]\).
\end{proof}

Both centring and connectedness enter the proof at the assertion that
\(b(v)<1\).  The use of real profiles enters earlier, in the elementary
inequality for \(u,v,w\).

\subsection{The \(U^2\) problem at a prescribed mean}

We need the bound at \(U^2\), together with its equality and near-equality
information.  The rearrangement theorem is an external input; the
reduction from the fourth Fourier moment to that theorem is given here.

\begin{lemma}[A mean-sensitive \(U^2\) bound]\label{u3:u2}
Let \(T\) be totally ergodic, let \(G:X\to[-1,1]\) be real, and write
\(m=\int G\,d\mu\).  Then
\begin{equation}\label{u3:u2bound}
 \|G\|_{U^2(T)}^4\le
 H(m),\qquad H(m)=\frac13-2m^2+\frac83|m|^3.
\end{equation}
For \(-1<m<1\), equality holds precisely for signs of arcs lifted by
a nonzero character of the Kronecker factor, with the arc length chosen
to give mean \(m\).  In addition, uniformly over all these systems,
\[
 m_j\longrightarrow0,\quad
 \|G_j\|_{U^2(T_j)}^4\longrightarrow\frac13
 \quad\Longrightarrow\quad
 \inf_{\chi\ne0,\ b\in\mathbb T}
 \|G_j-\operatorname{sgn}\cos(2\pi(\chi\circ\pi_j+b))\|_1
 \longrightarrow0.
\]
\end{lemma}

\begin{proof}
Let \(g_0=\mathbb E(G\mid K)\), \(g=(1+g_0)/2\), and
\(\alpha=(1+m)/2\).  The Fourier formula for \(U^2\) is
\[
 \|G\|_{U^2(T)}^4=\sum_{\xi\in\widehat K}|\widehat g_0(\xi)|^4
               =16\|g*g\|_2^2-16\alpha^4+m^4.
\]
Changing \(G\) to \(-G\) allows us to assume \(0\le\alpha\le1/2\).
Let \(I_\alpha\subseteq\mathbb T\) be the centred arc of length \(\alpha\)
and \(T_\alpha=\mathbf1_{I_\alpha}*\mathbf1_{I_\alpha}\).
The relaxed rearrangement inequality
\cite[Theorem 1.5]{ChristIliopoulou} states that for \(0\le g_1,g_2,g_3\le1\)
on a compact connected group, the convolution integral is at most that
of centred circle arcs with the same three masses.  Applied to
\(g,g,\mathbf1_E\), it gives
\begin{equation}\label{u3:relaxedrs}
          \int_E g*g\le\int_{I_{|E|}}T_\alpha.
\end{equation}
If \(K\) is trivial, \(g_0=m\) and \eqref{u3:u2bound} is immediate;
it cannot be an equality for \(|m|<1\).  We may therefore use
\eqref{u3:relaxedrs} on a nontrivial connected group.

For every \(t\ge0\), take \(E=\{g*g>t\}\) in
\eqref{u3:relaxedrs}.  Optimising the right side over its arc length gives
\[
  \int_K(g*g-t)_+\le \int_{\mathbb T}(T_\alpha-t)_+.
\]
Integration in \(t\) yields
\(\|g*g\|_2^2\le\|T_\alpha\|_2^2\).  Hence the largest fourth Fourier
moment is attained by the sign of an arc.  For this sign, put \(u=|m|\).
Its autocorrelation decreases linearly from \(1\) to \(2u-1\) on an
interval of length \((1-u)/2\), is constant on an interval of length \(u\),
and increases symmetrically.  The integral of its square is
\[
 2\int_0^{(1-u)/2}(1-4t)^2\,dt+u(2u-1)^2
           =\frac13-2u^2+\frac83u^3,
\]
which proves \eqref{u3:u2bound}.

We record why the same reduction carries the equality information.
Define
\[
 d_\alpha(t)=\int(T_\alpha-t)_+-\int(g*g-t)_+.
\]
These nonnegative functions are uniformly Lipschitz, and
\[
 \int_0^\infty d_\alpha(t)\,dt
       =\frac12\bigl(\|T_\alpha\|_2^2-\|g*g\|_2^2\bigr).
\]
Thus exact equality forces \(d_\alpha(t)=0\) for every \(t\).
In a near-extremising sequence with \(\alpha\to1/2\), it forces
\(d_\alpha(\alpha/2)\to0\).
Put \(E=\{g*g>\alpha/2\}\) and \(b=|E|\).
The function
\[
 J_\alpha(b)=\int_{I_b}T_\alpha-\frac{\alpha b}{2}
\]
has its unique maximum at \(b=\alpha\): for \(0\le b\le2\alpha\),
it is \(\alpha b/2-b^2/4\), and for \(2\alpha\le b\le1\), it is
\(\alpha^2-\alpha b/2\).  Moreover,
\[
 d_\alpha(\alpha/2)=
 \bigl(J_\alpha(\alpha)-J_\alpha(b)\bigr)
 +\left(\int_{I_b}T_\alpha-\int_E g*g\right),
\]
and both summands are nonnegative.
It follows that \(b=\alpha\) at equality, while \(b-\alpha\to0\) in the
near-extremising sequence, and the rearrangement deficit for
\((g,g,\mathbf1_E)\) tends to zero.

The masses \((\alpha,\alpha,\alpha)\) are strictly admissible for each
fixed \(0<\alpha\le1/2\).  When \(\alpha\to1/2\), the actual masses
\((\alpha,\alpha,b)\) remain in one uniformly strictly admissible,
bounded range.  The stability theorem
\cite[Theorem 1.6]{ChristIliopoulou} therefore implies that \(g\) is
an indicator of a character-preimage arc at equality, and is at
\(o(1)\) distance in \(L^1\) from such an indicator in the sequence.
In the latter case, changing the arc length to \(1/2\) costs
\(2|\alpha-1/2|=|m|\) for the sign profile.

Finally, if \(S\) is any \(K\)-measurable sign and \(|G|\le1\), then
\begin{equation}\label{u3:liftbinary}
       \|G-S\|_1=1-\int GS\,d\mu
                =1-\int g_0S\,d\mu=\|g_0-S\|_1.
\end{equation}
This lifts the equality and stability conclusions from the Kronecker
projection to \(G\).
\end{proof}

\subsection{Proof of the numerical bound}

Let \(f=\mathbb E(F\mid K)\),
\(R(t)=\int_Kf(x)f(x+t)\,dx\), and \(e=\int_K|R|^2\).
For \(m(h)=\int_XF\,T^hF\,d\mu\), the spectral theorem gives
\begin{equation}\label{u3:spectral}
 m(h)=R(h\theta)+c(h),\qquad
 \lim_{H\to\infty}\frac1H\sum_{h=1}^{H}|c(h)|^2=0.
\end{equation}
The second assertion is Wiener's lemma for the continuous part of
the spectral measure.  Since \(R\) is continuous and the rotation is
ergodic, any continuous function of \(m(h)\) has the same Cesàro limit
as its Haar average with \(m(h)\) replaced by \(R(t)\).
The same assertion holds along \(rh\) for each nonzero fixed integer
\(r\), by total ergodicity.

Apply Lemma~\ref{u3:u2} to \(G_h=F\,T^hF\) and use
\eqref{u3:recursion}.  We obtain
\begin{equation}\label{u3:energybound}
 \|F\|_{U^3(T)}^8
 \le\int_K H(R(t))\,dt
 =\frac13-2e+\frac83\int_K|R(t)|^3\,dt
 \le\frac13,
\end{equation}
where the final inequality is \eqref{u3:thirdmoment}.
For a half-circle on a circle rotation, \(|R|\) is uniform on \([0,1]\).
For every translation \(t\), the derivative
\(f(x)f(x+t)\) is a sign of an arc lifted under the doubling map.
It is therefore an equality case of Lemma~\ref{u3:u2}.
Both inequalities in \eqref{u3:energybound} are equalities, proving
sharpness.

\subsection{Why the horizontal energy cannot vanish}

The next elementary obstruction is the reason that an almost extremiser
cannot hide outside its Kronecker factor.

\begin{lemma}[The steps \(r,2r,4r\)]\label{u3:doubling}
Let \(F:X\to[-1,1]\) be real, write
\(m(r)=\int F\,T^rF\,d\mu\), and let \(S\) be a half-circle sign
on the Kronecker factor of a totally ergodic system.  Then
\begin{equation}\label{u3:doublingineq}
 19\|F\,T^rF-S\|_1\ge1-4|m(2r)|-|m(4r)|.
\end{equation}
If \(F\) is sign-valued, the coefficient \(19\) can be replaced by \(12\).
\end{lemma}

\begin{proof}
Set \(G=F\,T^rF\), \(d=\|G-S\|_1\), and
\(a=1-\int F^2\,d\mu\).  Since
\(\int|G|\le\int F^2\), we have \(a\le d\).
Let \(\vartheta\) be the rotation angle of the character of \(S\)
under \(T^r\), and put \(R_S(\vartheta)=1-4\|\vartheta\|_{\mathbb T}\).
Expanding \(G\,T^rG\), and replacing the one intervening square of \(F\)
by \(1\), gives
\[
 |R_S(\vartheta)-m(2r)|\le2d+a.
\]
Likewise, the product of four successive copies of \(G\) contains three
intervening squares, so
\[
 \left|m(4r)-\int\prod_{j=0}^3T^{jr}S\,d\mu\right|\le4d+3a.
\]
For a half-circle,
\(\|S+T^{2r}S\|_1=2|R_S(\vartheta)|\).  Comparing the pairs of indices
\((0,2)\) and \((1,3)\) consequently yields
\[
 1-\int\prod_{j=0}^3T^{jr}S\,d\mu\le4|R_S(\vartheta)|.
\]
Combining the three estimates gives
\[
 1-|m(4r)|\le4|m(2r)|+12d+7a.
\]
Use \(a\le d\); when \(F\) is a sign, use \(a=0\).
\end{proof}

\begin{lemma}[Concentration on Kronecker near equality]\label{u3:horizontal}
For every sequence of totally ergodic systems and centred real
\(F_j:X_j\to[-1,1]\) such that
\(\|F_j\|_{U^3(T_j)}^8\to1/3\), put
\(f_j=\mathbb E(F_j\mid K_j)\),
\(R_j(t)=\int f_j(x)f_j(x+t)\,dx\), and
\(e_j=\int|R_j|^2\).  Then
\begin{equation}\label{u3:horizontalnorm}
 \liminf_j e_j>0,\qquad
 \|f_j\|_2\longrightarrow1,\qquad
 \|F_j-f_j\|_2\longrightarrow0.
\end{equation}
More precisely, along any subsequence for which \(e_j\to e_*>0\),
every weak limit of the laws of \(|R_j|\) is
\begin{equation}\label{u3:limitlaw}
           (1-3e_*)\delta_0+3e_*\operatorname{Unif}[0,1].
\end{equation}
\end{lemma}

\begin{proof}
Suppose first that a subsequence satisfies \(e_j\to0\).
By \eqref{u3:spectral} and total ergodicity, the Cesàro means of
\(|m_j(h)|^2, |m_j(2h)|^2, |m_j(4h)|^2\) all tend to \(e_j\).
Choose a sufficiently long finite average in each system so that
these three means, and the recursion in \eqref{u3:recursion}, have
their stated limits up to \(o(1)\).
Outside a set of relative size \(o(1)\), the three correlations are
\(o(1)\).  On that set of good \(h\), Lemma~\ref{u3:u2} bounds
\(\|F_jT_j^hF_j\|_{U^2}^4\) by \(1/3+o(1)\); everywhere it is at most
\(1\).  Its full average tends to \(1/3\).
There is therefore a good \(h_j\) for which
\(\|F_jT_j^{h_j}F_j\|_{U^2}^4\to1/3\).
Lemma~\ref{u3:u2} places this derivative at \(o(1)\) distance from a
half-circle sign.  This contradicts \eqref{u3:doublingineq}, because
\(m_j(2h_j),m_j(4h_j)\to0\).
The argument also proves that some universal positive lower bound
for \(e\) holds in a sufficiently small neighbourhood of equality.

Let \(Y_j=|R_j|\), and pass to a subsequence on which \(e_j\to e_*>0\)
and the laws of \(Y_j\) converge.  Define the nonnegative deficit
\[
 D_j(a)=e_j(1-a)^3-\mathbb E(Y_j-a)_+^2.
\]
By \eqref{u3:energybound},
\[
 0\le8\int_0^1D_j(a)\,da
       \le\frac13-\|F_j\|_{U^3(T_j)}^8\longrightarrow0.
\]
The limiting deficit is continuous and nonnegative, so it vanishes
identically.  If \(Y_*\) has the limiting law, then
\[
       \mathbb E(Y_*-a)_+^2=e_*(1-a)^3\qquad(0\le a\le1).
\]
Twice differentiating on \((0,1)\), in the distributional sense,
gives \(\mathbb P(Y_*>a)=3e_*(1-a)\), which is
\eqref{u3:limitlaw}.  In particular the limiting support reaches \(1\).

Cauchy--Schwarz gives \(Y_j\le\|f_j\|_2^2\le1\).
Since \(e_*>0\), the preceding limiting law forces \(\|f_j\|_2\to1\).
Finally, orthogonal projection gives
\[
 \|F_j-f_j\|_2^2=\|F_j\|_2^2-\|f_j\|_2^2
                    \le1-\|f_j\|_2^2\longrightarrow0.
\]
Every subsequence has the same conclusion, proving
\eqref{u3:horizontalnorm}.
\end{proof}

\subsection{Classification of the exact extremisers}

Assume equality in \eqref{u3:bound}.  Apply Lemma~\ref{u3:horizontal}
to the constant sequence.  It follows that \(F=f\) is Kronecker measurable
and \(|f|=1\) almost everywhere.  Its cube seminorm is thus the compact-group
cube integral
\[
 \int_{K^4}\prod_{\omega\in\{0,1\}^3}
       f(x+\omega_1h_1+\omega_2h_2+\omega_3h_3)
       \,dx\,dh_1\,dh_2\,dh_3.
\]
Put \(g_t(x)=f(x)f(x+t)\).
The nonnegative function
\[
             H(R(t))-\|g_t\|_{U^2(K)}^4
\]
is continuous in \(t\), by continuity of translations in \(L^1\),
and its integral is zero.  Hence it vanishes for every \(t\).
Whenever \(|R(t)|<1\), Lemma~\ref{u3:u2} says that \(g_t\) is a sign of
an arc lifted by a nonzero character.

We first reduce to a single circle.  The set \(\{|R|<1\}\) is a
nonempty open set.  Almost every \(t\in K\) generates a dense cyclic
subgroup: the dual is countable, and each nonzero character has a
Haar-null kernel.  Choose such a \(t\) with \(|R(t)|<1\), and let
\(\chi\ne0\) be a character through which \(g_t\) factors.
For each \(k\in\ker\chi\), the sign
\[
                         x\longmapsto f(x+k)f(x)
\]
is invariant under translation by \(t\), and is therefore almost everywhere
constant.  Every character in the Fourier support of \(f\) consequently
has the same restriction to \(\ker\chi\).  If \(\gamma\) belongs to that
support, the entire support lies in \(\gamma+\mathbb Z\chi\).
Reality makes \(-\gamma\) belong to the support too, so
\(2\gamma=m\chi\) for an integer \(m\).
The subgroup generated by \(\gamma,\chi\) is cyclic.  Indeed, for even
\(m\), torsion-freeness gives \(\gamma=(m/2)\chi\); for odd \(m\),
\(\gamma-((m-1)/2)\chi\) is a generator.
Thus \(f\) factors through a nonzero character \(K\to\mathbb T\).
Its correlation distribution and cube integral are unchanged by this
passage to the quotient.

It remains to classify the resulting sign \(f\) on \(\mathbb T\).
The set
\[
                     Z=\{t:|R(t)|=1\}
\]
is the closed subgroup of translations preserving \(f\) up to sign.
It is finite: otherwise it would be the entire circle, contrary to
\eqref{u3:limitlaw}.  Write \(m_0=|Z|\) and \(e=\int|R|^2>0\).
That law gives
\[
                  |\{1-|R|<v\}|=3ev\qquad(0<v<1).
\]
As \(v\downarrow0\), this set lies in arbitrarily small neighbourhoods
of \(Z\), and is invariant under \(Z\).
Its portion near zero has measure \(3ev/m_0\).
We can therefore choose \(t_v\to0\) in that portion with
\(|t_v|\ge3ev/(4m_0)\).
Since \(R(t_v)>0\) for small \(v\),
\[
 \int_{\mathbb T}|f(x+t_v)-f(x)|\,dx
                  =1-R(t_v)<v\le \frac{4m_0}{3e}|t_v|.
\]
This subsequential difference-quotient bound already implies bounded
variation.  Testing it against a smooth function bounds the
distributional derivative of \(f\) as a functional on continuous
functions with the uniform norm, so that derivative is a finite measure.

A sign of bounded variation on a circle is constant, up to null sets,
on finitely many intervals.  Let \(2m\) be its number of jumps.
For positive \(t\) shorter than every gap between jumps and with
\(2mt<1/2\), the set
\[
                 \{x:f(x)f(x+t)=-1\}
\]
is a disjoint union of \(2m\) arcs of length \(t\), each ending at one
of those jumps.  Equality in Lemma~\ref{u3:u2} says that this same set
is the inverse image of a single arc under a circle character.
Its component arcs therefore have equally spaced endpoints.
All jumps of \(f\) are equally spaced, and their signs alternate.
This is exactly a half-circle sign lifted by a circle character.
Together with the sharpness calculation, this completes the proof of
Theorem~\ref{u3:main}.

\subsection{Uniform stability when the system varies}

\begin{theorem}[Uniform stability]\label{u3:stability}
For every \(\varepsilon>0\) there is \(\eta>0\) such that, for every
totally ergodic standard system and every real centred
\(F:X\to[-1,1]\),
\[
 \|F\|_{U^3(T)}^8\ge\frac13-\eta
 \quad\Longrightarrow\quad
 \inf_{\chi\ne0,\ b\in\mathbb T}
 \|F-\operatorname{sgn}\cos(2\pi(\chi\circ\pi+b))\|_{L^1(\mu)}
 <\varepsilon .
\]
The character is taken from the Kronecker factor of the given system.
The modulus \(\eta(\varepsilon)\) is independent of that system;
no explicit numerical modulus is asserted.
\end{theorem}

We isolate the compactness argument needed in the proof.
Its construction belongs to the ordered-Fourier approach of
Szegedy \cite[Lemma~2.2, Proposition~2.2 and Theorem~2, arXiv version]{SzegedyLimits},
in which coefficients are retained together with their character relations.
An additional equality of \(L^2\) norms will allow the \(U^3\) cube
integral to pass to the limit.  Near extremality will provide that
equality in the application.

\begin{lemma}[Fourier compactness on connected groups]
\label{u3:fouriercompactness}
Let \(K_j\) be compact connected metrizable abelian groups with
normalised Haar measures, and let \(f_j:K_j\to[-1,1]\) be real and centred.
After passage to a subsequence, there are continuous homomorphisms
\(\Phi_j:K_j\to\mathbb T^{\mathbb N}\), a compact connected subgroup
\(K_*\subseteq\mathbb T^{\mathbb N}\) with Haar measure \(\nu_*\),
a real centred function \(f_*:K_*\to[-1,1]\), and a number \(\ell\)
with the following properties.

The probability measures \(\nu_j=(\Phi_j)_*(dx)\) and the real signed
measures \((\Phi_j)_*(f_j\,dx)\) satisfy
\begin{equation}
 \nu_j\ \Longrightarrow\ \nu_*,
 \qquad
 (\Phi_j)_*(f_j\,dx)\ \Longrightarrow\ f_*\nu_*,
 \qquad
 \|f_j\|_2^2\longrightarrow\ell\geq\|f_*\|_2^2 ,
 \label{u3:compactweak}
\end{equation}
where the measure convergences are weak on \(\mathbb T^{\mathbb N}\).
Writing
\[
 R_j(t)=\int_{K_j}f_j(x)f_j(x+t)\,dx,
 \qquad
 R_*(t)=\int_{K_*}f_*(x)f_*(x+t)\,d\nu_*(x),
\]
the Haar-distributed random variables \(R_j\) converge in law to \(R_*\).

For every real continuous cylinder function
\(P:\mathbb T^{\mathbb N}\to[-1,1]\),
\begin{equation}
 \lim_j\|f_j-P\circ\Phi_j\|_2^2
  =\ell-\|f_*\|_2^2+\|f_*-P\|_{L^2(\nu_*)}^2.
 \label{u3:compactmass}
\end{equation}
In particular, if \(\ell=\|f_*\|_2^2\), then
\begin{equation}
                 \|f_j\|_{U^3(K_j)}^8
                    \longrightarrow\|f_*\|_{U^3(K_*)}^8.
 \label{u3:compactcube}
\end{equation}
Finally, if
\(f_*=\operatorname{sgn}\cos(2\pi(\chi_*+b))\)
for a nonzero character \(\chi_*\) of \(K_*\), then there are nonzero
characters \(\chi_j\) of \(K_j\), for all sufficiently large \(j\), such that
\begin{equation}
 \|f_j-\operatorname{sgn}\cos(2\pi(\chi_j+b))\|_1\longrightarrow0 .
 \label{u3:compactlift}
\end{equation}
The compactness assertion permits the limit group to be trivial.
\end{lemma}

\begin{proof}
For each \(j\), list the nonzero Fourier coefficients of \(f_j\) in
nonincreasing order of magnitude, with corresponding characters
\(\chi_{j1},\chi_{j2},\ldots\).
Pad a finite list by zero characters and zero coefficients.
Since \(f_j\) is centred, its coefficient at the zero character is zero.
Set
\[
       \Phi_j(x)=(\chi_{j1}(x),\chi_{j2}(x),\ldots).
\]
After passage to a subsequence, the measures \(\nu_j\), the signed
measures \((\Phi_j)_*(f_j\,dx)\), all listed coefficients, and the numbers
\(\|f_j\|_2^2\) converge.
For each finitely supported integer vector \(n\), the Fourier coefficient
\(\widehat\nu_j(n)\in\{0,1\}\) is also eventually constant.
There are countably many such vectors, so all these choices can be made
in one diagonal extraction.

Let
\[
 L=\{n:\widehat\nu_j(n)=1\text{ eventually}\},
 \qquad
 K_*=\{z\in\mathbb T^{\mathbb N}:n\cdot z=0\text{ for every }n\in L\}.
\]
The limiting Fourier coefficients identify the limiting probability
measure as Haar measure on \(K_*\).
The relation subgroup \(L\) is saturated: if \(kn\in L\) for a nonzero
integer \(k\), connectedness of every \(K_j\) makes its dual torsion-free,
and hence \(n\in L\).
Thus \(K_*\) is connected.
The inequalities
\(-\nu_j\leq(\Phi_j)_*(f_j\,dx)\leq\nu_j\)
pass to the limit against nonnegative continuous functions.
The limiting signed measure therefore has a real density
\(f_*\in[-1,1]\), and its integral is zero.

Write \(a_{jr}=\widehat f_j(\chi_{jr})\).
Parseval and the ordering give
\[
 |a_{jr}|\leq r^{-1/2},
 \qquad
 \left\|R_j-\sum_{r\leq N}|a_{jr}|^2e(\chi_{jr})\right\|_2^2
       =\sum_{r>N}|a_{jr}|^4\leq\frac1{N+1}.
\]
For each \(N\), the finite sums converge in law.
We verify that the limiting Fourier series is exactly that of \(R_*\).
Every character of \(K_*\) is the restriction of a finitely supported
integer monomial \(n\) on \(\mathbb T^{\mathbb N}\).
If its coefficient in \(f_*\) is nonzero, the corresponding coefficients
of \(f_j\) are bounded away from zero, and their ranks are bounded.
One rank \(r\) occurs infinitely often.  The relation
\(n\cdot\Phi_j=\chi_{jr}\) then holds infinitely often, so eventual
stabilisation makes it hold for all sufficiently large \(j\).
Conversely, each nonzero limiting listed coefficient is the coefficient
of \(f_*\) at the corresponding coordinate character.
Two such ranks remain distinct, since their equality would be an
eventual relation already excluded on the original groups.
This identifies all nonzero coefficients of \(f_*\).
The uniform \(L^2\) tail bound now proves convergence in law of the
full autocorrelations.

Let \(\ell=\lim_j\|f_j\|_2^2\).
Expanding the square, the two weak measure convergences give
\[
 \lim_j\|f_j-P\circ\Phi_j\|_2^2
   =\ell-2\int_{K_*}f_*P\,d\nu_*+\int_{K_*}P^2\,d\nu_*.
\]
Continuous real cylinder functions bounded by one approximate \(f_*\)
in \(L^2(\nu_*)\).  Nonnegativity of the left side therefore implies
\(\ell\geq\|f_*\|_2^2\), and proves \eqref{u3:compactmass}.

Suppose now that there is no loss of mass:
\(\ell=\|f_*\|_2^2\).
For fixed \(P\), the cube integrals of \(P\circ\Phi_j\) converge to
that of \(P\), because
\(\nu_j^{\otimes4}\Longrightarrow\nu_*^{\otimes4}\)
and the addition maps are continuous.
Telescoping eight factors in \([-1,1]\) bounds the change of a cube
integral by eight times the \(L^1\) error.
Equation \eqref{u3:compactmass}, followed by approximation of \(f_*\),
thus proves \eqref{u3:compactcube}.
The equality of the norms is an additional hypothesis at this step.

For the last assertion, express \(\chi_*\) as a finite monomial \(n\).
Since it is nonzero on \(K_*\), the character
\(\chi_j=n\cdot\Phi_j\) is nonzero for all sufficiently large \(j\).
All these characters, including \(\chi_*\), send Haar measure to
Lebesgue measure on the circle.
Approximate \(\operatorname{sgn}\cos(2\pi(t+b))\) in circle \(L^1\)
by continuous functions bounded by one.
The approximation error is the same on every group, while weak
convergence of the signed measures handles each continuous
approximant.  Hence
\[
 \int_{K_j}f_j(x)\operatorname{sgn}\cos(2\pi(\chi_j(x)+b))\,dx
       \longrightarrow
 \int_{K_*}f_*(x)^2\,d\nu_*(x)=1 .
\]
For a sign \(S\) and \(f\in[-1,1]\),
\(\|f-S\|_1=1-\int fS\), giving \eqref{u3:compactlift}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{u3:stability}]
Suppose that a sequence approaches \(1/3\) while staying a fixed
positive \(L^1\) distance from every permitted half-circle.
Put \(f_j=\mathbb E(F_j\mid K_j)\).
Lemma~\ref{u3:horizontal} gives
\(\|F_j-f_j\|_2\to0\), \(\|f_j\|_2\to1\), and
\(\liminf_j e_j>0\), where \(e_j=\int|R_j|^2\).
After extraction, let \(e_j\to e_*>0\).
The cube measures have the original measure as each coordinate
marginal, so telescoping gives
\[
 \left|\|F_j\|_{U^3(T_j)}^8-\|f_j\|_{U^3(K_j)}^8\right|
                         \leq8\|F_j-f_j\|_1.
\]
Thus the compact-group cube integrals of \(f_j\) also approach \(1/3\).

Apply Lemma~\ref{u3:fouriercompactness}.
Its limit satisfies
\(\mathcal L(|R_*|)
 =(1-3e_*)\delta_0+3e_*\operatorname{Unif}[0,1]\),
by Lemma~\ref{u3:horizontal} and convergence of the autocorrelation laws.
This law reaches arbitrarily close to one.
Since \(|R_*(t)|\leq\|f_*\|_2^2\leq1\), it follows that
\(\|f_*\|_2^2=1\).
The limiting value \(\ell\) is also one, so the no-loss hypothesis
in \eqref{u3:compactcube} holds and
\(\|f_*\|_{U^3(K_*)}^8=1/3\).
In particular, \(K_*\) is nontrivial: a centred function on a trivial
group cannot have \(L^2\) norm one.

A compact connected metrizable abelian group admits a totally ergodic
rotation.  Choose an element on which every nonzero character has an
irrational value, outside a countable union of Haar-null sets.
Theorem~\ref{u3:main} applied to such a rotation on \(K_*\) makes
\(f_*\) a half-circle sign of a nonzero character.
Equation \eqref{u3:compactlift} gives corresponding half-circle signs
approximating \(f_j\) in \(L^1\).
Together with \(\|F_j-f_j\|_1\to0\), this contradicts the assumed
positive distance and proves the theorem.
\end{proof}
\section{Four semicircle signs: frequencies and phases}
\label{sec:arcs}

For four different semicircle signs, large $U^3$ norms do not by themselves
determine the progression average. Their character directions must also fit
together. We describe this compatibility exactly.

Let $K$ be a compact connected abelian group, let
$\chi_0,\ldots,\chi_3\in\widehat K\setminus\{0\}$, and put
\[
 u_i=(\chi_i,i\chi_i)\in\widehat {K^2}.
\]
For a phase vector $\mathbf b=(b_0,b_1,b_2,b_3)\in\T^4$, write
\begin{equation}
 L(\mathbf b)=\int_{K^2}\prod_{i=0}^3 S(\chi_i(x+ih)+b_i)\,dx\,dh .
 \label{arc:average}
\end{equation}
We call $\epsilon\in\{-1,1\}^4$ a \emph{unit relation} if
$\sum_i\epsilon_i u_i=0$. This term refers to the four coefficients, not
to a multiplicative structure on the characters.

\Needspace{16\baselineskip}
\begin{theorem}[Classification for four semicircle signs]
\label{arc:main}
For \eqref{arc:average}, $|L(\mathbf b)|\leq1/3$.
If no unit relation exists, then $|L(\mathbf b)|\leq1/4$.
If a unit relation exists, it is unique up to an overall sign. Choose one
and set $\beta=\sum_i\epsilon_i b_i$ in $\T$. For $\sigma\in\{-1,1\}$, define
\[
 d_\sigma(\beta)=
 \begin{cases}
 \|\beta\|_\T,&\sigma=1,\\
 \|\beta-1/2\|_\T,&\sigma=-1.
 \end{cases}
\]
Then
\begin{equation}
 \frac83d_\sigma(\beta)^2\leq\frac13-\sigma L(\mathbf b)\leq8d_\sigma(\beta)^2.
 \label{arc:phasegap}
\end{equation}
Consequently $|L|=1/3$ exactly when a unit relation exists and
$\beta\in\{0,1/2\}$; the two values give $L=1/3$ and $L=-1/3$, respectively.
In particular, $|L|\geq1/3-\eta>1/4$ forces an exact unit relation and
distance at most $\sqrt{3\eta/8}$ from the corresponding extremal phase.
\end{theorem}

For instance, if all four characters are the same, then
$(1,-1,-1,1)$ is a unit relation. Zero phases give $L=1/3$.
The signed phase controls the deficit without determining the whole
integral. With these same four characters on the circle, the phase vectors
$(1/8,0,0,0)$ and $(1/8,1/8,-1/8,0)$ both give $\beta=1/8$.
Their integrals are $1/4$ and $5/24$, respectively, by the phase
formula \eqref{arc:spline} below.
The theorem allows different characters and makes no bound on their
frequencies. The gap $1/4$ is used as a uniform separation; we do not
claim that it is the best constant in the class without unit relations.

\paragraph{Comparison with cosine-sign agreement.}
Dou et al.\ \cite{DouEtAl} and Zang et al.\ \cite{ZangEtAl} study
integer-frequency cosine signs with one common circle parameter.
Pair correlations in that model need not vanish. Here any two
directions $u_i,u_j$ are independent, as verified below, so the
probability that the four signs in \eqref{arc:average} agree is
$(1+L(\mathbf b))/8$. The two optimisation problems therefore retain different
lower-order correlations.

The translation-and-doubling argument of
\cite[Proposition~3.9]{ZangEtAl} does give part of the lower bound
in a specific subclass. We record its transfer explicitly. Put
$G=K^2$, $F_{\mathbf b}(z)=\prod_iS(u_i(z)+b_i)$, and suppose there is
$q\in G$ such that $u_i(q)\in\{1/4,3/4\}$ for every $i$.
The scalar identity
$S(t)S(t+c)=S(2t+c)$ for $c\in\{1/4,3/4\}$ gives, almost everywhere,
\[
 F_{\mathbf b}(z)F_{\mathbf b}(z+q)=F_{2\mathbf b}(2z+q).
\]
Translation and doubling preserve Haar measure on $G$, and hence
\[
 0\leq\int_G(1\pm F_{\mathbf b}(z))(1\pm F_{\mathbf b}(z+q))\,dz
       =1\pm2L(\mathbf b)+L(2\mathbf b).
\]
At $\mathbf b=\mathbf 0$ this gives $L(\mathbf 0)\geq-1/3$. It also applies when the phases
are absorbed by a common translation, $b_i=u_i(z_0)$.
For example, if $K=\T$ and $\chi_i(x)=w_i x$ with every $w_i$ odd,
take $q=(1/4,0)$.

The condition on $q$ is not automatic. For weights $(4,1,2,1)$,
the relation $(1,-8,2,0)$ among the $u_i$ has odd coefficient sum,
which contradicts $2u_i(q)=1/2$ for every $i$.
Moreover, at arbitrary phases the displayed inequalities couple
$L(\mathbf b)$ to $L(2\mathbf b)$ and do not give the two-sided bound or its equality
classification. This compact-group transfer is a deduction from the
argument of Zang et al.; the phase and frequency analysis below
establishes the full theorem.

\subsection{The relation lattice and absolute convergence}

Let
\[
 \mathcal R=\left\{m\in\Z^4:\sum_{i=0}^3m_i u_i=0\right\}.
\]
Any two $u_i,u_j$ are linearly independent over $\Q$: subtracting $i$
times the first component of a relation from the second gives
$(j-i)m_j\chi_j=0$, and the dual of a connected group is torsion-free.
Thus $\operatorname{rank}\mathcal R\leq2$, and the coordinates on any
two sites determine a relation uniquely.

The nonzero Fourier coefficients of $S$ are
\begin{equation}
 \widehat S(m)=\frac{2\sin(\pi m/2)}{\pi m},
 \qquad m\text{ odd}.
 \label{arc:fourier}
\end{equation}
It follows that
\begin{equation}
 L(\mathbf b)=\sum_{\substack{m\in\mathcal R\\m_i\ {\rm odd}}}
       \prod_{i=0}^3\widehat S(m_i)\,
                  e^{2\pi i\sum_i m_i b_i}.
 \label{arc:lattice}
\end{equation}
This series is absolutely convergent. For a partition into two pairs,
Cauchy--Schwarz bounds the sum of its absolute values by the product
of two square roots of sums of squared pair coefficients. Each sum is
at most one by Parseval and the uniqueness of completion.
One may therefore first use the Fej\'er approximants of $S$ and then
pass to \eqref{arc:lattice}.

If the lattice has rank zero, the sum vanishes. At rank one, either it
has no relation with all coordinates odd or these relations are the odd
multiples of a primitive odd vector $R$. Since
$\sum_{k\ {\rm odd}}k^{-4}=\pi^4/48$, with both signs counted,
\begin{equation}
 |L|\leq\frac1{3\prod_i|R_i|}.
 \label{arc:rankone}
\end{equation}
This is at most $1/9$ unless $R$ is a unit relation.

At rank two all $\chi_i$ are commensurable. Indeed, if two of them were
independent, writing a third $u_k$ as a rational combination of the
corresponding two directions and subtracting the coordinate equations
would force both coefficients to vanish. The finitely generated subgroup generated
by the four characters is therefore a free abelian group of rank one.
We may write $\chi_i=w_i\chi$, with $w_i$ positive integers after
replacing $(\chi_i,b_i)$ by $(-\chi_i,-b_i)$ where necessary.
The relation equations become
\begin{equation}
 \sum_iw_i m_i=0,\qquad\sum_i i w_i m_i=0.
 \label{arc:weightrelations}
\end{equation}

\subsection{A unit relation and a periodised simplex density}

Orient each $(u_i,b_i)$ by the chosen unit relation, so that the sum of the oriented phases is $\beta$ and
$\boldsymbol 1=(1,1,1,1)\in\mathcal R$.
At rank two, a basis of the integer relation lattice is
$\boldsymbol 1,v$, where $v_0=0$ and $v_1,v_2,v_3$ have greatest
common divisor one. To see this, subtract the first coordinate times
$\boldsymbol 1$ from any relation. The remaining rank-one kernel is
saturated and hence has a primitive generator.
The four $v_i$ are distinct; otherwise subtracting a multiple of
$\boldsymbol 1$ would give a nonzero relation supported on at most two
sites. The odd relations are precisely
\[
 m_i=k+2jv_i,\qquad k\text{ odd},\quad j\in\Z.
\]
Write
\[
 u=\sum_i b_i\pmod1,\quad
 a=2\sum_i v_i b_i+\frac12\sum_i v_i\pmod1.
\]
Changing all phase signs if necessary, take $0\leq u\leq1/2$ and set
$w=2u$. The contribution from $j=0$ is
\begin{equation}
 M(w)=\frac{16}{\pi^4}
       \sum_{k\ {\rm odd}}\frac{e^{\pi i k w}}{k^4}
     =\frac13-2w^2+\frac43w^3,\qquad 0\leq w\leq1.
 \label{arc:line}
\end{equation}

Let $B_3(t)=t^3-\frac32t^2+\frac12t$ on $[0,1]$, extended periodically.
For $0<w<1$, partial fractions in $k$ give
\begin{equation}
 L=M(w)+\frac43[v_0,v_1,v_2,v_3]\bigl(B_3(a-w\,\cdot)\bigr).
 \label{arc:divided}
\end{equation}
Here $[v_0,v_1,v_2,v_3]f=\sum_i f(v_i)/\prod_{\ell\ne i}(v_i-v_\ell)$.
For completeness, the identities used in the calculation are
\[
 \prod_i(k+2jv_i)^{-1}
 =-\frac1{(2j)^3}\sum_i
       \frac1{\prod_{\ell\ne i}(v_i-v_\ell)(k+2jv_i)},
\]
\[
 \sum_{k\ {\rm odd}}\frac{e^{2\pi iku}}k=\frac{i\pi}{2}
 \quad(0<u<1/2),\qquad
 \sum_{j\ne0}\frac{e^{2\pi ijx}}{j^3}
                  =\frac{4\pi^3i}{3}B_3(x).
\]
The first series is taken symmetrically. The product of the four sine
factors in \eqref{arc:fourier} contributes
$(-1)^{j\sum_i v_i}$, already included in $a$.
Absolute convergence of \eqref{arc:lattice} and convergence of the
resulting $j^{-3}$ series justify the grouping.

Let $\Theta$ be uniform on the simplex
$\{\Theta_i\geq0:\sum_i\Theta_i=1\}$, and let $b_v$ be the density of
$V=\sum_i\Theta_i v_i$. This density is continuous, compactly supported,
and unimodal. Its values are proportional to areas of parallel
sections of a tetrahedron; Brunn--Minkowski makes the square root of
the section area concave. The four distinct knots ensure continuity
and zero boundary values.
The Genocchi--Hermite formula \cite[Section~9]{deBoor} reads
\[
 [v_0,v_1,v_2,v_3]f=\frac16\E f'''(V).
 \]
Apply it to $f(t)=e^{2\pi i kt}$ for $k\in\Z\setminus\{0\}$.
The divided difference is zero because the knots are integers.
Thus the periodisation of $b_v$ has all nonconstant Fourier
coefficients zero, and by continuity
\begin{equation}
 \sum_{n\in\Z}b_v(t-n)=1\qquad(t\in\R).
 \label{arc:periodone}
\end{equation}

The third distributional derivative of periodic $B_3$ is
$6-6\sum_{n\in\Z}\delta_n$. Mollifying, applying Genocchi--Hermite,
and using the continuity of $b_v$ converts \eqref{arc:divided} into
\begin{equation}
 L=\frac13-2w^2+\frac43w^3D_w(a),\qquad
 D_w(a)=\frac1w\sum_{n\in\Z}b_v((a-n)/w).
 \label{arc:spline}
\end{equation}
For $0<w\leq1$,
\begin{equation}
 0\leq D_w(a)\leq\frac1w.
 \label{arc:densitybound}
\end{equation}
To prove the upper bound, bracket a mode $t$ of $b_v$ by two consecutive
points $A\leq t\leq B$ of the grid of spacing $1/w$.
The intervals $[A,t]$ and $[t-1,B-1]$ intersect. For $s$ in their
intersection, each point of $s+\Z$ lies between the corresponding
point of the coarser grid and the mode, on its respective side.
Unimodality bounds the coarse-grid sum by
$\sum_n b_v(s+n)=1$.

Equations \eqref{arc:spline}--\eqref{arc:densitybound} yield
\[
 \frac23w^2\leq\frac13-L\leq2w^2.
\]
Continuity of translations in $L^1$ includes the endpoints $w=0,1$.
At rank one the same bounds follow directly from \eqref{arc:line}.
Replacing one phase by its translate by $1/2$ changes the sign of $L$.
This proves \eqref{arc:phasegap} whenever a unit relation exists.

\subsection{The gap when there is no unit relation}

The rank-zero and rank-one cases were settled above, so the relation
lattice now has rank two. We give the reduction to four small finite
lattice problems explicitly.
The calculations left by the reduction use rational arithmetic only and
are specified in Appendix~\ref{app:finite}.

For distinct sites $i,j$ with complement $k,\ell$, put
$U_{k\ell}=\Z u_k+\Z u_\ell$ and work in the group generated by the
directions modulo $2U_{k\ell}$. Set
\[
 \delta=[u_k+u_\ell],\qquad
 \alpha=[u_i],\qquad \beta=[u_j]-\delta .
\]
Since $2\delta=0$, two odd integers $m,n$ extend to an odd relation
exactly when $m\alpha+n\beta=0$. Give odd integers the probability law
\[
 p(m)=\frac4{\pi^2m^2},
\]
and let $P_{ij}$ be the probability of this event for independent
$m,n$. Cauchy--Schwarz in \eqref{arc:lattice} gives
\begin{equation}
 |L|^2\leq P_{ij}P_{k\ell}.
 \label{arc:pairCS}
\end{equation}

If $\langle\alpha\rangle\ne\langle\beta\rangle$, one coordinate must be
divisible by an integer $d>1$, or must vanish if the relevant quotient
order is infinite. Even $d$ gives zero probability; odd $d$ gives
probability $d^{-2}\leq1/9$.
If the cyclic subgroups coincide and $\beta=\pm\alpha$, an odd
relation exists whose two coordinates on the chosen pair have absolute
value one. Otherwise the common order $N$ is finite and
$\beta=q\alpha$ for a unit $q\not\equiv\pm1\pmod N$.
With $Q=N$ for even $N$ and $Q=2N$ for odd $N$, the masses on odd
residue classes are
\begin{equation}
 p_Q(r)=\frac4{Q^2\sin^2(\pi r/Q)}.
 \label{arc:residuemass}
\end{equation}
For $Q\geq12$, the largest mass outside $\pm1$ is at most $1/18$.
The two entries at $\pm1$ and all remaining entries together then give
$P_{ij}\leq1/9$. The exceptional possibilities are
$P_{ij}=13/125$ at $Q=10$ and $P_{ij}=1/8$ at $Q=8$.
Thus a pair without a relation unit on that pair always has
$P_{ij}\leq1/8$.

If all six pairs admitted a relation unit on that pair,
Appendix~\ref{app:finite} would force the existence of a global unit
relation. Hence, in the absence of a global unit relation, at least one
pair fails the test. Choose such a pair.
Suppose, towards a contradiction, that $|L|>1/4$. Then
\begin{equation}
 P_{ij}>\frac1{16},\qquad P_{k\ell}>\frac12.
 \label{arc:contradictionrange}
\end{equation}
A projection of the odd-integer law onto a cyclic element of order
greater than two has every atom of mass at most $1/2$, by
\eqref{arc:residuemass}; infinite order is covered directly.
Conditioning on either coordinate shows that $P_{k\ell}>1/2$ forces
both relevant orders to be at most two. Odd multiples are then fixed,
so $P_{k\ell}=1$. Comparing two compatible pairs differing by two in
one coordinate gives
$U_{k\ell}\subset U_{ij}$, since the ambient group is torsion-free.

If $\langle\alpha\rangle\ne\langle\beta\rangle$, the divisibility order
in the preceding argument must be three, by \eqref{arc:contradictionrange}.
Conditionally on $3\mid m$, the law of $m/3$ is again $p$.
The compatibility probability for $3\alpha,\beta$ is therefore
$9P_{ij}>1/2$; these two elements have order at most two and coincide.
The quotient $U_{ij}/2U_{k\ell}$ is generated by an element of order
three or six and an element of order at most two. It surjects onto
$U_{ij}/2U_{ij}\simeq(\Z/2\Z)^2$, and its order is divisible by three.
It consequently has order twelve, giving
\begin{equation}
 [U_{ij}:U_{k\ell}]=3.
 \label{arc:indexthree}
\end{equation}
The argument is unchanged if the divisibility condition is on $n$.

If the cyclic subgroups coincide, the quotient is generated by
$\alpha$ of order $N$ and $\delta$ of order at most two.
Surjectivity onto $(\Z/2\Z)^2$ forces $N$ even,
$\delta\notin\langle\alpha\rangle$, and quotient order $2N$.
Thus $[U_{ij}:U_{k\ell}]=N/2$.
For $8\leq N\leq22$ even, the exact finite Fourier identity
\begin{equation}
 P_{ij}=\frac1N\sum_{v=0}^{N-1}
     \left(1-4\|v/N\|_\T\right)
     \left(1-4\|qv/N\|_\T\right)
 \label{arc:finiteFourier}
\end{equation}
leaves only $N=8,10,14$ when $P_{ij}>1/16$.

For even $N\geq24$, the distances of $q$ and $q^{-1}$ from zero are
at least three, and one is at least five: if both were three, $N$
would divide $9-1$ or $9+1$. Writing $p_j=p_N(j)$, separate the
terms whose input or output is $\pm1$ and use Cauchy--Schwarz on the
rest. This gives
\[
 P_{ij}\leq 2p_1(p_3+p_5)+2p_3^2+
                p_5(1-2p_1-2p_3)<\frac1{16}.
\]
The last strict inequality follows from the rational bounds
\[
 p_1<\frac{409}{1000},\quad
 p_3<\frac{19}{400},\quad p_5<\frac{19}{1000},\quad
 1-2p_1-2p_3<\frac{51}{500}.
\]
For the first three, $N\sin(\pi j/N)$ increases with $N\geq2j$ and
$\sin x\geq x-x^3/6$ suffices at $N=24$; the last follows from
$p_j\geq4/(\pi j)^2$. The rational estimates
$314159/100000<\pi<22/7$ make all four bounds explicit.

Only the indices $3,4,5,7$ remain. The exhaustive rational calculation
in Appendix~\ref{app:finite} gives, in every configuration without a
unit relation,
\[
 \min_{\{i,j\}\sqcup\{k,\ell\}=\{0,1,2,3\}}
        P_{ij}P_{k\ell}<\frac1{16}.
\]
This contradicts \eqref{arc:pairCS} and $|L|>1/4$.
Finally, two different unit relations not equal up to sign would
have a sum or difference supported on at most two sites. Pairwise
independence excludes this. The theorem is proved.

\begin{corollary}[A consequence of individual near extremality]
\label{arc:nearU3}
In a sequence of totally ergodic systems, let $F_0,\ldots,F_3$ be
centred real functions bounded by one. If all four values
$\|F_i\|_{U^3}^8$ tend to $1/3$, then
\[
 \limsup|\Lambda(F_0,F_1,F_2,F_3)|\leq\frac13.
\]
More generally, writing $\mathcal S$ for the semicircle signs of the
Kronecker factor,
\begin{equation}
 \sum_{i=0}^3\inf_{S_i\in\mathcal S}\|F_i-S_i\|_1
             \geq \bigl(|\Lambda(F_0,F_1,F_2,F_3)|-1/3\bigr)_+.
 \label{arc:L1distance}
\end{equation}
\end{corollary}

\begin{proof}
Replacing the four profiles costs at most the sum of their $L^1$
distances, by telescoping and invariance of $\mu$.
For Kronecker-measurable signs the average is \eqref{arc:average}.
Theorem~\ref{arc:main} gives \eqref{arc:L1distance}, and the uniform
stability theorem in Section~\ref{sec:u3} gives the first assertion.
\end{proof}
\section{Exact central envelopes and their realisation}
\label{sec:central}

The Kronecker projections of four profiles retain their horizontal dependence
but forget the variation inside a nilpotent fibre. We determine the largest
and smallest possible contributions of that variation, and then realise the
result without allowing one colour to read another colour's position.

\subsection{Four real functions on a parallelogram}

We record a four-function consequence of the relaxed Riesz--Sobolev
inequality of Christ and Iliopoulou \cite[Theorem~1.5]{ChristIliopoulou},
in a form adapted to real profiles with prescribed means.

For $m\in[-1,1]$, let
\[
 A_m(t)=2\1_{\{\|t\|_\T\leq(1+m)/4\}}-1.
\]
It has mean $m$, and, for $n\ne0$, Fourier coefficient
\begin{equation}
 a_n(m)=\frac{2\sin(\pi n(1+m)/2)}{\pi n}.
 \label{central:coeff}
\end{equation}
For $\delta\in\{0,1/2\}$ and $\mathbf m=(m_0,m_1,m_2,m_3)$ define
\begin{equation}
 U_\delta(\mathbf m)=\prod_{i=0}^3m_i+
       \sum_{n\ne0}e^{2\pi in\delta}\prod_{i=0}^3a_n(m_i).
 \label{central:U}
\end{equation}
The series converges absolutely and uniformly on $[-1,1]^4$.

\begin{lemma}[The real four-function rearrangement]
\label{central:rearrangement}
Let $C$ be a compact connected abelian group and let
$f_i:C\to[-1,1]$ have means $m_i$. Then
\begin{equation}
 U_{1/2}(\mathbf m)
 \leq\int_{C^3}f_0(s)f_1(t)f_2(w)f_3(s-t+w)\,ds\,dt\,dw
 \leq U_0(\mathbf m).
 \label{central:localbounds}
\end{equation}
Both functions $U_\delta$ are $1$-Lipschitz for the $\ell^1$ distance
on the four means.
\end{lemma}

\begin{proof}
Write $p_i=(1+f_i)/2$ and $\alpha_i=\int p_i$.
Let $I_{\alpha_i}$ be the centred circle interval of length $\alpha_i$.
The positive four-function integral is
\[
 \int_C(p_0*p_2)(z)(p_1*p_3)(z)\,dz.
\]
For every measurable set $E$, the relaxed rearrangement theorem
\cite[Theorem~1.5]{ChristIliopoulou} bounds
$\int_Ep_0*p_2$ by the integral of
$\1_{I_{\alpha_0}}*\1_{I_{\alpha_2}}$ over a centred interval of measure
$|E|$. The same statement holds for $p_1*p_3$.
Layer-cake integration first rearranges the latter convolution and
then uses that the former interval convolution is symmetric decreasing.
It follows that
\[
 \int_C(p_0*p_2)(p_1*p_3)
 \leq
 \int_\T(\1_{I_{\alpha_0}}*\1_{I_{\alpha_2}})
          (\1_{I_{\alpha_1}}*\1_{I_{\alpha_3}}).
\]
This use of the direct inequality needs no strict admissibility of the
four masses. Every proper subset of the four parallelogram coordinates
is Haar independent. When $\prod_i(2p_i-1)$ is expanded, all terms of
degree less than four are therefore fixed by the means. Only the
positive quartic term is changed by the rearrangement. The resulting
upper bound is the integral of the four $A_{m_i}$, which is $U_0$ by
Fourier expansion.

Apply the upper bound after replacing $f_0$ by $-f_0$.
The identity $a_n(-m)=(-1)^{n+1}a_n(m)$ gives
$-U_0(-m_0,m_1,m_2,m_3)=U_{1/2}(\mathbf m)$.
On the trivial group the upper bound follows instead from the
nonnegative covariance of two symmetric decreasing interval
convolutions; the lower bound follows by the same sign change.

Finally, the centred intervals are nested and
$\|A_m-A_{m'}\|_1=|m-m'|$.
Use the integral representation with the first argument translated
by $\delta$ and telescope the four factors. Each argument is Haar
distributed, giving the stated Lipschitz constant.
\end{proof}

The envelope has a finite formula useful for exact calculations.
Set $\alpha_i=(1+m_i)/2$, $A=\sum_i\alpha_i$, and
\begin{equation}
 T_4(\boldsymbol\alpha)
 =\frac16\sum_{q=-2}^2\ \sum_{J\subset\{0,1,2,3\}}
       (-1)^{|J|}
       \left(q+\frac A2-\sum_{j\in J}\alpha_j\right)_+^3.
 \label{central:finiteformula}
\end{equation}
Then
\begin{equation}
 U_0(\mathbf m)=\prod_i m_i+
             16\left(T_4(\boldsymbol\alpha)-\prod_i\alpha_i\right).
 \label{central:finiteU}
\end{equation}
Indeed the convolution of four centred interval indicators on the line
is the truncated-power expression inside \eqref{central:finiteformula}.
Its support lies in $[-2,2]$; periodisation gives its value at zero
on the circle. Thus $U_0$ is piecewise cubic and can be evaluated
exactly at rational means.

\subsection{Why these fibres occur in a totally ergodic system}
\label{central:factor}

We spell out the structural input because the means and the three
central parameters must belong to the same progression measure.

\begin{lemma}[Central disintegration of a four-term average]
\label{central:disintegration}
Let $(X,\mu,T)$ be a totally ergodic standard invertible system, let
$K$ be its Kronecker factor, and let
$m_i=\E(F_i\mid K)$ for four real functions $|F_i|\leq1$.
Then
\begin{equation}
 \int_{K^2}U_{1/2}\bigl((m_i(x+ih))_{i=0}^3\bigr)\,dx\,dh
 \leq\Lambda(F_0,F_1,F_2,F_3)
 \leq
 \int_{K^2}U_0\bigl((m_i(x+ih))_{i=0}^3\bigr)\,dx\,dh.
 \label{central:globalbounds}
\end{equation}
\end{lemma}

\begin{proof}
First suppose that $X=G/\Gamma$ is a totally ergodic two-step nilsystem,
with translation $\tau$. We use the usual presentation
$G=\langle G^0,\tau\rangle$. The group $G$ need not be connected.
Its commutator group $G_2$ is connected, and
$K=G/(G_2\Gamma)$ is the Kronecker factor
\cite[Theorem~4.1(4),(6)]{BergelsonHostKra}.
Put $C=G_2/(G_2\cap\Gamma)$, a compact connected abelian group.

The averaged progression measure is Haar measure on the
Hall--Petresco nilmanifold
\cite[Proposition~4.7 and Appendix~B]{FrantzikinakisHost}.
In step two its configurations are represented by
\[
 (a_0a_1^i a_2^{\binom i2})_{i=0}^3,
 \qquad a_0,a_1\in G,\quad a_2\in G_2.
\]
Projection to the abelian quotient gives the Haar pair $(x,h)\in K^2$.
Over a fixed pair, the central configurations form a torsor under $C^3$,
whose action on the four coordinates is
\begin{equation}
 (z,t,v)\longmapsto\bigl(z+it+\tbinom i2v\bigr)_{i=0}^3 .
 \label{central:jet}
\end{equation}
Here is the fibre identification. Two configurations with the same
horizontal pair have their first two parameters equal modulo
$G_2\Gamma$. Choose $\gamma_0,\gamma_1\in\Gamma$ and right-multiply
one configuration by $(\gamma_0\gamma_1^i)_{i=0}^3$ so that coordinates
$0,1$ agree modulo $G_2$. Their degree-one images in $G/G_2$ then
agree at every coordinate. The coordinatewise quotient lies in $G_2$.
Centrality then makes this quotient a quadratic sequence of the form
\eqref{central:jet}. Its lattice stabiliser is
$(G_2\cap\Gamma)^3$: coordinates $i=0,1,2$ give a triangular integer
matrix with diagonal entries one. Invariance of the conditional
measure makes it Haar on this torsor. After choosing an origin,
$z,t,v$ are independent Haar variables. The choices of origins in
the four fibres may depend on $(x,h)$; this only translates the four
local functions and preserves their means.

On a connected group, any three of the four expressions in
\eqref{central:jet} are Haar independent. The corresponding integer
evaluation matrix has determinant $1$ or $3$, hence is surjective.
The fourth coordinate obeys
$Q_3=Q_0-3Q_1+3Q_2$.
For $j=1,2$, put $\bar f_j(u)=\E(f_j(q)\mid 3q=u)$. Since
multiplication by three preserves Haar measure, conditioning gives
the parallelogram integral
\[
 \int_{C^3}f_0(s)\bar f_1(t)\bar f_2(w)f_3(s-t+w)\,ds\,dt\,dw.
\]
This conditioning preserves the bound one and the means $m_i(x+ih)$.
Lemma~\ref{central:rearrangement} gives the asserted bounds in each
fibre, and integration proves \eqref{central:globalbounds}.

For a general system, the factor $Z_2$ is characteristic for the
three moving functions in \eqref{eq:intro:Lambda}
\cite[Lemma~4.3 and Theorem~12.1]{HostKra}.
After those functions are projected, their product is $Z_2$-measurable,
so $F_0$ may also be projected.
The factor $Z_2$ is an inverse limit of two-step nilsystems
\cite[Theorem~10.1]{HostKra}, and all its factors inherit total
ergodicity. Approximate the four projected functions by their
conditional expectations on an increasing sequence of these factors.

The Kronecker factors $K_j$ of these stages generate $K$.
Indeed, an eigenfunction has a nonzero projection to some sufficiently
large stage; that projection is an eigenfunction with the same
eigenvalue, and ergodicity makes the eigenspace one-dimensional.
Thus $m_{i,j}=\E(F_i\mid K_j)\to m_i$ in $L^1$.
The progression averages converge by telescoping four bounded
factors, and the integrals of $U_\delta$ converge by the Lipschitz
bound in Lemma~\ref{central:rearrangement}. This proves the result.
\end{proof}

\subsection{One extension realises the entire interval}

\begin{theorem}[Prescribed horizontal functions]
\label{central:realization}
Let $x\mapsto x+a$ be a totally ergodic rotation of a compact
connected metrizable abelian group $K$, and let
$m_i:K\to[-1,1]$ be measurable.
There is a totally ergodic extension on $K\times\T^2$ whose full
Kronecker factor is the rotation on $K\times\T$ such that every
value in the closed interval in \eqref{central:globalbounds} is
realised by binary profiles $F_0,\ldots,F_3$ on this one extension,
with
\[
 \E(F_i\mid K\times\T)(x,y)=m_i(x),\qquad 0\leq i\leq3.
\]
Thus the prescribed functions are pulled back from $K$ and do not
depend on the added horizontal coordinate. The two integrated bounds
are optimal over the class of extensions allowing this enlargement
and preserving these prescribed projections.
\end{theorem}

\begin{proof}
The dual of $K$ is countable. Choose $\alpha\in\T$ so that the
rotation by $(a,\alpha)$ on $K\times\T$ is totally ergodic.
This excludes only countably many values of $\alpha$.
On $K\times\T^2$ define
\begin{equation}
 T(x,y,z)=(x+a,y+\alpha,z+y),\qquad
 F_i(x,y,z)=A_{m_i(x)}(d_i z+b_i),\quad d=(1,3,3,1).
 \label{central:skewshift}
\end{equation}
The Kronecker factor of $T$ is precisely $(x,y)$.
To verify this, expand an eigenfunction in Fourier characters of
$K\times\T^2$. A nonzero vertical frequency would force coefficients
of the same absolute value along an infinite arithmetic progression
of frequencies in $y$, contradicting square summability.
The same argument applies to every power $T^r$.
All remaining eigenfunctions belong to the rotation by $(a,\alpha)$;
every power of this rotation is ergodic. Hence $T$ is totally
ergodic and the conditional means of the $F_i$ on its Kronecker
factor are $m_i(x)$.

At time $in$, the central coordinate is
\[
 z+i\left(ny+\binom n2\alpha\right)+\binom i2 n^2\alpha .
\]
For each nonzero $n$, integration in $y$ makes the middle parameter
uniform and independent of $x,z$.
The pair $(na,n^2\alpha)$ is equidistributed on $K\times\T$:
on any nontrivial character, either the quadratic coefficient is
irrational, or the remaining linear character of the totally
ergodic rotation is irrational. Weyl's criterion applies.
Thus the average has the same three independent central Haar
parameters as \eqref{central:jet}, independent of the horizontal
pair $(x,h)$.

For the four weighted coordinates $d_iQ_i$, the character relations
are exactly the integer multiples of $(1,-1,1,-1)$.
Taking $b_0=\delta$ and $b_1=b_2=b_3=0$ therefore gives
\[
 \int_{K^2}U_\delta((m_i(x+ih))_{i=0}^3)\,dx\,dh
\]
at $\delta=0$ and $\delta=1/2$. Dependence on $\delta$ is continuous
in $L^1$, so every value between these endpoints occurs on the same
system. Approximation of the bounded measurable profiles by
continuous functions in $L^1$ justifies the equidistribution step:
all single-coordinate marginals are Haar, and the telescoping error
is bounded by the sum of the four $L^1$ errors.
\end{proof}

\begin{remark}[Reduction of the free optimisation to a circle]
\label{central:circle}
The supremum of $\int_{K^2}U_0((m_i(x+ih))_i)$ over centred bounded
real $m_i$ and connected compact metrizable groups can be approximated
using $K=\T$. To see this, approximate the four functions by bounded
centred trigonometric polynomials on a finite-dimensional torus
$\T^d$. Positive convolution kernels preserve both constraints.
Pull them back by
$t\mapsto(t,Nt,\ldots,N^{d-1}t)$. For each fixed Fourier support,
the means are preserved when $N$ is sufficiently large; the
pushforwards of one and of two independent circle variables tend
to Haar by character orthogonality. Continuity and the Lipschitz
bound for $U_0$ finish the argument.
This reduces the free optimisation problem but does not compute
its value.
\end{remark}

\subsection{The exact envelope at a fixed horizontal amplitude}

Suppose $m_i=rS_i$, $0\leq r\leq1$, where the $S_i$ are arbitrary
binary horizontal profiles, and put
$L=\int_{K^2}\prod_iS_i(x+ih)$.
Let $v=\min(r,1-r)$ and set
\begin{align}
 E(r)&=\frac23v^3-v^4,&
 Q(r)&=\frac13(1-r)^3(1+3r),\nonumber\\
 B(r)&=r^4+E(r),&
 O(r)&=Q(r)-E(r).
 \label{central:amplitudecomponents}
\end{align}
Changing $r$ to $-r$ preserves $a_n(r)$ for odd $n$ and reverses
its sign for even $n$. The sum of the fourth powers of the even
nonzero coefficients is $E(r)$: these coefficients are those of a
circle interval of length $r$, and its nonconstant convolution
energy is $2v^3/3-v^4$.
The sum over all nonzero coefficients is $Q(r)$, by the fixed-mean
$U^2$ formula of Section~\ref{sec:u3}. The attainable interval is
therefore exactly
\begin{equation}
 [\,B(r)L-O(r),\ B(r)L+O(r)\,].
 \label{central:amplitudeinterval}
\end{equation}

\begin{corollary}[Semicircle horizontal projections]
\label{central:amplitude}
If every $S_i$ is a semicircle sign of a nonzero character, the
maximum possible absolute value, over all characters, phases and
central fluctuations, is
\begin{equation}
 M(r)=O(r)+\frac{B(r)}3=
 \begin{cases}
 \displaystyle\frac13-2r^2+\frac{20}{9}r^3,
          &0\leq r\leq1/2,\\[4pt]
 \displaystyle\frac59-\frac43r+\frac23r^2+\frac49r^3,
          &1/2\leq r\leq1.
 \end{cases}
 \label{central:M}
\end{equation}
It is attained. In particular, $M(0)=M(1)=1/3$,
$M(1/2)=1/9$, and its minimum is
\[
 M\left(\frac{\sqrt5-1}{2}\right)=\frac{12-5\sqrt5}{9}.
\]
\end{corollary}

\begin{proof}
Theorem~\ref{arc:main} gives $|L|\leq1/3$; taking the same
semicircle sign with zero phase at all sites gives equality.
Theorem~\ref{central:realization} then attains the upper endpoint
of \eqref{central:amplitudeinterval} for this very choice of
horizontal functions. The formulas follow by substitution and
differentiation.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=.83\linewidth]{amplitude.pdf}
\caption{The exact four-profile envelope when every Kronecker projection
is a semicircle sign with common amplitude $r$. Central freedom is
included in the optimisation. The curve is the polynomial formula
\eqref{central:M}; it is not a simulation.}
\label{fig:amplitude}
\end{figure}

This result is robust at the level of the horizontal means alone.
For arbitrary $m_i=\E(F_i\mid K)$, the Lipschitz bound yields
\begin{equation}
 |\Lambda(F_0,F_1,F_2,F_3)|
 \leq M(r)+\sum_{i=0}^3
        \inf_{S_i\in\mathcal S}\|m_i-rS_i\|_{L^1(K)}
 \qquad(0<r\leq1),
 \label{central:robust}
\end{equation}
whenever the semicircle class $\mathcal S$ is nonempty.
At $r=0$ the same argument gives
$|\Lambda|\leq1/3+\sum_i\|m_i\|_1$, without a nontriviality
assumption on $K$. The error terms pay for arbitrary central
fluctuations, because those fluctuations have already been
optimised in \eqref{central:globalbounds}.
\section{Seven profiles on one quadratic Haar jet}\label{env:seven}\label{sec:seven}

A four-function rearrangement is not automatically compatible with a second
rearrangement sharing two of its functions.  The configuration considered here
has a useful exception: a single choice of characters makes three quartic
rearrangements sharp at once.  This permits an exact comparison between the
means of seven profiles and the correlations of those same profiles.  The
comparison distinguishes one septuple from a probabilistic mixture of
septuples.

Let $Z$ be a compact connected abelian group, with normalized Haar measure.
For independent Haar variables $t_0,t_1,t_2$, put
\begin{equation}\label{env:jet}
 Q_i=t_0+it_1+\binom{i}{2}t_2,\qquad 0\leq i\leq6.
\end{equation}
For real measurable functions $F_i:Z\to[-1,1]$, write
$\mu_i=\int_ZF_i$.  Given $\sigma\in\{-1,1\}$, define
\begin{equation}\label{env:defect}
 D_\sigma(z_0,\ldots,z_6)
 =\frac{2-\sigma(z_0z_2z_4z_6+z_0z_1z_2z_3+z_3z_4z_5z_6-z_1z_5)}4
\end{equation}
and
\begin{equation}\label{env:Dd}
 D=D_\sigma(\mu_0,\ldots,\mu_6),\qquad
 d=\mathbb ED_\sigma(F_0(Q_0),\ldots,F_6(Q_6)),\qquad
 a=\mu_1,\quad b=\mu_5.
\end{equation}
We call positions $1$ and $5$ the anchors.  The two numbers $a,b$ always
refer to means in this very same Haar jet.

The function $D_\sigma$ takes values in $[0,1]$.  Indeed, at a
vertex of the sign cube, if $A,B,C$ are its three quartic products, its
pair product is $ABC$, and $A+B+C-ABC$ is either $-2$ or $2$.
Multiaffine interpolation gives the assertion on the entire cube.
Changing the signs of $F_0$ and $F_5$ reverses $\sigma$, with $b$ replaced
by $-b$.

\subsection{Three compatible rearrangements}\label{env:compatibility}

For $x\in[-1,1]$, let
\[
 h_x=2\mathbf1_{I_{(1+x)/2}}-1,
\]
where $I_s$ is the centered interval of length $s$ in $\mathbb T$.
The four-function rearrangement of Lemma~\ref{central:rearrangement} gives
\[
 \int_{Z^3}f_0(s)f_1(t)f_2(w)f_3(s-t+w)
 \leq \varphi(x_0,x_1,x_2,x_3),
\]
where $x_i=\int f_i$ and
\begin{equation}\label{env:phi}
 \varphi(x_0,x_1,x_2,x_3)
 =\int_{\mathbb T}(h_{x_0}*h_{x_2})(z)
                         (h_{x_1}*h_{x_3})(z)\,dz.
\end{equation}
The right-hand side is symmetric in its four arguments.  This symmetry
also follows from its Fourier expression and the evenness of $h_x$.

Here is why this rearrangement applies simultaneously.  On any four-term
progression of indices, the first three phases in \eqref{env:jet} are
independent Haar variables, and the fourth satisfies
$Q_{r+3q}=Q_r-3Q_{r+q}+3Q_{r+2q}$.  The relevant integer matrix has
nonzero determinant $q^3$; it is surjective on $Z^3$ because multiplication
by a nonzero integer is surjective on a connected compact abelian group.
Conditioning the two middle functions under multiplication by $3$ turns
the correlation into the displayed parallelogram form, without changing
their means or their bounds.

For the progressions $(0,2,4,6)$, $(0,1,2,3)$ and $(3,4,5,6)$, the
multipliers
\begin{equation}\label{env:multipliers}
 (k_0,\ldots,k_6)=(1,3,3,1,3,3,1)
\end{equation}
have the order $(1,3,3,1)$ in each progression.  Therefore the seven
functions $F_i(z)=h_{\mu_i}(k_i\chi(z))$, with any nonzero continuous
character $\chi:Z\to\mathbb T$, attain all three upper bounds
simultaneously.  The character is surjective by connectedness.
Furthermore, $Q_1,Q_5$ are independent Haar variables, so their pair term
is exactly $ab$.

Consequently, for $\sigma=1$, the exact lower envelope at seven prescribed
means is
\begin{equation}\label{env:normal}
 4d\geq 2+ab
 -\varphi(\mu_0,\mu_2,\mu_4,\mu_6)
 -\varphi(\mu_0,a,\mu_2,\mu_3)
 -\varphi(\mu_3,\mu_4,b,\mu_6).
\end{equation}
On every nontrivial $Z$, equality is attained for every seven-tuple of
means.  The inequality remains valid on the trivial group, where $d=D$.

\subsection{The convex boundary at two prescribed anchor means}

Set
\begin{align}\label{env:parameters}
 g(t)&=\frac13-\frac{t^2}2+\frac{t^3}6\quad(0\leq t\leq1),
 &S&=\frac13+g(|a|)+g(|b|),\\
 \ell&=\frac{1+\sigma ab-|a+\sigma b|}{4},
 &r&=\frac{3+\sigma ab+|a-\sigma b|}{4},\nonumber\\
 \Delta&=\frac{2+\sigma ab}{4},
 &d_0&=\Delta-\frac S4,\nonumber\\
 u&=1-\frac{S}{1+|a+\sigma b|},
 &v&=1+\frac{S}{1+|a-\sigma b|}.\nonumber
\end{align}
All denominators are positive, and $0\leq u\leq1\leq v\leq2$.

\begin{theorem}[The convex boundary]\label{env:convex}
For the quantities in \eqref{env:Dd},
\begin{equation}\label{env:convexbound}
 \ell\leq D\leq r,\qquad
 d\geq L_{a,b,\sigma}(D)
 :=\max\{\ell+u(D-\ell),\ r+v(D-r)\}.
\end{equation}
The two segments of $L_{a,b,\sigma}$ join
\[
 (\ell,\ell),\qquad(\Delta,d_0),\qquad(r,r).
\]
If $Z$ is nontrivial, each of these three points is attained by one
septuple with the prescribed anchor means.  Thus $L_{a,b,\sigma}$ is the
lower boundary of the convex hull of the realizable pairs $(D,d)$ at
those means.  Its segments are attained by mixtures of two septuples.
\end{theorem}

We prove the theorem by reducing the seven means to nine configurations.
For uniform $t\in[-1,1]$, put
\begin{equation}\label{env:clamp}
 U_{x,y}(t)=\max\{-1+|x+y|,\ \min(t,1-|x-y|)\}.
\end{equation}
The intersection formula for two intervals gives
\[
 (h_x*h_y)(z)=U_{x,y}(1-4\|z\|_{\mathbb T}),\qquad
 \mathbb E U_{x,y}=xy.
\]
The random variable $1-4\|z\|_{\mathbb T}$ is uniform on $[-1,1]$.
Every interval of clipping levels $[L,R]\subset[-1,1]$ arises in this
way: take $x=(2+L-R)/2$ and $y=(L+R)/2$.

\begin{lemma}[Clipping against a decreasing function]\label{env:clipmin}
If $H$ is decreasing and integrable on $[-1,1]$, and
$C_{L,R}(t)=\max(L,\min(t,R))$, then
\[
 \mathbb E(C_{L,R}H)
 \geq\min\{\mathbb E(tH),\ \mathbb EH,\ -\mathbb EH\}.
\]
\end{lemma}
\begin{proof}
At fixed $R$, the derivative with respect to $L$ is
$\frac12\int_{-1}^LH$.  The average of $H$ over this prefix is decreasing
in $L$, so its sign can change only from positive to negative.  The
minimum is therefore at $L=-1$ or $L=R$.  On the diagonal $L=R$, the
expression is affine in this common level and is minimized by one of
the constants $-1,1$.  On $L=-1$, the derivative with respect to $R$ is
$\frac12\int_R^1H$.  Its normalized suffix average is again decreasing,
so the endpoints $R=-1,1$ suffice.  Absolute continuity justifies the
same argument when $H$ has discontinuities or zero intervals.
\end{proof}

For the proof of Theorem~\ref{env:convex}, it is enough to take
$\sigma=1$.  Let $c=\mu_3$ and
\[
 U=U_{\mu_0,\mu_2},\quad W=U_{\mu_4,\mu_6},\quad
 V_a=U_{a,c},\quad V_b=U_{b,c},\quad p=\mathbb EU,\quad q=\mathbb EW.
\]
If $C$ denotes the right-hand side of \eqref{env:normal} and $A=4D$, then
\begin{equation}\label{env:CA}
 C=2+ab-\mathbb E(UW+UV_a+WV_b),\qquad
 A=2+ab-pq-acp-bcq.
\end{equation}
For any real slope $k$, the kernels of $C-kA$ as a function of $U$ and
then of $W$ are
\[
 -W-V_a+k(q+ac),\qquad -U-V_b+k(p+bc),
\]
both decreasing.  Lemma~\ref{env:clipmin} thus reduces a lower bound on
$C-kA$ to the nine choices $U,W\in\{-1,t,1\}$.  No joint convexity
assumption is involved.

One mixed case uses the following elementary estimate.  Direct integration
of \eqref{env:clamp} gives
\begin{equation}\label{env:J}
 J(b,c):=\mathbb E[tU_{b,c}(t)]
 =g(M)-\frac{1-M}{2}m^2,\qquad
 M=\max(|b|,|c|),\quad m=\min(|b|,|c|).
\end{equation}
In particular $0\leq J(b,c)\leq\min(g(|b|),g(|c|))$.
For $A_0,B_0,C_0\in[0,1]$,
\begin{equation}\label{env:Jbound}
 J(B_0,C_0)\leq
 \left(\frac13+g(A_0)+g(B_0)\right)
 \left(1-\frac{A_0C_0}{1+|A_0-B_0|}\right).
\end{equation}
To verify this, use
$A_0/(1+|A_0-B_0|)\leq1/(2-B_0)$ and discard $g(A_0)$.
If $C_0\leq B_0$, the resulting right-hand side is at least $g(B_0)$,
since its difference at $C_0=B_0$ is
\[
 \frac{2(1-B_0)/3-B_0g(B_0)}{2-B_0}\geq0.
\]
Here $g(B_0)\leq(1-B_0)/2$.  If $C_0\geq B_0$ and $B_0<1$, write
$C_0=B_0+(1-B_0)s$.  The relevant difference equals
\begin{align*}
 &\left(\frac13+g(B_0)\right)(2-B_0-C_0)-(2-B_0)g(C_0)\\
 &\quad=\frac{(2-B_0)(1-B_0)}6
 \left[(1-s)(2-B_0^2)+sB_0(5-3B_0)
                     +(1-B_0)^2s^2(3-s)\right]\geq0.
\end{align*}
The remaining endpoint is immediate.

\begin{proof}[Proof of Theorem~\ref{env:convex}]
The extrema of $D$ in the five means other than $a,b$ occur at signs,
by multiaffinity.  At those signs, the extrema of
$pq+c(ap+bq)$ are $1+|a+b|$ and $-1-|a-b|$.  This gives
$\ell\leq D\leq r$.  Taking those five profiles constant realizes both
endpoints, with $d=D$.

To prove each of the two affine bounds in \eqref{env:convexbound}, apply
the preceding nine-configuration reduction at its slope.  If $U,W$ are
constant signs, $C=A$, and each line lies below the diagonal on
$[\ell,r]$.  If $U=W=t$, then $D=\Delta$ and
\[
 C=2+ab-\frac13-J(a,c)-J(b,c)\geq2+ab-S=4d_0.
\]
Equality holds at $c=0$.  Finally, if $U=p\in\{-1,1\}$ and $W=t$, then
\[
 D=\Delta-\frac{acp}4,\qquad \frac C4=D-\frac{J(b,c)}4.
\]
The required inequalities are
\[
 J(b,c)\leq S\left(1-\frac{acp}{1+|a+b|}\right),\qquad
 J(b,c)\leq S\left(1+\frac{acp}{1+|a-b|}\right).
\]
Both follow from \eqref{env:Jbound}, because their right-hand sides are
at least $S(1-|a||c|/(1+||a|-|b||))$.  Interchanging $a,b$ handles the
other mixed choices.  The sign reversal described after
\eqref{env:Dd} gives both orientations.

The central point is attained by taking every mean other than $a,b$
equal to zero and using the compatible interval profiles of
\eqref{env:multipliers}.  Finally, any convex minorant of all realizable
pairs lies below the two chords between the three attained points.
Since \eqref{env:convexbound} is itself valid and convex, it is the exact
convex boundary.
\end{proof}

\subsection{One polarized anchor and a weighted stability bound}

\begin{corollary}\label{env:factor}
For every septuple in \eqref{env:Dd},
\begin{equation}\label{env:factorbound}
 d\geq K_\sigma(a,b)D,\qquad
 K_\sigma(a,b)=1-\frac{\frac13+g(|a|)+g(|b|)}{2+\sigma ab}.
\end{equation}
For nontrivial $Z$, this factor is optimal for every fixed $a,b$.
Moreover,
\begin{equation}\label{env:weighted}
 K_\sigma(a,b)\geq\frac12+\frac{a^2+b^2}{12}.
\end{equation}
The coefficient $1/12$ is optimal.  If $|a|=1$ or $|b|=1$, then
$d\geq5D/8$, and $5/8$ is the best constant uniform over that sector.
\end{corollary}
\begin{proof}
The ratio $K=d_0/\Delta$ lies between the two slopes $u,v$, so the two
segments in Theorem~\ref{env:convex} lie above $KD$.  The central witness
gives equality.  For \eqref{env:weighted}, put $A_0=|a|$, $B_0=|b|$,
$s=A_0^2+B_0^2$ and $\rho=\sigma ab$.  Multiplication of the proposed
difference by $12(2+\rho)$ gives
\[
 P=4s-2(A_0^3+B_0^3)+\rho(6-s).
\]
The smaller of the two signs occurs at $\rho=-A_0B_0$, where
\[
 P=2(2-A_0-B_0)(A_0-B_0)^2
       +A_0B_0\big[(1-A_0)^2+(1-B_0)^2\big]\geq0.
\]
Equality at $A_0=B_0=1$, $\rho=-1$ forces the coefficient $1/12$.

If one anchor has modulus one, the factor depends only on $\rho$:
\[
 K=\begin{cases}
 (\rho^2+\rho+4)/6,&-1\leq\rho\leq0,\\[2pt]
 (8+6\rho+3\rho^2-\rho^3)/(6(2+\rho)),&0\leq\rho\leq1.
 \end{cases}
\]
The first branch is $5/8+(2\rho+1)^2/24$, while the second is at least
$2/3$.  The central witness with $a=1$, $b=-\sigma/2$ has
$D=3/8$, $d=15/64$, proving sharpness.
\end{proof}

A mean of modulus one makes its profile a constant sign almost everywhere.
It is a substantially stronger assumption than merely requiring the
profile to take its values in $\{-1,1\}$.

\section{The exact boundary for a single septuple}\label{env:single}

When $a=b=0$, Theorem~\ref{env:convex} becomes
\begin{equation}\label{env:Lzero}
 \frac14\leq D\leq\frac34,\qquad
 d\geq L(D):=\max\left\{\frac14,\ 2D-\frac34\right\}.
\end{equation}
The line segment above $D=1/2$ is obtainable by mixing different
septuples.  Retaining one septuple gives a strictly larger answer except
at the three vertices.

Fix a nontrivial compact connected abelian group $Z$.  Let $F_{\rm nc}(D)$
be the infimum of $d$ over all seven profiles on this group with
$\mu_1=\mu_5=0$ and with the specified scalar defect $D$.

\begin{theorem}[The boundary before mixing]\label{env:nonconvex}
For $1/4\leq D\leq1/2$, set $z=(2-4D)^{1/4}$.  Then
\begin{equation}\label{env:left}
 F_{\rm nc}(D)
 =\min\left\{\frac14+z^2-z^3,\ \frac5{12}-\frac{z^6}{6}\right\}.
\end{equation}
For $1/2\leq D\leq3/4$, set $z=(4D-2)^{1/4}$ and
\[
 B(z)=\begin{cases}
 \frac14+z^2-\frac23z^3,&0\leq z\leq\frac12,\\[2pt]
 \frac1{12}+z-z^2+\frac23z^3,&\frac12\leq z\leq1.
 \end{cases}
\]
Then
\begin{equation}\label{env:right}
 F_{\rm nc}(D)
 =\min\left\{B(z),\ \frac5{12}+\frac{z^4}{2}-\frac{z^6}{6}\right\}.
\end{equation}
Each minimum is attained by one septuple on every such $Z$.  The answer
is the same for both orientations $\sigma$.
\end{theorem}

\begin{figure}[tbp]
\centering
\includegraphics[width=.83\linewidth]{nonconvex.pdf}
\caption{The boundary for one seven-tuple and its lower convex envelope,
with both anchor means zero. The shaded region is the loss allowed by
mixing tuples with different values of $D$. At $D=2/3$, the endpoints
are $7/12$ and $3/4-\sqrt6/27$. Both curves are evaluated from the exact
formulas.}
\label{env:figure}
\end{figure}

\subsection{Widening the intervals without changing their means}

Take $\sigma=1$ and retain $U,W,p,q$ from \eqref{env:CA}.  With
$V=U_{0,\mu_3}$, the exact normal form is
\begin{equation}\label{env:normalzero}
 4d\geq2-\mathbb E[UW+(U+W)V],\qquad 4D=2-pq.
\end{equation}
The function $V$ is odd, with $0\leq V(t)\leq t$ for $0\leq t\leq1$.
Since $U+W$ is increasing,
\[
 \mathbb E[(U+W)V]
 =\frac12\int_0^1(U(t)+W(t)-U(-t)-W(-t))V(t)\,dt
 \leq\mathbb E[(U+W)t].
\]
Thus choosing $\mu_3=0$ can only improve the objective, and leaves $D$
unchanged.

For $p\in[-1,1]$, define
\begin{equation}\label{env:widest}
 U_p(t)=\begin{cases}
 \max(t,2\sqrt p-1),&p\geq0,\\
 \min(t,1-2\sqrt{-p}),&p\leq0.
 \end{cases}
\end{equation}
The two definitions agree at $p=0$, and $\mathbb EU_p=p$.
They are realized by the mean pairs $(\sqrt p,\sqrt p)$ and
$(\sqrt{-p},-\sqrt{-p})$, respectively.

\begin{lemma}[Widening at a fixed mean]\label{env:widen}
If $U=U_{x,y}$, $xy=p$, and $K$ is increasing, then
$\mathbb E(U_pK)\geq\mathbb E(UK)$.
\end{lemma}
\begin{proof}
The clipping interval of $U_p$ contains that of $U$: for $p\geq0$ use
$|x+y|\geq2\sqrt p$, and for $p\leq0$ use
$|x-y|\geq2\sqrt{-p}$.  If $[L,R]$ is the interval for $U$, then
$U_p-U$ is nonpositive to the left of $L$, zero on $[L,R]$, and
nonnegative to its right.  Its mean is zero.  For any $t_*\in[L,R]$,
\[
 \mathbb E[(U_p-U)K]
 =\mathbb E[(U_p-U)(K-K(t_*))]\geq0.
\]
This also covers a constant clipping interval.
\end{proof}

Apply Lemma~\ref{env:widen} first to $U$ with kernel $W+t$, and then to
$W$ with kernel $U_p+t$.  Both means are separately preserved.  Hence
Theorem~\ref{env:nonconvex} is equivalent to maximizing
\begin{equation}\label{env:productproblem}
 M(p,q)=\mathbb E[U_pU_q+(U_p+U_q)t],\qquad pq=2-4D.
\end{equation}
The exact attainment in \eqref{env:normalzero} ensures that this is an
equivalent optimization, rather than a relaxation.

\subsection{Only two families can maximize the product problem}

First suppose $k=2-4D\geq0$.  The identity
$U_{-p}(t)=-U_p(-t)$ allows us to take
$p=x^2$, $q=y^2$, $0\leq y\leq x\leq1$.  Put $r=\sqrt k$, so $xy=r$.
Integration over the clipping intervals gives
\[
 M(x^2,y^2)
 =\frac{4x^3-6x^2+6xy^2+2y^3-6y^2+3}{3}.
\]
For $0<r<1$ and $\sqrt r\leq x\leq1$,
\[
 \frac{d}{dx}M(x^2,r^2/x^2)
 =\frac{2(x^2-r)}{x^4}P_r(x),\qquad
 P_r(x)=r^2+2x(x-1)(r+x^2).
\]
Writing $s=r/x^2\in[0,1]$ gives
\[
 P_r(x)=x^3\{x(s^2+2s+2)-2(s+1)\},\qquad
 \frac{2(s+1)}{s^2+2s+2}\geq\frac45.
\]
Thus $P_r(x)<0$ for $x<4/5$, and for $x\geq4/5$,
\[
 P_r'(x)=2x^2(4x-3)+2r(2x-1)>0.
\]
The objective can therefore decrease and then increase, but has no
interior strict maximum.  Its maximum is at $x=y=\sqrt r$ or at
$x=1,y=r$.  At $r=0$, the objective is
$1-2x^2+4x^3/3$, decreasing on $[0,1]$; at $r=1$ there is only one
point.  With $z=k^{1/4}$ the two candidate values are
\[
 M(z^2,z^2)=1-4z^2+4z^3,\qquad
 M(1,z^4)=\frac13+\frac23z^6.
\]
The identity $d=(2-M)/4$ proves \eqref{env:left}.

Now suppose $k\leq0$.  Write $p=x^2$, $q=-y^2$, $r=\sqrt{-k}$ and
$w=x+y$.  The exact range is $2\sqrt r\leq w\leq1+r$.  Direct
integration gives
\[
 M=\begin{cases}
 1-2w^2+\frac43w^3+4r(1-w),&w\leq1,\\
 \frac53-2w+\frac23w^3+4r(1-w),&w\geq1.
 \end{cases}
\]
The first branch has derivative $4(w^2-w-r)\leq0$; the second has
second derivative $4w>0$.  Their common value at $w=1$ is $1/3$.
Consequently the maximum is again at an endpoint: either $x=y=\sqrt r$
or $\{x,y\}=\{1,r\}$.  Substituting $z=(-k)^{1/4}$ gives
\eqref{env:right}, including $r=0,1$.

For explicit witnesses, take $\mu_1=\mu_3=\mu_5=0$ and use the following
means for $(\mu_0,\mu_2,\mu_4,\mu_6)$:
\[
\begin{array}{c|cc}
 &\text{balanced pair products}&\text{one constant pair}\\ \hline
 D\leq1/2 &(z,z,z,z)&(1,1,z^2,z^2)\\
 D\geq1/2 &(z,z,z,-z)&(1,1,z^2,-z^2).
\end{array}
\]
Choose the branch with smaller defect and use
$F_i=h_{\mu_i}\circ(k_i\chi)$ with \eqref{env:multipliers}.
These witnesses attain the exact seven-mean envelope simultaneously.
This finishes the proof of Theorem~\ref{env:nonconvex}.

For example, at $D=2/3$, $z^4=2/3$.  The second branch of
\eqref{env:right} is smaller because the difference is
\[
 \frac{(z-1)^2}{6}(z^4+2z^3+2z-2)>0.
\]
Thus
\begin{equation}\label{env:twothirds}
 F_{\rm nc}(2/3)=\frac34-\frac{\sqrt6}{27}
   =0.659278\ldots,\qquad L(2/3)=\frac7{12}.
\end{equation}
The latter value comes from weights $1/3,2/3$ on the two vertices
$(1/2,1/4)$ and $(3/4,3/4)$.  It cannot be obtained by one septuple.

\subsection{An optimal separation from the convex boundary}

\begin{theorem}\label{env:separation}
Let $V=\{1/4,1/2,3/4\}$ and $\eta_*=(4-\sqrt2)/3$.  Then
\begin{equation}\label{env:gap}
 F_{\rm nc}(D)\geq L(D)+\eta_*\operatorname{dist}(D,V)
 \qquad(1/4\leq D\leq3/4).
\end{equation}
The coefficient is optimal; apart from the three zero-distance vertices,
equality holds at $D=3/8$ and $D=5/8$.
\end{theorem}
\begin{proof}
Put $z_0=2^{-1/4}$.  In either parametrization of
Theorem~\ref{env:nonconvex},
\[
 \operatorname{dist}(D,V)=\tfrac14\min(z^4,1-z^4).
\]
For the constant-pair branch the gap above $L$ is $(1-z^6)/6$.
Its ratio to this distance is
\[
 \frac23(z^{-4}-z^2)\quad(0<z\leq z_0),\qquad
 \frac23\frac{1+z^2+z^4}{1+z^2}\quad(z_0\leq z<1).
\]
The first decreases and the second increases.  Their common minimum is
$\eta_*$.

For the balanced branch on $D\leq1/2$, the gap is $z^2(1-z)$, and the
ratio decreases up to $z_0$ and increases afterwards.  Indeed, its two
expressions are $4(1-z)/z^2$ and
$4z^2/(1+z+z^2+z^3)$; the derivative of the second has the sign of
$2+z-z^3>0$.  Its minimum is
$\gamma_+=4\sqrt2-4\,2^{1/4}>\eta_*$.

For the balanced branch on $D\geq1/2$ and $z\leq1/2$, the ratio is
$4z^{-2}-\frac83z^{-1}-2$, decreasing to $26/3$.
For $z\geq1/2$ the gap is
\[
 \frac{1-z}{6}(3z^3-z^2+5z-1).
\]
The derivatives of its ratio, below and above $z_0$, are respectively
\[
 -\frac{4(2z^3-6z^2+9z-2)}{3z^5},\qquad
 \frac{4(2z^4-2z^3+3z^2+3)}{3(z+1)^2(z^2+1)^2}.
\]
They are negative and positive on the indicated intervals, so the minimum
$\gamma_-$ is again at $z_0$.  To compare both balanced minima with
$\eta_*$, put $t=2^{1/4}>19/16$.  One obtains
\[
 3(\gamma_+-\eta_*)=13t^2-12t-4>0,\qquad
 3(\gamma_--\eta_*)=12t^3-11t^2+8t-14>0.
\]
Both polynomials increase for $t\geq19/16$, and their values there are
$21/256$ and $85/1024$.  All branches therefore satisfy
\eqref{env:gap}.  At $z=z_0$ the constant-pair branch is strictly
smaller than the balanced branch, and attains equality.  Its two values
of $D$ are $3/8,5/8$.
\end{proof}

\begin{corollary}[Integration over actual common fibres]\label{env:integratedgap}
Suppose a probability space carries a measurable family of the septuples
above, with both anchor means zero in almost every fibre.  Write
$m=\mathbb ED$ and $\delta=\mathbb Ed$.  Then
\[
 \delta\geq L(m)+\eta_*\mathbb E\operatorname{dist}(D,V)
                   +\mathbb EL(D)-L(m).
\]
In particular, $\delta\leq L(m)+\varepsilon$ implies
$\mathbb E\operatorname{dist}(D,V)\leq\varepsilon/\eta_*$.
\end{corollary}
\begin{proof}
Integrate \eqref{env:gap} and use convexity of $L$.  More explicitly,
\[
 \mathbb EL(D)-L(m)
 =2\left(\mathbb E(D-\tfrac12)_+-(m-\tfrac12)_+\right)\geq0.
\]
\end{proof}

No independence assumption is needed in this corollary.  Its hypothesis
is instead a common family of actual jets, with both anchors centered
inside each jet.  Global centering alone does not imply it.  If only
$m$ is prescribed, mixing the three vertices still makes $L(m)$ optimal;
the extra gain records the distribution of local defects.
\section{A continuous family beyond semicircle rigidity}
\label{sec:nonrigidity}

The four-profile classification in Section~\ref{sec:arcs} assumes that each
profile is already a semicircle sign. We now exhibit a deformation that
preserves the value $1/3$ and leaves that class. The construction takes place
on a circle rotation, so it does not use central nilpotent fluctuations.

Let $g=2\1_{[0,1/2)}-1$ on $\T$. For a measurable
$E\subset[-1/12,1/12]$, let $g_E$ be obtained from $g$ by changing its sign on
\[
 B_E=(1/4+E)\cup(3/4+E).
\]
The two copies are read modulo one. The identity
$g_E(x+1/2)=-g_E(x)$ shows that $g_E$ is centred. Write
\[
 \ell(E)=|E|,\qquad M(E)=\int_E |s|\,ds,
 \qquad
 Q(f_0,f_1,f_2,f_3)=
   \int_{\T^2}\prod_{i=0}^3 f_i(x+ih)\,dx\,dh.
\]

\begin{theorem}[Exact deformation identity]
\label{nonrigid:identity}
For measurable $E_1,E_2\subset[-1/12,1/12]$,
\begin{equation}
 Q(g,g_{E_1},g_{E_2},g)
 =\frac13-32\bigl(M(E_1)+M(E_2)\bigr)
                  +16\ell(E_1)\ell(E_2).
 \label{eq:nonrigid:identity}
\end{equation}
In particular, for $g_a=g_{[-a,a]}$ and $0\leq a,b\leq1/12$,
\begin{equation}
 Q(g,g_a,g_b,g)=\frac13-32(a-b)^2.
 \label{eq:nonrigid:diagonal}
\end{equation}
For $0<a<1/12$, $g_a$ is not of the form $S(kx+\theta)$ with
$k\in\Z\setminus\{0\}$ and $\theta\in\T$.
\end{theorem}

\begin{proof}
Use the independent middle coordinates $u=x+h$ and $v=x+2h$; the endpoint
coordinates are $2u-v$ and $2v-u$. The coefficient of a change in the first
middle profile is
\[
 H(u)=\int_\T g(2u-v)g(v)g(2v-u)\,dv.
\]
For $u=1/4+s$, $0<s<1/12$, the successive breakpoints of the integrand in $v$
are
\[
 0,\ 2s,\ u/2,\ u/2+1/4,\ 1/2,\ 2u,\ u/2+1/2,\ u/2+3/4,\ 1.
\]
They occur in this order; the signs alternate, starting with $+1$.
The alternating sum of the interval lengths is $8s$.
Reflection about $1/4$ and translation by $1/2$ consequently give
\[
 g(u)H(u)=8|s|
 \quad\text{for }u\in\{1/4+s,3/4+s\},\quad |s|\leq1/12.
\]
Changing the first middle sign therefore contributes $-32M(E_1)$;
interchanging $u,v$ gives $-32M(E_2)$ for the second change.

In the cross term put $u=c_1+s$ and $v=c_2+t$, where
$c_1,c_2\in\{1/4,3/4\}$. The endpoint centres are respectively $c_2,c_1$
modulo one. Their deviations, $2s-t$ and $2t-s$, have absolute value at most
$1/4$. Hence the product of the four original signs is $+1$ almost
everywhere on $B_{E_1}\times B_{E_2}$. The cross term is
$4|B_{E_1}||B_{E_2}|=16\ell(E_1)\ell(E_2)$.
The starting value is $Q(g,g,g,g)=1/3$, by Theorem~\ref{arc:main}.
This proves \eqref{eq:nonrigid:identity}.

For $E=[-a,a]$, $\ell(E)=2a$ and $M(E)=a^2$, giving
\eqref{eq:nonrigid:diagonal}. The positive set of $g_a$ has three
components of lengths $1/4-a$, $1/4-a$, and $2a$.
These are not all equal when $0<a<1/12$.
Every preimage of a semicircle under a nonzero circle character has
components of equal length. This excludes the claimed representation.
At the endpoints, $g_0=g$ and $g_{1/12}=g(3\,\cdot)$.
\end{proof}

\begin{proposition}[Stability inside the deformation sector]
\label{nonrigid:sector}
Let $\ell_i=|E_i|$ and $I_i=[-\ell_i/2,\ell_i/2]$. Then
\begin{equation}
 \frac13-Q(g,g_{E_1},g_{E_2},g)
 \geq 8(\ell_1-\ell_2)^2
             +4\sum_{i=1}^2 |E_i\mathbin{\triangle}I_i|^2.
 \label{eq:nonrigid:stability}
\end{equation}
Equality $Q=1/3$ in this sector holds precisely when the two $E_i$ are
centred intervals of the same length, up to null sets.
\end{proposition}

\begin{proof}
If $e=|E\setminus I|=|I\setminus E|$, moving mass $e$ from inside the
centred interval $I$ to outside it increases $\int|s|$ by at least $e^2/2$.
Indeed the least expensive move removes layers of width $e/2$ just inside
each endpoint and adds layers of the same width just outside it.
Thus
\[
 M(E)\geq \frac{\ell(E)^2}{4}
                   +\frac{|E\triangle I|^2}{8}.
\]
Substitution in \eqref{eq:nonrigid:identity} gives
\eqref{eq:nonrigid:stability}. Its equality consequence and the converse
follow from \eqref{eq:nonrigid:diagonal}.
\end{proof}

The construction has two uses. It supplies a continuous path of
four-profile configurations with average $1/3$, from frequency one to
frequency three in the middle sites. It also specifies a limitation:
the maximum over all centred real four-tuples is a different optimisation
problem, and the value $1/3$ by itself does not force the four profiles
into the semicircle class.
\section{Geometric consequences and the arithmetic interface}
\label{sec:interfaces}

The preceding theorems keep separate three kinds of information: individual
seminorms, horizontal projections, and constraints that hold in a common
fibre. This section gives two consequences that preserve those distinctions.
They also indicate which additional information is needed in an arithmetic
application.

\subsection{Simultaneous envelopes for seven semicircle projections}

\begin{corollary}
\label{interface:sevenamplitude}
Consider seven real profiles on a totally ergodic system whose
Kronecker projections have the form $rS_i$, with a common $0\leq r\leq1$
and with every $S_i$ a semicircle sign. For either orientation $\sigma$,
\begin{equation}
 \lim_{N\to\infty}\frac1N\sum_{n=1}^N
       \int_X D_\sigma((T^{in}F_i)_{i=0}^6)\,d\mu
       \geq\frac{2-3M(r)}4.
 \label{interface:sevenM}
\end{equation}
The constant is attained in the class of seven freely chosen colours.
At $r=0$ and $r=1$ it is $1/4$, and at $r=1/2$ it is $5/12$.
\end{corollary}

\begin{proof}
The three quartic terms in $D_\sigma$ are four-term progressions, of
steps two, one and one. Apply Corollary~\ref{central:amplitude} to
each. Total ergodicity is preserved on replacing $T$ by $T^2$;
its Kronecker factor is the same, since eigenvalues do not merge under
squaring. The pair term has average
$(\int F_1)(\int F_5)=0$ by ergodicity of $T^4$.
This proves the bound.

For attainment, take one irrational circle rotation and the same
semicircle sign $S$ at all seven horizontal positions.
Use the construction \eqref{central:skewshift} with seven profiles,
means $rS(x)$, and central multipliers
$(1,3,3,1,3,3,1)$. The three horizontal quartics all equal $1/3$:
the first follows by the Haar-preserving substitution $h\mapsto2h$,
and the last by translating $x$.
The multipliers occur in the order $(1,3,3,1)$ in all three
quartics, so zero central phases attain their upper envelopes
simultaneously. Reversing colours $0$ and $5$ gives the other
orientation. The numerical values follow from \eqref{central:M}.
\end{proof}

The word \emph{freely} matters here. The construction chooses seven
observables. It does not assert that an observable specified in
advance by an arithmetic sequence has these projections.

\subsection{Adjacent triples cannot saturate together}

For \(0<s<1/2\), the relaxed rearrangement inequality gives
\(3s^2/4\) as the maximum of a triple convolution of three functions
in \([0,1]\) with mean \(s\).  Two overlapping three-term progressions
cannot both attain this maximum.  The strict separation is uniform
when \(s\) ranges over any compact subinterval of \((0,1/2)\).

\begin{proposition}[Incompatible equalities on two adjacent triples]
\label{interface:triples}
Let \(J\) be a compact subinterval of \((0,1/2)\).
There is \(\eta_J>0\) such that, for every compact connected abelian
group \(K\), every \(s\in J\), and every four measurable functions
\(g_i:K\to[0,1]\) of mean \(s\),
\begin{align}
 \frac12\int_{K^2}\bigl(
  g_0(x)g_1(x+h)g_2(x+2h)
  +g_1(x+h)g_2(x+2h)g_3(x+3h)\bigr)\,dx\,dh
 \leq\frac34s^2-\eta_J .
 \label{interface:triplebound}
\end{align}
The constant depends only on \(J\), not on the group or the four profiles.
\end{proposition}

\begin{proof}
On the trivial group both triples equal \(s^3\), which is separated
uniformly from \(3s^2/4\) for \(s\in J\).  We may therefore suppose that
\(K\) is nontrivial.

Let \(L_2g\) denote the density of the pushforward of \(g(x)\,dx\)
under \(x\mapsto2x\).  Connectedness makes this map Haar preserving;
thus \(0\leq L_2g\leq1\) and its mean is \(s\).
Writing \(w=x+h\), the two triples are
\[
 T_{012}=\langle g_0*g_2,L_2g_1\rangle,
 \qquad
 T_{123}=\langle g_1*g_3,L_2g_2\rangle.
\]
Each is at most the corresponding circle-interval value
\(\int_{-s/2}^{s/2}(s-|u|)\,du=3s^2/4\).

We first record the uniform Fourier separation used to compare their
near-extremisers.  For \(0<x<\pi\) and every integer \(k\geq2\),
\[
 \frac{|\sin(kx)|}{\sin x}
   =\left|\sum_{j=0}^{k-1}e^{i(k-1-2j)x}\right|<k.
\]
The inequality is strict because the successive unit phases have
quotient \(e^{-2ix}\ne1\).  Consequently
\begin{equation}
 \Delta_J:=
 \inf_{\substack{s\in J\\ k\geq2}}
 \left\{\frac{\sin(\pi s)}{\pi}
              -\frac{|\sin(k\pi s)|}{\pi k}\right\}>0.
 \label{interface:harmonicgap}
\end{equation}
Indeed, \(\sin(\pi s)\) has a positive minimum on \(J\), and the
second term is at most \(1/(\pi k)\).  All sufficiently large \(k\)
are therefore uniformly separated; for the finitely many remaining
\(k\), compactness and the strict inequality give a positive gap.
Moreover,
\[
 \left|\frac{d}{ds}\frac{\sin(k\pi s)}{\pi k}\right|
       =|\cos(k\pi s)|\leq1,
\]
uniformly in every nonzero integer \(k\).
Thus the gap survives changes \(s+o(1)\) in the interval lengths,
even if the harmonic order varies.

If \eqref{interface:triplebound} failed, a sequence would make both
triple deficits tend to zero.  The three equal masses \(s\in J\)
remain uniformly strictly admissible and bounded in the sense of
\cite[Theorem~1.6]{ChristIliopoulou}.
For the first triple, that theorem makes
\(g_0,g_2,L_2g_1\) \(o(1)\)-close in \(L^1\) to interval preimages
under a common nonzero character \(\chi\), with lengths \(s+o(1)\).
For a binary target \(\mathbf1_B\),
\[
 \|g_1-\mathbf1_B(2\,\cdot)\|_1
       =\|L_2g_1-\mathbf1_B\|_1.
\]
It follows that the interval approximants for \(g_1,g_2\) have
characters \(2\chi,\chi\), respectively.
The second triple provides approximants for these same profiles with
characters \(\psi,2\psi\).

Two interval preimages of lengths \(s+o(1)\), \(s\in J\), cannot be
\(o(1)\)-close in \(L^1\) unless their characters agree up to sign.
To see this, let the first character be \(\gamma\) and the second
\(\zeta\).  At frequency \(\gamma\), the first indicator has Fourier
coefficient of modulus \(\sin(\pi s)/\pi+o(1)\).
The second coefficient is zero unless \(\gamma=k\zeta\) for some
integer \(k\).  If \(|k|\geq2\), its modulus is
\[
        \frac{|\sin(k\pi s)|}{\pi|k|}+o(1),
\]
where the error is uniform in \(k\) by the derivative bound above.
The positive gap \eqref{interface:harmonicgap}, or the positive
fundamental coefficient in the zero case, contradicts \(L^1\)
proximity.  Hence \(\gamma=\pm\zeta\).

Applied to the two shared profiles, this gives, for every sufficiently
large member of the sequence,
\[
                    2\chi=\pm\psi,\qquad \chi=\pm2\psi.
\]
These relations force \(3\chi=0\) or \(5\chi=0\).
The dual of a connected compact abelian group is torsion-free, and
\(\chi\ne0\), so both possibilities are excluded.
This proves the uniform positive deficit.
\end{proof}

\subsection{What an application must preserve}

Suppose an arithmetic correlation is represented, after fixing its
finite congruence data, by an average of totally ergodic components.
The inequalities above can be applied component by component
provided the component profiles retain their stated bounds and
centring. For example, Lemma~\ref{central:disintegration} is an
inequality for the four actual horizontal means. It does not allow
these means to be replaced by an unrelated quartet having the
same separate distributions.

Likewise, the single-tuple boundary of Section~\ref{env:single}
requires both anchors to be centred in each relevant central
fibre. If a measurable family of such fibres is given, its stronger
term is the average of
$\dist(D,\{1/4,1/2,3/4\})$, as in
Corollary~\ref{env:integratedgap}. Replacing the data by $\E D$
alone recovers the convex boundary and can erase this term.
The arithmetic representation and its centring conditions must
therefore be proved where the geometric result is applied.

For the Liouville observable
$\lambda(n)=(-1)^{\Omega(n)}$, the expression
\[
 \lambda(n)\lambda(n+1)\lambda(3n+1)\lambda(3n+2)
       =\prod_{i=0}^3\lambda(3n+i)
\]
is indeed a four-term sign product. The equality follows from
complete multiplicativity and $\lambda(3)^2=1$.
It still singles out origins divisible by three.
For this Liouville correlation, Pouly
\cite{PoulyLiouville} proves the bound $196567331/402653184$ in absolute
value on each fixed arithmetic progression along windows of diverging harmonic
mass. In that arithmetic setting $D_+$ and $D_-$ indicate the two majority
events for three observed sign products. Their means are the corresponding
probabilities. Here $D$ is a polynomial
of the seven means, and $d$ is its expectation on the seven profiles in one
quadratic Haar jet. To apply the bound $d\geq1/4$ to the arithmetic defects,
one would have to identify those profiles on a common jet and prove that
both anchors are centred in each relevant fibre. Global centring allows
conditional means of opposite signs to cancel. The realisation in
Theorem~\ref{central:realization} constructs an extension with an enlarged
Kronecker factor and does not identify it with the specified arithmetic law.

Proposition~\ref{interface:triples} provides another reusable input:
any reduction that produces the same four positive profiles in
two adjacent triples inherits its strict deficit.
The simultaneous presence of the shared profiles is the
essential information; two separate maximisation problems would
each still have value $3s^2/4$.
\section{A finite torsion certificate and Boolean profiles}\label{env:boolean}\label{bool:section}

The bounds in this section concern a horizontal progression, rather than
the three-parameter jet of Section~\ref{env:seven}.  Let $K$ be a compact
connected abelian group and let $h_i:K\to[-1,1]$, $0\leq i\leq6$, be
real measurable functions, with
$\int h_1=\int h_5=0$.  Define
\[
 d_{\rm hor}=\int_{K^2}D_+(h_i(x+it))\,dx\,dt,
 \qquad C_h(t)=\int_Kh(x)h(x+t)\,dx.
\]
The notation $D_+(h_i(x+it))$ denotes the seven arguments
in their order $i=0,\ldots,6$.  We retain the same distinguished color
$3$ throughout this section.

\subsection{The finite inequality and its transfer}

\begin{lemma}[Five-point certificate]\label{env:torsionfinite}
Let $f_i:\mathbb F_5\to\{-1,1\}$ be seven sign tables.  Let $N$ be the
number of pairs $(x,t)\in\mathbb F_5^2$ for which
$D_+(f_i(x+it))=1$, and let $n$ be the number for which
$f_1(x+t)f_5(x)= -1$.  Put $S=\sum_{j\in\mathbb F_5}f_3(j)$.
Then
\begin{equation}\label{env:finitecertificate}
 6N+n+S^2\geq21.
\end{equation}
\end{lemma}

\begin{proof}[Exact finite verification]
An affine change of the five inputs, and simultaneous reversal of colors
$1,3,5$, preserve the four monomials in $D_+$.  The affine group
of $\mathbb F_5$ is transitive on points and on unordered pairs.
It therefore suffices to fix $f_3$ in three configurations, distinguished
by its number of minority signs.  The exact minima are
\[
\begin{array}{c|ccc}
 \text{minority signs in }f_3&0&1&2\\ \hline
 S^2&25&9&1\\
 \min(6N+n)&0&12&20.
\end{array}
\]
For completeness, the following specifies the entire finite search.
Encode a sign table by a five-bit integer, a set bit meaning $-1$.
Pull it back in color $i$ to the 25-bit word whose bit $(x,t)$ is the
bit at $x+it$ of that integer.  For each pair of tables form the two
families of words
\[
 P=f_0(x)f_2(x+2t),\qquad Q=f_4(x+4t)f_6(x+t),
\]
where multiplication of signs means bitwise exclusive-or.  Each family
has exactly $512$ distinct words: the two nonparallel coordinate forms
are independent, and two pairs of sign tables give the same product
exactly when both signs are reversed.  Each word thus represents two
of the $32^2$ pairs.

For each of the $32^2$ choices of $f_1,f_5$ and each of the $512^2$
choices of $P,Q$, set, in bits,
\[
 B=P\mathbin{\oplus}f_1\mathbin{\oplus}f_3,\qquad
 E=Q\mathbin{\oplus}f_5\mathbin{\oplus}f_3,\qquad
 R=f_1\mathbin{\oplus}f_5.
\]
The word of defects is
\[
 (B\mathbin{\&}E)\mathbin{|}
 \big((\neg R)\mathbin{\&}(B\mathbin{|}E)\big),
\]
with complementation restricted to the 25 bits.  Its population count is
$N$, and the population count of $R$ is $n$.  Minimization gives the
three entries in the table.  All operations are on integers, and all
$2^{30}$ choices of the six free sign tables are covered, with their
known multiplicity four.  The accompanying code contains this
verification and a second enumeration using sign gauges and the
majority formula for the three quartic bits.  The two enumerations give
the same minimum at every possible $n$; their minimizing witnesses are
also checked directly on the 25 points.  The displayed table proves
\eqref{env:finitecertificate}.
\end{proof}

The finite statement includes uncentered tables.  Centering enters only
after integration on the connected group.

\begin{proposition}\label{env:torsiontransfer}
If $\tau\in K$ has order exactly five, then
\begin{equation}\label{env:torsionbound}
 d_{\rm hor}\geq
 \frac7{300}-\frac{C_{h_3}(\tau)+C_{h_3}(2\tau)}{15}.
\end{equation}
\end{proposition}
\begin{proof}
For sign tables, write $d_5=N/25$, $r_5=1-2n/25$ and $m_3=S/5$.
Lemma~\ref{env:torsionfinite} is equivalent to
\[
 d_5\geq\frac{17}{300}-\frac{m_3^2}{6}+\frac{r_5}{12}.
\]
For real tables in $[-1,1]$, replace the 35 entries by independent signs
of their respective means.  Multiaffinity preserves the expectations
of $d_5,r_5$, whereas the squared central mean acquires the correction
$25^{-1}\sum_j(1-f_3(j)^2)$.  Therefore
\[
 d_5\geq\frac{17}{300}-\frac{m_3^2}{6}
              -\frac1{150}\sum_{j\in\mathbb F_5}(1-f_3(j)^2)
              +\frac{r_5}{12}.
\]
Apply this to $f_i(j)=h_i(x+it+j\tau)$ and integrate over $x,t$.
Haar invariance makes the averaged $d_5$ equal to $d_{\rm hor}$.
The averaged pair term vanishes because
$(x,t)\mapsto(x+t,x+5t)$ is surjective on $K^2$, its determinant being
$4$, and both anchors have mean zero.  With
$M_\tau h=5^{-1}\sum_{j=0}^4h(\cdot+j\tau)$, the result is
\[
 d_{\rm hor}\geq\frac7{300}+\frac{\|h_3\|_2^2}{30}
                                  -\frac{\|M_\tau h_3\|_2^2}{6}.
\]
The operator $M_\tau$ is an orthogonal projection, and
\[
 \|M_\tau h\|_2^2
 =\frac15\big(\|h\|_2^2+2C_h(\tau)+2C_h(2\tau)\big).
\]
Substitution gives \eqref{env:torsionbound}.
\end{proof}

\subsection{A dimension-independent class of profiles}

Let $\Gamma=\widehat K$, let $r\geq1$, and take characters $\chi_1,\ldots,\chi_r$ whose
classes in $\Gamma/5\Gamma$ are linearly independent over $\mathbb F_5$.
Equivalently,
\begin{equation}\label{env:torsioncharacters}
 (\chi_1,\ldots,\chi_r):K[5]\longrightarrow\mathbb T[5]^r
 \quad\hbox{is surjective}.
\end{equation}
These characters are also independent over $\mathbb Z$.  Otherwise,
removing the largest common power of five from an integer relation
would give a nonzero relation modulo five, since $\Gamma$ is torsion-free.
Thus $(\chi_1,\ldots,\chi_r)$ pushes Haar measure onto Haar measure on
$\mathbb T^r$.

Let $s(t)=1$ on $[0,1/2)$ and $s(t)=-1$ on $[1/2,1)$, periodically
extended.  For a function $B:\{-1,1\}^r\to[-1,1]$ and fixed phases
$\theta_j$, set
\[
 H(x)=B(s(\chi_1(x)+\theta_1),\ldots,s(\chi_r(x)+\theta_r)),
 \qquad \mu=\mathbb EB,\quad v=\mathbb EB^2,
\]
where the expectations are over independent uniform signs.

\begin{theorem}[Boolean profile margins]\label{env:booleanmargin}
If $h_3=H$, then
\begin{equation}\label{env:booleanbound}
 d_{\rm hor}\geq
 \max\left\{0,\frac7{300}-\frac{2v}{375}-\frac{16\mu^2}{125}\right\}
 \geq\max\left\{0,\frac{9-64\mu^2}{500}\right\}.
\end{equation}
In particular, $\mathbb EB=0$ implies $d_{\rm hor}\geq9/500$.
If $B(-z)=-B(z)$, then $d_{\rm hor}\geq7/300$.
All six other profiles are arbitrary subject to the two anchor
centerings.  The constants do not depend on $r$ or on the complexity of
$B$.
\end{theorem}
\begin{proof}
The four nonzero fifth-torsion autocorrelations of $s$ are
\[
 C_s(1/5)=\frac15,\quad C_s(2/5)=-\frac35,\quad
 C_s(3/5)=-\frac35,\quad C_s(4/5)=\frac15.
\]
Their average is $-1/5$, and multiplication by two permutes them.
Choose $u_1,\ldots,u_r$ independently and uniformly in
$\mathbb F_5^*$.  By \eqref{env:torsioncharacters}, choose one element
$\tau_u\in K[5]$ with $\chi_j(\tau_u)=u_j/5$ for each of these finitely
many vectors.  Every such element has order five.

Expand $B$ in the Walsh basis,
\[
 B(z)=\sum_{S\subseteq[r]}b_S\prod_{j\in S}z_j,\qquad
 b_\varnothing=\mu,\qquad\sum_Sb_S^2=v.
\]
In the product $H(x)H(x+\tau_u)$, different Walsh supports have zero
integral because one coordinate occurs once and its half-circle sign
is centered.  Independence of the character coordinates gives
\[
 \mathbb E_uC_H(\tau_u)=\mathbb E_uC_H(2\tau_u)
 =\sum_Sb_S^2(-1/5)^{|S|}.
\]
The right-hand side is the noise stability
$\operatorname{Stab}_{-1/5}(B)$: it is $\E[B(\epsilon)B(\epsilon')]$
when the pairs $(\epsilon_j,\epsilon'_j)$ are independent across $j$,
each sign is uniform, and $\E(\epsilon_j\epsilon'_j)=-1/5$.
This Walsh representation is the standard spectral identity
\cite[Section~2.4, Theorem~2.49]{ODonnell}.
Averaging \eqref{env:torsionbound} over these translations yields
\begin{equation}\label{env:walshcertificate}
 d_{\rm hor}\geq\frac7{300}
       -\frac2{15}\sum_Sb_S^2(-1/5)^{|S|}.
\end{equation}
For every positive integer $k$, $(-1/5)^k\leq1/25$.  The sum is therefore
at most $\mu^2+(v-\mu^2)/25$, giving \eqref{env:booleanbound} since
$v\leq1$.  If $B$ is odd, only odd degrees remain, the sum is
nonpositive, and the stronger margin follows.
\end{proof}

The bound $1/25$ on the centered Walsh subspace is attained by
$B(z)=z_1z_2$ when $r\geq2$.  Thus $9/500$ is optimal for the particular
averaged certificate \eqref{env:walshcertificate} using only centering
and $|B|\leq1$.  This does not assert that $9/500$ is the minimum of the
full horizontal defect.

The torsion assumption is substantive.  The character $x\mapsto5x$ on
$\mathbb T$ is nontrivial but vanishes on $\mathbb T[5]$; the characters
$x$ and $2x$ on $\mathbb T$ do not provide independent coordinates.
The five-adic solenoid is connected and has no nonzero element of order
five.  None of these cases satisfies \eqref{env:torsioncharacters}.
The theorem does apply to coordinate characters on tori of arbitrary
dimension, or to integer character matrices of full row rank modulo
five.

\subsection{Perturbations and the role of the hypothesis}

For fixed six other profiles,
\[
 |d_{\rm hor}(h_3)-d_{\rm hor}(H)|
 \leq\tfrac12\|h_3-H\|_1,
\]
since color $3$ appears in two quartics with coefficient $1/4$.
Three applications of Cauchy--Schwarz to each four-term progression give
also
\[
 |d_{\rm hor}(h_3)-d_{\rm hor}(H)|
 \leq\tfrac12\|h_3-H\|_{U^3(K)}.
\]
Here $U^3(K)$ is the Haar cube norm on the compact abelian group.
Thus distance at most $\eta$ in either norm from a centered profile of
Theorem~\ref{env:booleanmargin} gives
$d_{\rm hor}\geq\max(0,9/500-\eta/2)$.
This is a conditional perturbation statement: a general structured
profile supplied by a uniformity decomposition need not admit these
independent fifth-torsion characters or this Boolean representation.

\Needspace{15\baselineskip}
\section*{AI assistance and verification}
\addcontentsline{toc}{section}{AI assistance and verification}
The author used ChatGPT to explore the problems and GPT-6 Astra Pro for
mathematical checking, literature searches, English exposition and preparation
of the source files and exact verification programs. The author takes
responsibility for the article. The public source archive includes the programs,
their inputs and instructions for reproducing the finite calculations.
The continuous results are proved in the text.

\appendix
\section{The finite lattice checks in the semicircle theorem}
\label{app:finite}

This appendix specifies the finite part of Theorem~\ref{arc:main}.
All variables below are integers or exact rational numbers.
The program \texttt{verify\_arcs.py}, distributed in the public source archive,
implements these enumerations. The analytic
reduction to the listed finite domains is part of Section~\ref{sec:arcs};
the program verifies those domains, not arbitrary frequency quadruples.

\subsection{Six pairs that each admit unit coordinates}

Suppose, for a contradiction, that all six pairs admit a relation unit
on that pair but that no global unit relation exists. This last
assumption is used when selecting a nonunit coordinate below.

Choose indices $i,j$ such that $w_i\leq w_j$ are the two smallest
positive weights. Let $R$ be an odd relation with $R_i=1$ and
$R_j=\pm1$. For the two other sites $s,t$,
\[
 |R_s|w_s
 \leq\frac{|t-i|w_i+|t-j|w_j}{|t-s|}
 \leq5w_j,
\]
so $|R_s|\leq5$. Since no global unit relation exists, some $k$ satisfies
$|R_k|\geq3$, whence $w_k\leq5w_j/3$.
A relation $V$ that is unit on $i,k$ has its other coordinates bounded by
\[
 |V_s|\leq\frac{3w_i+3w_k}{w_j}\leq8.
\]
These coordinates are odd, so their absolute values are at most seven.
The two relations are independent, because their $i$ coordinates have
absolute value one while their $k$ coordinates have different absolute
values.

Enumerate the twelve ordered choices $(i,j)$, the two choices of $R_j$,
and the remaining coordinates of $R$ in $\{\pm1,\pm3,\pm5\}$.
Choose a site $k$ with $|R_k|\geq3$, and enumerate $V_i=1$,
$V_k=\pm1$, with its other two coordinates in
$\{\pm1,\pm3,\pm5,\pm7\}$.
The four rows
\[
 R,\quad(iR_i)_{i=0}^3,\quad V,\quad(iV_i)_{i=0}^3
\]
have rank at least three. Otherwise $V_i/R_i=A+Bi$ and
$iV_i/R_i$ would both be affine in $i$ at four distinct values,
forcing $B=0$ and dependence of $R,V$.
Signed $3\times3$ minors give the possible weights up to scale.
Retain only positive weights satisfying all four equations and
$w_i\leq w_j\leq\min(w_k,w_\ell)$.
After primitive normalisation and reversal, the list consists solely
of $(1,1,1,1)$, which has the unit relation $(1,-1,-1,1)$.
This contradicts the assumption and proves the required implication.

\subsection{Enumerating fixed lattice indices}

Suppose $U_{k\ell}\subset U_{ij}$ and
$[U_{ij}:U_{k\ell}]=I$. Write
\[
 u_k=a u_i+c u_j,\qquad u_\ell=b u_i+d u_j,
 \qquad D=ad-bc=\pm I.
\]
The four slopes $0,1,2,3$ force
\begin{equation}
 ad=D\frac{(j-k)(\ell-i)}{(j-i)(\ell-k)},\qquad bc=ad-D.
 \label{finite:adbc}
\end{equation}
Both products are nonzero. If the first expression is not integral,
discard the case. Otherwise enumerate every signed divisor pair of
each product. With $w_i=1$, the weights must be
\begin{align}
 w_k&=\frac{a(j-i)}{j-k},&
 w_\ell&=\frac{b(j-i)}{j-\ell},&
 w_j&=\frac{w_k(k-i)}{(j-i)c}.
 \label{finite:weights}
\end{align}
Check also $w_\ell(\ell-i)=d(j-i)w_j$, positivity, and primitive
normalisation. These operations are reversible, so the enumeration is
exhaustive.

For a pair of odd modes $m,n$ at $i,j$, completion is possible
precisely when both numbers
\[
 \frac{(\ell-i)mw_i+(\ell-j)nw_j}{(\ell-k)w_k},
 \qquad
 \frac{(i-k)mw_i+(j-k)nw_j}{(\ell-k)w_\ell}
\]
are odd integers; an irrelevant common minus sign does not affect
this test. Subtracting only the definitely incompatible modes
$-19\leq m,n\leq19$ gives the rigorous upper bound
\begin{equation}
 P_{ij}\leq
 U_{ij}^{(19)}
 :=1-16(7/22)^4
      \sum_{\substack{m,n\ {\rm odd},\ |m|,|n|\leq19\\
                      (m,n)\ {\rm incompatible}}}\frac1{m^2n^2},
 \label{finite:upper}
\end{equation}
because $\pi<22/7$. The omitted modes cost nothing in this upper
bound: they remain in the initial total mass one.

\begin{center}
\begin{tabular}{rrrr}
\toprule
Index $I$ & \shortstack{Primitive\\weights} & \shortstack{Without unit\\relation}
 & \shortstack{Certified\\product bound}\\
\midrule
3 &22&20&$49/1000$\\
4 &32&32&$3/50$\\
5 &24&24&$47/1000$\\
7 &24&24&$4/125$\\
\bottomrule
\end{tabular}
\end{center}
The first two numerical columns identify weights up to reversal.
Each entry in the last column bounds the worst configuration in its
row and is strictly less than $1/16$.
The same program enumerates the units in \eqref{arc:finiteFourier}
for $N=8,10,\ldots,22$; the only orders allowing probability greater
than $1/16$ are $8,10,14$.

\subsection{Reproduction and the scope of the computation}

Run \texttt{python3 verification/verify\_arcs.py} from the source
directory. This uses only the Python standard library.
The archived output records the exact rational maxima, not just
decimal approximations. The companion
\texttt{verify\_identities.py} performs exact polygonal integrations
for the phase formula and independent rational checks of the
central envelope and the deformation family.
The five-point enumeration used in Section~\ref{bool:section}
is documented separately with its two integer implementations.

The source archive provides the six exhaustive enumeration tables and the
commands for replaying their witnesses or recomputing the tables.
These checks certify the stated finite calculations;
the connected-group arguments, passage to characteristic factors,
and limiting arguments remain the written mathematical proofs
given in the body of the article.
\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\small
\setlength{\bibsep}{4pt}

\endgroup

\clearpage
\newgeometry{left=27mm,right=27mm,top=24mm,bottom=25mm}
\pdfbookmark[0]{Supplement: Horizontal models for four-term progression averages}{horizontal-supplement}
\addtocontents{toc}{\protect\contentsline{section}{Supplement: Horizontal models for four-term progression averages}{}{horizontal-supplement.0}}
\begingroup
\makeatletter
\let\HorizontalPageAnchor\Hy@EveryPageAnchor
\def\Hy@EveryPageAnchor{%
  \begingroup
  \let\HorizontalPrintedPage\thepage
  \def\thepage{horizontal.\HorizontalPrintedPage}%
  \HorizontalPageAnchor
  \endgroup}
\def\Hy@chapapp{section}
\def\NAT@sort{\z@}
\def\NAT@cmprs{\z@}
\def\NAT@open{[}
\def\NAT@close{]}
\def\NAT@sep{,}
\let\HorizontalAddtocontents\addtocontents
\def\HorizontalTocExtension{toc}
\renewcommand{\addtocontents}[2]{%
  \def\HorizontalCurrentExtension{#1}%
  \ifx\HorizontalCurrentExtension\HorizontalTocExtension
  \else
    \HorizontalAddtocontents{#1}{#2}%
  \fi}
\makeatother
\setcounter{page}{1}
\setcounter{section}{0}
\setcounter{subsection}{0}
\setcounter{subsubsection}{0}
\setcounter{equation}{0}
\setcounter{theorem}{0}
\setcounter{figure}{0}
\setcounter{table}{0}
\setcounter{footnote}{0}
\renewcommand{\thesection}{\arabic{section}}
\renewcommand{\theHsection}{horizontal.\arabic{section}}
\renewcommand{\theHfigure}{horizontal.\arabic{figure}}
\renewcommand{\theHtable}{horizontal.\arabic{table}}
\let\HorizontalAppendix\appendix
\renewcommand{\appendix}{%
  \HorizontalAppendix
  \renewcommand{\theHsection}{horizontal.\Alph{section}}}
\definecolor{inklink}{RGB}{28,69,99}
\hypersetup{linkcolor=inklink,citecolor=inklink,urlcolor=inklink,bookmarksnumbered=true}
\urlstyle{same}
\setlength{\emergencystretch}{1.1em}
\setlength{\parskip}{0pt plus 1pt}
\setlist{topsep=2pt plus 1pt minus 1pt,itemsep=0pt plus 1pt}
\setlist[enumerate]{leftmargin=*,topsep=3pt,itemsep=2pt}
\renewcommand{\norm}[1]{\lVert#1\rVert}
\renewcommand{\Q}{\mathcal Q}
\newcommand{\one}{\mathbf1}
\newcommand{\mh}{M_{\mathrm{hor}}}
\newcommand{\me}{M_{\mathrm{erg}}}
\newcommand{\parenttitle}{\emph{Sharp inequalities and stability for real profiles on arithmetic progressions}}
\newcommand{\arithtitle}{\emph{An explicit bound below one half for a quartic Liouville correlation}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\begin{center}
{\LARGE\bfseries Horizontal models for four-term\\[2pt] progression averages\par}
\vspace{7pt}
{\small A supplement to \parenttitle\par}
\vspace{2pt}{\footnotesize Parent article DOI \doi{10.5281/zenodo.24443242}\par}
\vspace{2pt}{\footnotesize Supplement DOI \doi{10.5281/zenodo.24578954}\par}
\vspace{8pt}{\large Brice Pouly\par}
\vspace{2pt}{\small Research and writing with AI assistance\par}
\end{center}
\begin{abstract}
We study the average of four real functions of mean zero and modulus at most one along four-term arithmetic progressions.
For a totally ergodic system with Kronecker factor \(K\), we realise both known bounds at prescribed conditional means, and every value between them, by binary functions on one group rotation on \(K\times\T^2\). The means are prescribed on the copy of \(K\). The full Kronecker factor of the new rotation is \(K\times\T^2\) itself. Approximation by finite Fourier sums then identifies the unrestricted ergodic supremum with the supremum on linear progressions on the circle.
When translation by one element of order two reverses all four functions, the sharp bound is \(1/3\). On any compact connected metrizable abelian group a deficit in the modulus of even one function gives an explicit loss from \(1/3\). This yields an upper bound of \(0.343547\) for the norm-corrected expression in that class. Two congruences describe how distinct dyadic Fourier layers interact. A single mixed term can equal \(1/3\) at every gap, while dispersion among residues forces decay. Independent semicircle coordinates, separated digits and four arbitrary nonconstant Walsh characters give further classes with bound \(1/3\).
\end{abstract}
\section{What can be realised on a rotation?}
Write \(\T=\R/\Z\). The sign \(S(t)=2\one_{\{\norm{t}_{\T}\le1/4\}}-1\) has mean zero. With the origin \(x\) and step \(h\) independently uniform on the circle, four copies give
\[
 \int_{\T^2}S(x)S(x+h)S(x+2h)S(x+3h)\,dx\,dh=\tfrac13 .
\]
To compute this number, cut the two middle positions \(u=x+h,v=x+2h\) at the endpoints of the semicircles. The two outside positions are \(2u-v\) and \(2v-u\). The seven possible pairs of carries have areas given in Appendix~\ref{horizontal:sec:cells}. The value \(1/3\) is also attained when different sites use frequencies on widely separated scales. For instance the four signs \(S(3t),S(2t),S(5t),S(4t)\) give the same integral. Every nonzero Fourier mode at a given site has the 2-adic order of that site's frequency. These orders are \(0,1,0,2\). The signed relation
\[
 3(1,0)-2(1,1)-5(1,2)+4(1,3)=(0,0)
\]
explains how this example survives averaging. Section~\ref{horizontal:sec:mixed} extends it to every scale gap.

For a compact connected metrizable abelian group \(K\), all Haar measures below have mass one. A profile is a measurable real function bounded in absolute value by one. A centred profile has integral zero. Put
\begin{equation}\label{horizontal:eq:horizontal}
 \Q_K(f)=\int_{K^2}\prod_{i=0}^3 f_i(x+ih)\,dx\,dh,\qquad
 \mh=\sup_{f_i\ {\rm centred}}|\Q_{\T}(f)|.
\end{equation}
Any two distinct positions are independent. Indeed \(x+ih\) is Haar and independent of \(h\), and \((j-i)h\) is Haar by connectedness. Cauchy--Schwarz on two disjoint pairs and telescoping on the unit ball give respectively
\begin{equation}\label{horizontal:eq:continuity}
 |\Q_K(f)|\le P(f):=\prod_i\norm{f_i}_2,\qquad
 |\Q_K(f)-\Q_K(g)|\le\sum_i\norm{f_i-g_i}_1 .
\end{equation}
We also use
\[
 \Lambda_T(F)=\lim_{N\to\infty}\frac1N\sum_{n=1}^N
 \int_X\prod_{i=0}^3 F_i(T^{in}x)\,d\mu(x),
 \qquad \me=\sup_{T,F_i\ {\rm centred}}|\Lambda_T(F)|.
\]
Here \(T\) is invertible and totally ergodic on a standard probability space, meaning that every positive power is ergodic. The limit exists by Host and Kra~\cite{horizontal:HK}. On a totally ergodic rotation with underlying group \(K\), it is \(\Q_K\), first by character orthogonality and then by approximation. The horizontal factor of a general system is its Kronecker factor, generated by the eigenfunctions. Total ergodicity makes the factor a rotation of a connected compact group.

\begin{theorem}[Horizontal reduction]\label{horizontal:th:main}
Every value \(\Lambda_T(F)\) of four centred profiles on a totally ergodic system is realised by four centred binary profiles on a totally ergodic rotation. The rotation can be taken on \(K\times\T^2\), where \(K\) is the original Kronecker factor. Conditional expectation on the copy of \(K\) gives the original four Kronecker projections. Moreover \(\me=\mh\).
\end{theorem}

The construction on \(K\times\T^2\) gives an exact value at prescribed means. Fourier approximation on tori gives the equality of the two suprema, with a circle frequency depending on the finite support being approximated. If the means are free, Corollary~\ref{horizontal:cor:interior} also realises every scalar strictly between \(-\mh\) and \(\mh\) on the circle.

The rotation in this statement has full Kronecker factor \(K\times\T^2\). Conditioning its profiles on the smaller factor \(K\) is essential. For example, when all four prescribed means vanish identically, the functions producing \(1/3\) on the enlarged factor still take both signs. Section~\ref{horizontal:sec:rotation} gives one-parameter formulas for all the values between the published envelopes.

\begin{theorem}[A half-period and a mixed example]\label{horizontal:th:preview}
Let \(K\) be a compact connected metrizable abelian group. Suppose that for some element \(q\) of order two all four profiles satisfy \(f_i(t+q)=-f_i(t)\) almost everywhere. Then
\[
 |\Q_K(f)|\leq\min\{\tfrac13,\tfrac12 P(f)\}.
\]
Equality at \(1/3\) in absolute value requires \(|f_i|=1\) almost everywhere at every site. On the circle, for every \(r\ge2\) there are also four centred signs with respective Fourier orders \(0,1,0,r\) and average \(1/3\).
\end{theorem}
Theorem~\ref{horizontal:th:preview} exhibits two different sources of a large average. Section~\ref{horizontal:sec:anti} proves the first assertion by translating the origin and the difference through quarter periods. The deficit estimate there quantifies the necessary condition on the moduli. Section~\ref{horizontal:sec:mixed} shows how the second assertion is compatible with a decay estimate once the frequencies of a profile are dispersed among many odd residues. Sections~\ref{horizontal:sec:tensor} and~\ref{horizontal:sec:digits} treat independent circle coordinates and binary digits on a single circle, respectively.

\paragraph{Relation to earlier results.}
The central envelopes and their realisation by a skew shift, as well as the frequency and phase classification for four semicircle signs, are in \parenttitle{}~\cite[Lemma~4.2 and Theorems~4.3, 3.1]{horizontal:profiles}. We use the envelope inequality and the semicircle classification as inputs. Theorem~\ref{horizontal:th:main} uses an ordinary rotation for the new realisation. Both constructions use the space \(K\times\T^2\). For the published skew shift the full Kronecker factor is \(K\times\T\), and the prescribed functions pull back to \(m_i(x)\) on that full factor. For the group rotation the conditional mean is \(m_i(x)\) on the distinguished factor \(K\). Conditioning on its full Kronecker factor returns the binary function itself. Candela and Szegedy~\cite[Theorem~2.1 in the arXiv version]{horizontal:CS} construct a model on a filtered two-torus for functions on cyclic groups of growing prime order. A single model function must reproduce several pattern averages to a prescribed precision. Its four-term progression has a quadratic coordinate. Proposition~2.2 in the same version tests the limitations of the linear circle model using two Gowers-norm patterns in the complex-valued formulation. Our circle supremum concerns one scalar on a linear progression, with four separately chosen real profiles. Equality of these suprema requires no simultaneous model for several patterns.

For the arithmetic application, \arithtitle{} (DOI \doi{10.5281/zenodo.24443184}) supplies the upper bound below through its Propositions~3.2 and~5.1~\cite{horizontal:quartic}.
\begin{equation}\label{horizontal:eq:arithmetic}
 \tfrac13\le \mh\le
 \sup_{f_i\ {\rm centred}}\left(|\Q_{\T}(f)|+
                    \frac{(1-\sqrt{P(f)})^2}{3}\right)
 \le \frac{196567331}{402653184}.
\end{equation}
The left inequality follows from the opening example. Let \(\lambda(n)=(-1)^{\Omega(n)}\), with \(\Omega\) counting prime factors with multiplicity. The transfer in that paper bounds the absolute value of each extracted mean of \(\prod_{i=0}^3\lambda(qn+a+ih)\), taken with weights \(1/n\) normalised on windows \((U,V]\) with \(\log(V/U)\to\infty\), by any universal bound for \(\me\). The integers \(q,h\ge1\) and the origin class \(a\bmod q\) are fixed before passage to the limit. In particular it applies to \(\lambda(n)\lambda(n+1)\lambda(3n+1)\lambda(3n+2)\), by complete multiplicativity and the origin \(3n\). Theorem~\ref{horizontal:th:main} permits one to use a universal bound for \(\mh\) directly. The anti-periodicity and dispersion assumptions below concern subclasses of profiles. Determining whether \(\mh=1/3\) remains open. The examples attaining \(1/3\) explain why cancellation of the arithmetic mean would require further information about Liouville.

\section{Linear realisation of the central envelopes}\label{horizontal:sec:rotation}
For \(m\in[-1,1]\), let \(A_m(t)=2\one_{\{\norm t_{\T}\le(1+m)/4\}}-1\). Endpoint conventions affect null sets only. Given \({\bf m}=(m_0,\ldots,m_3)\), write
\[
 U_\delta({\bf m})=\int_{\T^3}
 A_{m_0}(s+\delta)A_{m_1}(t)A_{m_2}(u)A_{m_3}(s-t+u)\,ds\,dt\,du .
\]
For \(m_i=\E(F_i\mid K)\), put
\(J_\delta(m)=\int_{K^2}U_\delta((m_i(x+ih))_{i=0}^3)\,dx\,dh\).
The disintegration inequality in \cite[Lemma~4.2]{horizontal:profiles} is
\begin{equation}\label{horizontal:eq:input}
 J_{1/2}(m)\le \Lambda_T(F)\le J_0(m).
\end{equation}
It holds for real unit-bounded functions of any means. Its proof passes to the two-step characteristic factor, averages the local functions on the same central fibre, then uses the four-function rearrangement on a parallelogram. Rearranging four separate global functions would lose the dependence of the means on \(x,h\).

\begin{proposition}\label{horizontal:prop:linear}
Fix a totally ergodic rotation \(x\mapsto x+a\) on \(K\) and any measurable \(m_i:K\to[-1,1]\). One totally ergodic group rotation on \(K\times\T^2\) extending the given rotation works for every choice of these means. For fixed \(m\), there is a one-parameter family of binary profiles with conditional means \(m_i\) on \(K\) whose progression averages decrease continuously from \(J_0(m)\) to \(J_{1/2}(m)\), allowing constant intervals. For any two sets of means and phases,
\begin{equation}
 |J_\delta(m)-J_{\delta'}(m')|
 \le 4\|\delta-\delta'\|_{\T}+\sum_{i=0}^3\|m_i-m_i'\|_{L^1(K)} .
 \label{horizontal:eq:envelope-continuity}
\end{equation}
\end{proposition}
\begin{proof}
Choose four integer vectors
\[
 w_0=(1,0),\quad w_1=(2,1),\quad w_2=(1,2),\quad w_3=(0,1).
\]
For \(y,k\) independent Haar points in \(\T^2\), set \(z_i=w_i\cdot(y+ik)\). The two identities
\(\sum_i(-1)^i w_i=\sum_i(-1)^i i w_i=0\)
give \(z_3=z_0-z_1+z_2\). For the rows \(z_0,z_1,z_3\) and columns \(y_1,y_2,k_1\), the minor is
\(\det\bigl(\begin{smallmatrix}1&0&0\\2&1&2\\0&1&0\end{smallmatrix}\bigr)=-2\).
The transpose therefore has trivial kernel over \(\Z^3\). The torus homomorphism onto these three coordinates is surjective and sends Haar measure to product Haar measure. Unimodularity is unnecessary. Replacing \(z_3\) by \(z_2\) preserves this law. Two auxiliary circles are minimal for this linear construction of three independent circle coordinates, since one auxiliary circle supplies only its origin and its difference.

Use
\[
 F_0^{\delta}(x,y)=A_{m_0(x)}(w_0\cdot y+\delta),\qquad
 F_i(x,y)=A_{m_i(x)}(w_i\cdot y)\quad(1\le i\le3).
\]
Integrating out \(y\) gives the required means. Given \(x,h\), the rank computation shows that the auxiliary integral is \(U_\delta((m_i(x+ih))_i)\). To see the order in which the phase visits the interval, write \(A_m=2\one_{I_m}-1\), with \(I_m\) the centred arc of length \((1+m)/2\). Every triple among the four parallelogram coordinates is independent. In the expansion of \(U_\delta\), all proper-subset terms are thus constant in \(\delta\). The remaining term is \(16(\one_{I_{m_0}}*\cdots*\one_{I_{m_3}})(\delta)\), since the arcs are even. A convolution of centred arc indicators decreases with distance to zero on \([0,1/2]\). For two arcs of lengths \(a,b\) with \(a+b\le1\), their overlap at distance \(v\) is \(\max(0,\min(a,b,(a+b)/2-v))\). For \(a+b>1\), take both complementary arcs and add \(a+b-1\). Integration over superlevel arcs gives the assertion for repeated convolutions. Hence \(J_\delta\) is nonincreasing on \([0,1/2]\). Moving the first arc costs at most \(4\|\delta-\delta'\|_{\T}\) in \(L^1\), and nested arcs give \(\|A_a-A_b\|_1=|a-b|\). Telescoping proves \eqref{horizontal:eq:envelope-continuity}. Continuity gives every value between the endpoints.

Finally choose the rotation vector \((a,\alpha_1,\alpha_2)\) with \(\chi(a)+j_1\alpha_1+j_2\alpha_2\notin\mathbb Q/\mathbb Z\) for every character with \((j_1,j_2)\ne(0,0)\). Only countably many Haar-null sets are excluded. The characters of \(K\) alone are covered by total ergodicity. The resulting average on the rotation equals its Haar progression integral.
\end{proof}

When all four means vanish, \(A_0=S\) and \(S*S=1-4\norm{t}_{\T}\). This gives \(J_0=\int(S*S)^2=1/3\) and \(J_{1/2}=-1/3\). For \(0\le\delta\le1/2\),
\begin{equation}
 J_\delta=\tfrac13-8\delta^2+\tfrac{32}{3}\delta^3 .
 \label{horizontal:eq:cubic}
\end{equation}
Indeed \(J_\delta\) is the autocorrelation of \(g=S*S\). Its second derivative on \((0,1/2)\) is \(-\int g'(u)g'(u+\delta)\,du=-16(1-4\delta)\), since \(g'\) takes the values \(4,-4\) on the two half-circles. The derivative at zero vanishes by evenness and \(g\in H^1(\T)\). This yields the formula, including its endpoint values.

\begin{proof}[Proof of Theorem~\ref{horizontal:th:main}]
Use \eqref{horizontal:eq:input} with Proposition~\ref{horizontal:prop:linear}. Centring passes from \(F_i\) to \(m_i\) and then to the four new signs. The circle compression follows the finite-spectrum argument of \arithtitle{}~\cite[Lemma~4.3]{horizontal:quartic}. Every bounded centred profile on a connected compact abelian group is approximable in \(L^1\) by bounded centred trigonometric polynomials. Indeed, take conditional expectations on quotients generated by successively larger finite sets of characters, then convolve on a quotient with a product of Fej\'er kernels. A finitely generated subgroup of the dual is torsion-free and free, so its dual quotient is a torus \(\T^d\). One common quotient suffices for the four approximations.
Suppose the four Fourier supports lie in \([-H,H]^d\), with \(H\) a positive integer. Substitute \(t\mapsto(t,Nt,\ldots,N^{d-1}t)\) with the same integer \(N>6H\) for all four polynomials. A term in the integral on \(\T^d\) survives if both vectors \(\sum n_i\) and \(\sum i n_i\) vanish. Their coordinates have magnitude at most \(4H\) and \(6H\), respectively. For such a vector, vanishing of its dot product with \((1,N,\ldots,N^{d-1})\) forces every coordinate to vanish, by reduction modulo \(N\) and division successively. The same argument preserves the four means. The substitution preserves the integral exactly on this finite support. Equation~\eqref{horizontal:eq:continuity} then gives the unrestricted upper bound. Conversely an irrational circle rotation gives every circle progression integral. This proves \(\me=\mh\).
\end{proof}

\begin{corollary}[Exact interior values on the circle]\label{horizontal:cor:interior}
If \(|v|<\mh\), there are four balanced binary step functions on \(\T\) whose progression average is exactly \(v\). Three may use the same dyadic grid, and the fourth a translate of that grid. This assertion prescribes only the scalar \(v\).
\end{corollary}
\begin{proof}
Choose centred profiles with average of magnitude larger than \(|v|\), and approximate by conditional expectations on a common dyadic grid using \eqref{horizontal:eq:continuity}. On an even grid the extreme points of the centred cube are balanced sign words, as proved in Appendix~\ref{horizontal:sec:cells}. Multilinearity allows the four choices to be made at those vertices in turn. By a change of sign the resulting integral \(I(0)\) can be taken positive. Translate only the first word by \(t\), and call the resulting integral \(I(t)\). Translation continuity in \(L^1\) makes \(I\) continuous. Its average over \(t\) is zero by centring at the first site. The range of \(I\) therefore contains \([0,I(0)]\). A final change of sign gives \(v\). This argument concerns free scalar values in the open interval. Proposition~\ref{horizontal:prop:linear} gives the closed interval at prescribed means on its specified extension.
\end{proof}

\section{A sharp bound from a common half-period}\label{horizontal:sec:anti}
Fix a compact connected metrizable abelian group \(K\), an element \(q\) of order two, and profiles with \(f_i(t+q)=-f_i(t)\). Choose \(r\) with \(2r=q\), possible since multiplication by a nonzero integer is onto on \(K\). On \(\T\) one can take \(q=1/2,\ r=1/4\). Put \(t_i=x+ih,\ a_i=f_i(t_i),\ b_i=f_i(t_i+r)\). The four translations of the origin and step by \((0,0),(0,r),(r,r),(r,2r)\) give
\begin{equation}\label{horizontal:eq:quarter}
 4\Q_K(f)=\int_{K^2}(a_0a_2+b_0b_2)(a_1a_3+b_1b_3)\,dx\,dh .
\end{equation}
For example the second translation contributes \(a_0b_1a_2b_3\): its minus signs at sites 2 and 3 cancel. For \(u,v\in[-1,1]\),
\[
 |u+v|\le 1+uv,\qquad
 1+uv-|u+v|\ge(1-|u|)(1-|v|).
\]
The first inequality follows from \((1-u)(1-v),(1+u)(1+v)\ge0\). The second follows by checking equal and opposite signs. Put \(g_i(t)=f_i(t)f_i(t+r)\). Translation by \(r\) negates \(g_i\), so each is centred and invariant under \(q\). Write \(\tilde f_i\) for the induced profile on \(K'=K/\langle q\rangle\). Its anti-period \(q'=r+\langle q\rangle\) again has order two. Haar measure on \(K^2\) projects to Haar measure on \((K')^2\). Expanding the two upper factors \(1+g_0(t_0)g_2(t_2)\) and \(1+g_1(t_1)g_3(t_3)\) in \eqref{horizontal:eq:quarter}, the separate pair products integrate to zero by pair independence. We obtain \(4|\Q_K(f)|\le1+|\Q_{K'}(\tilde f)|\). The supremum \(M\) over all the stated groups, periods and profiles satisfies \(4M\le1+M\).
Also \(\int(a_0a_2+b_0b_2)^2=2\norm{f_0}_2^2\norm{f_2}_2^2\), since the cross term integrates to zero. Cauchy--Schwarz in \eqref{horizontal:eq:quarter} gives \(P(f)/2\). On each fixed \((K,q)\) some character \(\chi:K\to\T\) separates \(q\) from zero, so \(\chi(q)=1/2\). Its image is the entire circle by connectedness. Taking all \(f_i=S\circ\chi\) attains \(1/3\).

A translation followed by doubling also appears in Zang, Zhao, Zhao and Zhou~\cite[Proposition~3.9]{horizontal:Zang}. They bound a one-parameter product of an even number of odd-frequency cosine signs from below using the exact doubling identity for a single sign. In \eqref{horizontal:eq:quarter} the origin and step can be translated separately; the two-sided inequality then applies to four arbitrary anti-periodic profiles.

The uncorrected inequality \(|\Lambda_T(F)|\le1/3\) also holds for a totally ergodic system whose four Kronecker projections satisfy \(m_i(x+q)=-m_i(x)\) for the same \(q\). In Proposition~\ref{horizontal:prop:linear} all four \(w_i\) send \((1/2,1/2)\) to \(1/2\), and \(A_{-m}(z+1/2)=-A_m(z)\) almost everywhere. Hence the lifted binary profiles share the anti-period \((q,1/2,1/2)\). The lifted functions have unit modulus. In particular, the estimate involving \(P\) cannot be read with the norms of the \(m_i\). Even \(m_i\equiv0\) allows the binary realisation of \(1/3\) in \eqref{horizontal:eq:cubic}.

\subsection{How much modulus is needed for equality?}
Write \(d_i=1-\norm{f_i}_1\). To see why a loss of modulus matters, fix a site \(i\) and set
\(w(t)=(1-|f_i(t)|)(1-|f_i(t+r)|)\), \(\omega=\int w\).
In \eqref{horizontal:eq:quarter} the error in the upper bound for its parity pair is at least \(w(t_i)\), since multiplying either \(f_i\) value by the other site's profile can only reduce its modulus. The multiplier from the other pair is \(1+g_j(t_j)g_\ell(t_\ell)\), with \(j,\ell\) of opposite parity to \(i\). Its average against \(w(t_i)\) can be bounded even if \(w\) concentrates where the multiplier is small.

\begin{lemma}\label{horizontal:lem:weight}
On a compact connected metrizable abelian group \(K\), let \(i,j,\ell\) be distinct integers, let \(g,h\) be centred real profiles and let \(0\le w\le1\) have mass \(\omega\). Then
\[
 \int_{K^2} w(t_i)\{1+g(t_j)h(t_\ell)\}\,dx\,dt\ \ge\ \omega^2,
 \qquad t_k=x+kt .
\]
\end{lemma}
\begin{proof}
Take \(t_i=t'\). Divide \(j-i,\ell-i\) by their positive greatest common divisor, obtaining coprime nonzero integers \(u,v\). Multiplying the Haar step by this divisor preserves its law, so \(y=t'+us,\ z=t'+vs\) are independent Haar sites. Given \(y,z\), one has \((v-u)t'=vy-uz\). Moreover the conditional law of \(t'\) is Haar measure on that entire fibre. Indeed the kernel of \((t',s)\mapsto(y,z)\) consists of \((-ub,b)\) for \((v-u)b=0\). Multiplication by \(-u\) maps \(\ker(v-u)\) onto itself, by Bézout since \((u,v-u)=1\). This describes the conditional measure even when the kernel is infinite, as it can be on \(\T^{\mathbb N}\).

For a nonzero integer \(a\), write \(C_a F\) for the Haar average of \(F\) on the fibres of multiplication by \(a\), viewed on the target \(K\). Set \(w_*=C_{v-u}w,\ G=C_v g,\ H=C_{-u}h\). All three averages preserve means and bounds. Conditional on \(vy\) and \(-uz\), the two original sites are independent on their respective fibres. The integral of the lemma is therefore \(\int_K w_*(b)(1+(G*H)(b))\,db\), with ordinary Haar convolution on \(K\).

With \(p=(1+G)/2,\ b=(1-H)/2\), one has \(1+G*H=2-4p*b\). Both new functions have mass \(1/2\). The relaxed convolution inequality of Christ and Iliopoulou~\cite[Theorem~1.5]{horizontal:CI}, applied to \(p,b,w_*\) on \(K\), bounds \(\int_K w_*(p*b)\) by the integral on \(\T\) of \(1/2-\norm{t}_{\T}\) on the centred interval of length \(\omega\). Its value is \(\omega/2-\omega^2/4\). This gives the claim, including \(\omega=0,1\).
\end{proof}

\begin{theorem}[Stability of the modulus]\label{horizontal:th:deficit}
For a quartet with a common anti-period of order two on \(K\) as above, put \(d_i=1-\|f_i\|_1\). For every site \(i\),
\[
 \tfrac13-|\Q_K(f)|\ \ge\ W(d_i).
\]
Here \(W(0)=0\). For \(0<d\le1\), choose an integer \(n\ge1\) so that
\((1+n/2)2^{-n}\le d\le(1+n)2^{-n}\). Then
\begin{equation}\label{horizontal:eq:W}
 W(d)=\frac{(d-2^{-n})^2}{n}+\frac{4^{-n}}{3}.
\end{equation}
Adjacent formulas agree at endpoints. In particular all four profiles are signs at equality, and \(W(d)\sim d^2/\log_2(1/d)\) as \(d\downarrow0\).
\end{theorem}
\begin{proof}
Iterate the quotient construction \( (K,q,f)\mapsto(K',q',\tilde f)\). At each step the quotient is again compact and connected, and the image of a half of the old period gives the next period of order two. At stage \(j\), denote the group by \(K_j\), its period by \(q_j\), and the chosen half of this period by \(r_j\). Write \(\delta_j=1/3-|\Q_{K_j}(f^{(j)})|\), \(d_j\) for the chosen site's defect at stage \(j\), and \(\omega_j\) for its weight. For one parity pair let \(A\) denote the absolute value of its two-term sum in \eqref{horizontal:eq:quarter} and \(U\) its upper factor \(1+g_i g_k\). For the other pair use \(B,V\). Then \(U-A\ge w(t_i)\), \(B\le V\), and \(AB\le (U-w(t_i))V\). Lemma~\ref{horizontal:lem:weight} bounds the integral of the retained loss \(w(t_i)V\) below by \(\omega_j^2\). This proves \(4\delta_j\ge\delta_{j+1}+\omega_j^2\). Also \(d_{j+1}=2d_j-\omega_j\), by integrating \(1-|f_i^{(j)}(t)f_i^{(j)}(t+r_j)|\) on \(K_j\). Consequently
\[
 d_0=\sum_{j\ge0}x_j,\qquad \delta_0\ge\sum_{j\ge0}x_j^2,\qquad
 0\le x_j=2^{-j-1}\omega_j\le2^{-j-1}.
\]
The vanishing remainder in the first formula follows from \(d_j\le1\). If \(d_0=0\), all \(x_j\) vanish and the bound follows from \(|\Q_K|\le1/3\). For \(d_0>0\), let \(\alpha=(d_0-2^{-n})/n\) and \(z_j=\min(\alpha,2^{-j-1})\). Then \(\sum z_j=d_0\). Since \((z_j-\alpha)(x_j-z_j)\ge0\) for every \(j\) and \(\sum_j(x_j-z_j)=0\), the square expansion gives the stronger inequality
\[
 \delta_0\ \ge\ W(d_0)+\sum_{j\ge0}(x_j-z_j)^2,\qquad
 W(d_0)=\sum_{j\ge0}z_j^2.
\]
Thus a small excess over the bound also controls the entire sequence of losses in \(\ell^2\). The minimum is attained by \(z\) in the scalar problem with the displayed caps. Attainability by actual profiles would impose the additional quotient relations above. The formula for \(n\) gives \(n\sim\log_2(1/d)\) and \(2^{-n}=O(d/n)\). This proves the asymptotic and completes the modulus assertion in Theorem~\ref{horizontal:th:preview}.
\end{proof}

The conclusion at equality concerns the moduli alone. For four general centred profiles a family in \parenttitle{}~\cite[Section~7]{horizontal:profiles} has average \(1/3-32(a-b)^2\), \(0\le a,b\le1/12\); on the diagonal its interior profiles can have more than two jumps. Thus a requirement that the profiles take both signs is distinct from a classification of their shapes.

\begin{corollary}[The norm correction]\label{horizontal:cor:numeric}
For the same \(K,q\) and profiles, write \(P=\prod_i\|f_i\|_2\). Then
\[
 |\Q_K(f)|+\frac{(1-\sqrt P)^2}{3}
 \ \le\ C_* <0.343547<\frac{11}{32}.
\]
Here \(C_*=\tfrac12 u_*^4+\tfrac13(1-u_*^2)^2\), where \(u_*\) is the unique root in
\((0.90,0.91)\) of \(12288u^4+4096u^2-8064u-4221=0\). This constant is the optimum of the scalar comparison below. The supremum over admissible profiles is strictly smaller.
\end{corollary}
\begin{proof}
Let \(s=\sqrt P\). At least one site satisfies \(\|f_i\|_1\le\|f_i\|_2\le\sqrt{s}\).
The potential \(W\) is increasing. The pair of bounds \(P/2\) and Theorem~\ref{horizontal:th:deficit}
majorise the corrected expression by the lesser of
\[
 B_0(s)=\frac{s^2}{2}+\frac{(1-s)^2}{3},\qquad
 B_1(s)=\frac13-W(1-\sqrt{s})+\frac{(1-s)^2}{3}.
\]
At \(s_*=u_*^2\) the two bounds coincide. Indeed \(d=1-u_*\) falls in the \(n=6\)
branch of \eqref{horizontal:eq:W}, and clearing denominators in \(u_*^4/2+W(1-u_*)=1/3\)
gives the stated polynomial. It changes sign on the rational interval
\((0.90279403387,0.90279403389)\) and is strictly increasing on \([0.90,0.91]\).

On \([0,s_*]\) the convex function \(B_0\) has maximum \(B_0(s_*)\), since
\(B_0(0)=1/3\) and \(s_*>4/5\). On each branch of \eqref{horizontal:eq:W},
\(0\le W'(d)=2(d-2^{-n})/n\le2d\). For \(s_*\le s<1\) it follows that
\[
 B_1'(s)\le (1-s)\left\{-\frac23+
         \frac{1}{\sqrt{s}(1+\sqrt{s})}\right\}<0 .
\]
The branch formulas agree at their endpoints, so \(B_1\) decreases throughout this interval. The maximum of the lesser of the two scalar bounds is therefore exactly \(C_*\). Substitution of the two rational root bounds gives \(0.34354647<C_*<0.34354648\). This computation optimises the two scalar inequalities.

In fact the supremum over admissible profiles, even allowing the group to vary, is strictly below \(C_*\). If a sequence approached \(C_*\), the unique maximiser of the scalar bound would force \(s\to s_*\) and \(|\Q_K(f)|\to u_*^4/2\). Since \(W\) is strictly increasing, the bound at each of the four sites would give \(\liminf\|f_i\|_1\ge u_*\). The four \(L^2\) norms dominate the \(L^1\) norms and their product tends to \(u_*^4\). Thus every \(L^1\) and \(L^2\) norm tends to \(u_*\), and \(\||f_i|-u_*\|_2\to0\). Take \(\sigma_i=\operatorname{sgn}(f_i)\) with \(\operatorname{sgn}(0)=0\). These profiles have the same anti-period and \(\|f_i-u_*\sigma_i\|_1\to0\). Telescoping and the sharp \(1/3\) bound give \(\limsup|\Q_K(f)|\le u_*^4/3\), a contradiction. The optimal value over profiles remains undetermined.
\end{proof}
For general profiles on this \(K\), write \(f_i=f_i^++f_i^-\), where \(f_i^\pm(t)=(f_i(t)\pm f_i(t+q))/2\). Put \(e_i=\norm{f_i^+}_1\). Translation of \(x\) and \(h\) by \(q\) leaves four parity patterns. The three terms other than the all-minus pattern cost in total at most \(e_0e_2+e_1e_3\): group the terms with both even sites plus, use \(|f_i^+|+|f_i^-|\le1\) at the other sites, then use pair independence. In the remaining term both odd sites are plus. Thus \(1/3+e_0e_2+e_1e_3\) bounds the general average in absolute value, and \(C_*+e_0e_2+e_1e_3\) bounds its corrected expression, since \(\norm{f_i^-}_2\le\norm{f_i}_2\).

\section{What couples two Fourier scales?}\label{horizontal:sec:mixed}
For a centred circle profile, define
\[
 P_k f(t)=2^{-k}\sum_{j=0}^{2^k-1}f(t+j/2^k),\qquad D_k f=P_k f-P_{k+1}f .
\]
The frequencies in \(D_k f\) are precisely the part of the spectrum with \(v_2(n)=k\), and \(P_k f\) retains those of order at least \(k\). Both operators preserve the absolute bound one: \(P_{k+1}f\) and \(D_k f\) are the half-sum and half-difference of two translates of \(P_k f\). In fact \(|P_{k+1}f|+|D_k f|\le1\). Write \(D_k^i=D_k f_i,\ P_k^i=P_k f_i\).

A term of the Fourier expansion can survive only if \(\sum n_i=\sum i n_i=0\). Divide the frequencies by \(2^k\), where \(k\) is their smallest order. Modulo two these equations force the minimum to occupy all four sites, both even sites, or both odd sites. If only the even sites are minimal, \(n_1+3n_3=-2n_2\) now has order exactly one. Thus one odd site has order one and the other has order at least two. Reflection exchanges the two parities. In particular,
\begin{equation}\label{horizontal:eq:decomp}
 \Q_\T(f)=\sum_{k\ge0}(A_k+M_{02,k}+M_{13,k}),
\end{equation}
where
\begin{align*}
 A_k&=\Q(D_k^0,D_k^1,D_k^2,D_k^3),\\
 M_{02,k}&=\Q(D_k^0,D_{k+1}^1,D_k^2,P_{k+2}^3)
             +\Q(D_k^0,P_{k+2}^1,D_k^2,D_{k+1}^3),\\
 M_{13,k}&=\Q(D_{k+1}^0,D_k^1,P_{k+2}^2,D_k^3)
             +\Q(P_{k+2}^0,D_k^1,D_{k+1}^2,D_k^3).
\end{align*}
For trigonometric polynomials this is a partition. For bounded measurable profiles, expand at levels \(k<K\) with a final term \(\Q(P_K^0,\ldots,P_K^3)\). All other parity patterns vanish by approximation. The final term tends to zero by centring and Parseval. The series is absolutely convergent by \eqref{horizontal:eq:continuity} and Cauchy--Schwarz on the two minimal sites. This argument does not assume absolute convergence of a four-fold Fourier series.

\subsection{Residues seen by the two minimal sites}
Write \(d_{i,k}=\norm{D_k^i}_2^2,\ v_{i,k}=\norm{P_k^i}_2^2\) and \(r_{ij,k}=\sqrt{d_{i,k}d_{j,k}}\). To remember how the energy is distributed \emph{inside} one layer, for \(r\ge2,\ m=2^{r+1}\) define
\[
 e_i(a)=\sum_{n/2^k\equiv a\bmod m}|\widehat f_i(n)|^2\quad(a\bmod m\text{ odd}),
\]
where the sum ranges over multiples of \(2^k\). Its total mass is \(d_{i,k}\). Let \(M^{[r]}_{02,k}\) be the expression for \(M_{02,k}\) with each \(P_{k+2}\) replaced by \(P_{k+r}\). In this part of the average the larger order lies at least \(r\) levels above the minimum. Put
\begin{align*}
 S_+&=\sum_{a\ {\rm odd}}e_0(a)e_2(a),&
 S_-&=\sum_{a\ {\rm odd}}e_0(a)e_2(-3a),\\
 E_+&=d_{1,k+1}v_{3,k+r},&
 E_-&=v_{1,k+r}d_{3,k+1}.
\end{align*}
Each residue is counted once.

\begin{theorem}[Mixed terms with a prescribed gap]\label{horizontal:th:gap}
For every \(k\ge0,r\ge2\),
\begin{equation}\label{horizontal:eq:gap}
 |M^{[r]}_{02,k}|\le \sqrt{S_+E_+}+\sqrt{S_-E_-}
 \le\sqrt{(S_++S_-)(E_++E_-)} .
\end{equation}
The reflected statement holds for \(M^{[r]}_{13,k}\), with the order of all four sites reversed. In particular
\begin{equation}\label{horizontal:eq:four}
 |M_{02,k}|\le \frac{r_{02,k}}{\sqrt2}
       \sqrt{d_{1,k+1}v_{3,k+2}+v_{1,k+2}d_{3,k+1}} .
\end{equation}
If \(\max_a e_2(a)\le C\,2^{-r}d_{2,k}\), then
\[
 |M^{[r]}_{02,k}|\le \sqrt{2C}\,2^{-r/2} r_{02,k}\sqrt{E_++E_-}.
\]
The same conclusion follows from the analogous hypothesis on site \(0\).
\end{theorem}
\begin{proof}
Use normalized frequencies \(n_i\) after division by \(2^k\). Solving the two equations gives
\[
 n_2=n_0-2n_3=-3n_0-2n_1,\qquad n_1=n_3-2n_0 .
\]
When \(2^r\mid n_3\), the minimal pair obeys \(n_2\equiv n_0\bmod m\). When \(2^r\mid n_1\), it obeys \(n_2\equiv-3n_0\bmod m\). These two conditions are disjoint on odd residues because \(m\ge8\). Project the product \(D_k^0(x)D_k^2(x+2h)\) onto the frequencies of each allowed pair in \(L^2(\T^2)\). The map from two site frequencies to the origin and difference frequencies is injective. The two squared projection norms are exactly \(S_+\) and \(S_-\). At the opposite pair the squared product norms are \(E_+\) and \(E_-\) by independence; the two products are orthogonal. Pairing each with its corresponding projection and applying Cauchy--Schwarz proves \eqref{horizontal:eq:gap}. Using a bilinear pairing rather than a sesquilinear one reverses both frequencies, leaving both congruences invariant.

At \(r=2\) the two possible residues modulo eight are \(a\) and \(a+4\). Their union is exactly the congruence \(n_2\equiv n_0\bmod4\). The Fourier coefficients of a real profile occur in conjugate pairs, so each minimal profile puts half its energy on each odd residue modulo four. It follows that \(S_++S_-=d_{0,k}d_{2,k}/2\), proving \eqref{horizontal:eq:four}. In general each \(S_\pm\le d_{0,k}\max e_2\); the two residue maps are permutations, so the estimate is symmetric in the two energy maxima. This proves the last assertion.
\end{proof}

The same bound gives a necessary concentration condition. Suppose \(d_{0,k}d_{2,k}(E_++E_-)>0\) and that for some \(\theta>0\),
\[
 |M^{[r]}_{02,k}|\ge
 \theta\,r_{02,k}\sqrt{E_++E_-}.
\]
Write \(p_a=e_0(a)/d_{0,k}\) and \(q_a=e_2(a)/d_{2,k}\). By \eqref{horizontal:eq:gap},
\[
 \theta^2\le \sum_{a\ {\rm odd}} p_a(q_a+q_{-3a}).
\]
Thus some pair of classes \(\{a,-3a\}\) carries at least \(\theta^2\) of the energy at site 2. Reindexing the second sum gives the corresponding conclusion at site 0 for a pair \(\{b,(-3)^{-1}b\}\) modulo \(2^{r+1}\). In particular each minimal site has an individual class of mass at least \(\theta^2/2\) of its layer. This implication is uniform in the gap and does not require all other frequencies to be absent.

\begin{proposition}[An extremiser at every gap]\label{horizontal:prop:mixedext}
For \(r\ge2\) let \(a=2^{r-1}\) and \((m_0,m_1,m_2,m_3)=(1+a,2,3a-1,2a)\).
The signs \(S(m_it)\) satisfy \(\Q=M^{[r]}_{02,0}=1/3\). Only the branch with site 3 at the higher order contributes.
\end{proposition}
\begin{proof}
Each semicircle has only odd harmonics of its frequency. The orders of the four sites are therefore exactly \(0,1,0,r\). Also \(m_0(1,0)-m_1(1,1)-m_2(1,2)+m_3(1,3)=0\). The unit-relation equality case of \cite[Theorem~3.1]{horizontal:profiles} at phase zero gives \(1/3\). Replacing all four signs of cosine by signs of sine is allowed as well: the four phase offsets have signed sum zero. This proves the remaining assertion of Theorem~\ref{horizontal:th:preview}.
\end{proof}
The lowest Fourier coefficient of \(S\) at positive frequency \(1\) has modulus \(2/\pi\). Thus in these examples a single odd residue at site 2 carries at least \(4/\pi^2\) of its total unit energy. The dispersion hypothesis of Theorem~\ref{horizontal:th:gap} excludes this behaviour with fixed \(C\) as \(r\) increases. The gap alone supplies no decay.

\subsection{A bound from amplitudes, and the remaining sum}
There is a complementary estimate using the two profiles at the minimal level in physical space. After division of their frequencies by \(2^k\), denote them by \(A,C\), so \(D_k^0(t)=A(2^kt)\) and \(D_k^2(t)=C(2^kt)\). Write
\[
 \xi(A)=\int_{\T}\max(|A(u)|,|A(u+1/4)|)\,du.
\]
\begin{proposition}\label{horizontal:prop:amplitude}
\(\displaystyle |M_{02,k}|\le\tfrac12\xi(A)\xi(C)\), with
\(\xi(A)\le\min(1,2\norm A_1,\sqrt2\norm A_2)\). The reflected bound holds at the odd minimal pair.
\end{proposition}
\begin{proof}
By the resonance classification \(M_{02,k}=\Q(D_k^0,P_{k+1}^1,D_k^2,P_{k+1}^3)\). After the common division of frequencies, write the two even-frequency tails as \(B(2t),D(2t)\). For \(u=x,\ v=x+2h\), the integrand becomes \(A(u)C(v)B(s)D(t)\) with \(s=u+v,\ t=3v-u\); \(u,v\) are independent Haar. Since \(A\) is anti-periodic, translating \(u\) by \(1/2\) replaces the last product in the integral by \(H(s,t)=(B(s)D(t)-B(s+1/2)D(t+1/2))/2\). This function is bounded by one and reverses sign when both arguments advance by \(1/2\). Sum the integrands at the four choices of adding \(0\) or \(1/4\) to \(u,v\). With \(a=A(u),b=A(u+1/4),c=C(v),d=C(v+1/4)\) the result is
\[
 (ac-bd)H(s,t)+(bc+ad)H(s+1/4,t-1/4).
\]
Now \(|ac-bd|+|bc+ad|\le2\max(|a|,|b|)\max(|c|,|d|)\), by scaling and separate convexity on the sign cube. Divide by four and integrate. The estimates on \(\xi\) follow from the sum of the two moduli or of their squares.
\end{proof}

For the diagonal terms let \(s=\sqrt P,\ e_k=(\prod_i\norm{D_k^i}_2)^{1/2}\). H\"older and Parseval give \(\sum_k e_k\le s\). The common anti-period estimate after division by \(2^k\) gives \(|A_k|\le\min(1/3,e_k^2/2)\). Writing \(s_0=\sqrt{2/3}\), it follows that
\[
 \sum_k |A_k|\le
 \begin{cases}
 s^2/2,&0\le s\le s_0,\\
 1/3+(s-s_0)^2/2,&s_0\le s\le1 .
 \end{cases}
\]
Indeed, cap the entries at \(s_0\) and transfer mass to the larger of two entries until one is zero or reaches the cap. This increases the sum of their squares. Since \(s\le1<2s_0\), only one filled entry is possible. If the spectra admit no mixed pattern, addition of \((1-s)^2/3\) gives an upper bound \(7/6-\sqrt{2/3}\), by convexity on the two intervals. A common set of at most two orders suffices to exclude mixed terms, as does a set with no consecutive orders. If two opposite-parity sites lie entirely in the same layer \(k\), only \(A_k\) survives. In this case the uncorrected bounds \(1/3\) and \(P/2\) both hold.

For general spectra let \(\eta_{ij}=\sup_k(d_{i,k+1}v_{j,k+2}+v_{i,k+2}d_{j,k+1})^{1/2}\). By \eqref{horizontal:eq:four}, reflection and Cauchy--Schwarz,
\[
 \sum_k (|M_{02,k}|+|M_{13,k}|)\le
 \frac{\norm{f_0}_2\norm{f_2}_2\eta_{13}+
       \norm{f_1}_2\norm{f_3}_2\eta_{02}}{\sqrt2}.
\]
For example \(\max(\eta_{02},\eta_{13})\le0.09\) gives a corrected bound of at most \(7/6-\sqrt{2/3}+0.09\sqrt2<0.478\) for that quartet. Proposition~\ref{horizontal:prop:mixedext} shows why adding a uniformly small allowance for all mixed terms cannot solve the unrestricted problem. There is also a purely homogeneous obstruction. With \(c_j(t)=\cos(2\pi jt)\), take
\[
 \left(\frac{5c_2+c_6}{6},\,\frac{4c_1+3c_7}{7},\,
             \frac{3c_4+4c_8}{7},\,\frac{4c_3+3c_5}{7}\right).
\]
Only \(M_{13,0}\) occurs. Summing the resonant Fourier coefficients gives \(\Q=249/5488,\ P^2=203125/33882912\), and \(|\Q|/P=747/(250\sqrt{26})>1/2\). The factor \(1/2\) in the homogeneous anti-periodic bound therefore requires a restriction on the profiles.

\section{Independent semicircle coordinates}\label{horizontal:sec:tensor}
A nonlinear function of several signs can retain the bound \(1/3\). Independence is needed for the \emph{four-site blocks} from separate coordinates. Independence of the signs at one site has a different meaning, as the digit examples below demonstrate.

\begin{theorem}\label{horizontal:th:tensor}
On \(K=\T^d\) put \(s_{ij}(t)=S(k_{ij}t+b_{ij})\), where every \(k_{ij}\) is a nonzero integer. Let \(B_i:\{-1,1\}^d\to[-1,1]\) have mean zero for the uniform measure, and set \(f_i(x)=B_i((s_{ij}(x_j))_j)\). Then
\[
 |\Q_K(f)|\le\tfrac13\prod_i\norm{f_i}_2 .
\]
If no coordinate has a relation \(\sum_i\epsilon_i k_{ij}(1,i)=0\) with all \(\epsilon_i\in\{-1,1\}\), the constant can be replaced by \(5/16\). If the four-site moment in every coordinate is zero, \(1/4\) suffices.
\end{theorem}
\begin{proof}
Fix a coordinate and suppress \(j\). The variables \(Z_i=S(k_i(x+ih)+b_i)\) are unbiased and pairwise independent. The possible nonconstant moments are the four triples \(\tau_i=\E\prod_{p\ne i}Z_p\) and the quartic \(\rho=\E\prod_i Z_i\). Write \(u_i=k_i(1,i)\) and \(L=\sum_i\Z u_i\), a rank-two lattice. Reducing in \(L/2L\) ensures that the four images \(v_i\) span dimension two even when all ambient coordinates are even. Put \(s=\sum v_i\). Since \(S\) has only odd Fourier harmonics, a nonzero triple omitting \(i\) requires \(v_i=s\), and a nonzero quartic requires \(s=0\). Three triples would leave one zero vector and three equal vectors. Two triples together with a quartic would leave two zero vectors and two equal vectors. Both arrangements contradict spanning. Thus at most two triples occur, and two triples exclude a quartic.

For a nonzero triple, let \((a,b,c)\) be the primitive relation of its three directions. All three coefficients are odd. Its absolute moment is at most \(1/(2|abc|)\). Indeed \(\widehat S(n)=2\sin(\pi n/2)/(\pi n)\) for \(n\ne0\). For \(n,a\) odd, \(\widehat S(an)/\widehat S(n)=\sin(\pi a/2)/a\); the same identity holds for \(b,c\). The remaining series with coefficients \(\widehat S(n)^3\) is a translate of \(S*S*S\), of magnitude at most \(\norm{S*S}_1=1/2\). All series here converge absolutely after multiplication. If a triple has a unit relation, a quartic unit relation cannot coexist: subtract a suitable orientation of the triple relation from the quartic one. At least two common coefficients cancel, leaving a relation on at most two independent directions. The semicircle classification~\cite[Theorem~3.1]{horizontal:profiles} then gives \(|\rho|\le1/4\); always \(|\rho|\le1/3\). In particular a triple and a quartic in the same block have \(\tau^2+\rho^2\le5/16\). For a nonunit triple this also follows from \(|\tau|\le1/6\).

Expand \(B_i\) in the orthonormal Walsh basis, with coefficients \(b_i(S)\), so \(b_i(\varnothing)=0\). In a term of the product expansion declare a coordinate active if its four membership bits do not all vanish. Independent coordinates give the product of their local moments. For an active coordinate \(j\), let \(I_j\) be the intersection of its possible nonzero moment supports. If a coordinate has no such support, it stays inactive and can be first averaged out at each site, decreasing the four norms. Otherwise \(|I_j|\ge2\). Membership at every site in \(I_j\) equals the activity bit, identifying it across those sites.

Fix the active set \(U\). If the possible supports are a triple and a quartic, summing over the one optional bit against \((\tau,\rho)\) costs \((\tau^2+\rho^2)^{1/2}\) by Cauchy--Schwarz. For two triples there are two optional sites and the two local choices are complementary; bound \(|\tau a_0b_1+\tau' a_1b_0|\) by \(\max(|\tau|,|\tau'|)\norm a_2\norm b_2\). For a single possible support its cost is the absolute local moment. These bounds apply to arrays of nonnegative absolute coefficients with all other bits fixed, so the optional bits can be summed one coordinate at a time. In an inactive coordinate the optional bits are fixed to zero; enlarging to their full square sums is harmless. The surviving array at site \(i\) is thus bounded by its \(\ell^2\) norm over all optional bits, indexed by the remaining compulsory bits.

When \(|U|\ge2\) the product of the extracted costs is at most \((\sqrt5/4)^2=5/16\); if all local quartics vanish it is at most \(1/4\). When \(|U|=1\), centring forces all four coefficients to use that coordinate, so the exact cost is \(|\rho_j|\). The empty set contributes zero. After extracting the corresponding uniform constant, sum the arrays over the remaining activity bits. Each bit \(j\) occurs in \(|I_j|\ge2\) arrays. Apply H\"older in that bit with exponent \(|I_j|\) to those arrays and use \(\ell^{|I_j|}\le\ell^2\) for counting measure. Repeating gives the product of the four full square norms. This elementary form of a hypergraph sum inequality is discussed by Friedgut~\cite{horizontal:Friedgut}. Parseval identifies the norms with \(\norm{B_i}_2=\norm{f_i}_2\). One coordinate and the common semicircle give equality for the constant \(1/3\).
\end{proof}

For a concrete failure of independence between blocks, let \(z_0(t)=\operatorname{sgn}\sin(2\pi t)\), \(z_1(t)=\operatorname{sgn}\sin(4\pi t)\). They are independent at one site. Yet \(z_0z_1=S\) almost everywhere, so the product of their two four-site moments as random variables has expectation \(1/3\), whereas the product of the two expectations is \(1/9\). The next section measures the dependence between digits directly.

\section{Binary digits on one circle}\label{horizontal:sec:digits}
Number the binary digits of \(t\in[0,1)\) from its most significant end, with
\(z_j(t)=(-1)^{\lfloor2^{j+1}t\rfloor}\), \(j\ge0\). Endpoints of dyadic intervals can be discarded. For the four sites of a progression, carries connect neighbouring digits. With \(x_j=\{2^jx\},h_j=\{2^jh\}\), put \(c_i^{(j)}=\lfloor x_j+ih_j\rfloor\), \(i=1,2,3\), and \(c_0=0\). In the order displayed, the possible states and their probabilities are
\[
 \mathcal C=(000,001,011,012,111,112,122,123),\qquad
 \pi=(2,1,2,1,1,2,1,2)/12 .
\]
Indeed the inequalities \(c_i\le x+ih<c_i+1\) cut out eight polygons in the unit square. Equivalently, adding independent fair next digits \(a,b\in\{0,1\}\) on the coarse side sends a fine state \(c\) to \(c'_i=\lfloor(a+ib+c_i)/2\rfloor\). These are all the polygonal states: \(c_1\in\{0,1\}\) and each successive increment is zero or one. The matrix of this transition preserves the displayed probability, and its third power has positive entries, as the finite certificate verifies.

For a site mask \(s\subset\{0,1,2,3\}\) put
\[
 (T_s v)(c)=\tfrac14\sum_{a,b=0}^1
        (-1)^{\sum_{i\in s}(a+ib+c_i)}v(c'),\qquad M=T_\varnothing .
\]
The sign represents the chosen coarse digits at these sites. After the coarsest digit the running vector is \(T_{s_0}{\bf1}\); after processing masks through the finest one it is \(T_{s_{m-1}}\cdots T_{s_0}{\bf1}\). Its average against \(\pi\) is the desired joint moment. Chien~\cite{horizontal:Chien} gave a recursion for the two-function Walsh correlation. Yuen~\cite{horizontal:Yuen} obtained matrix recursions for the two-function correlation of Walsh functions at a time shift. Baake and Coons~\cite[Proposition~4.1 and Example~4.8]{horizontal:BC} obtained recursions for higher correlations of the fixed Thue--Morse system. Similar signed recursions over digit carries occur for integer-sequence Gowers norms, for example in Konieczny~\cite[Corollary~2.2]{horizontal:Konieczny}; here the masks may differ at all four sites and at every depth.

\subsection{One unused digit between observations}
Set \(p=(-1)^{c_2},\ q=(-1)^{c_1+c_3},\ R=pq,\ A=\one_{\{000,123\}}\). Direct use of the eight states gives
\[
 Mp=Mq=0,\qquad MR=A,\qquad MA=(1+A)/4 .
\]
Thus \(M^gR=1/3+4^{-(g-1)}(A-1/3)\) for \(g\ge1\), which is nonnegative. Given the endpoints \(u=x,\ v=x+3h\pmod1\), there are three equiprobable steps. Exactly one belongs to \(A\). For \(v\ge u\) the straight interpolation from \(u\) to \(v\) gives state \(000\); for \(v<u\), taking \(h=1+(v-u)/3\) gives state \(123\). In both cases the other two steps have final carry one or two. Hence \(\E(M^gR\mid u,v)=1/3\).

\begin{theorem}\label{horizontal:th:spaced}
Let each centred profile be a function of digits from the same set of indices, with at least \(g\ge1\) unused indices between successive selected indices. Then
\[
 |\Q(f)|\le \tfrac13\norm{f_0}_2\norm{f_3}_2,\qquad
 |\Q(f)|\le\left(\tfrac13+\tfrac{2}{3\cdot4^{g-1}}\right)\prod_i\norm{f_i}_2 .
\]
The first constant is sharp, even for a single common digit.
\end{theorem}
\begin{proof}
Initially take finitely many digits. Condition at each site on its selected finer digits and split off the coarsest selected one as \(B_i=a_i+z b_i\). Then \(a_i\) is centred, \(|a_i|+|b_i|\le1\), and \(\norm{a_i}_2^2+\norm{b_i}_2^2=\norm{B_i}_2^2\). Expansion and averaging in the two coarse digits leaves the masks \(\varnothing,02,13,0123\), weighted by \(1,p,q,R\); each other mask has odd total size or odd sum of its site indices. Across \(g'\ge g\) unused digits the mixed masks vanish. Measured on the remaining fine progression the recursion is therefore
\[
 \Q(B)=\Q(a)+\E\!\left[(M^{g'}R)(c)\prod_i b_i(t_i)\right].
\]
For the endpoint bound, use \(|b_1|,|b_2|\le1\), positivity and the conditional mean given above. Independence of the two endpoints bounds the new term by \(\norm{b_0}_1\norm{b_3}_1/3\). Induction and two-dimensional Cauchy--Schwarz on \(a,b\) give the result. For the four-norm estimate use the maximum of \(M^{g'}R\), bound \(\E\prod_i|b_i(t_i)|\le\prod_i\norm{b_i}_2\) by \eqref{horizontal:eq:continuity}, and sum the \(a,b\) terms by H\"older followed by \(\ell^4\le\ell^2\). With a single digit a centred profile is a multiple of that sign and its four-site moment is \(\langle\pi,R\rangle=1/3\). Centred conditional expectations on increasing finite digit sets converge in \(L^2\), extending the proof to an infinite set.
\end{proof}
For the four-site digit products \(Y_j=\prod_i z_j(x+ih)\), the same identities give
\(\E Y_jY_{j+k}=1/9+(8/9)4^{-k}\) for \(k\ge0\). Indeed \(Y_j=R(c^{(j+1)})\); for \(k\ge1\) use \(\langle\pi,R M^kR\rangle\), \(RA=A\), and \(\langle\pi,A\rangle=\langle\pi,R\rangle=1/3\). For \(k=0\) the square is one.

\subsection{Four characters at arbitrary depth}
A Walsh character is \(W_E=\prod_{j\in E}z_j\) for a finite digit set \(E\). It is centred exactly when \(E\ne\varnothing\).
\begin{theorem}[Finite invariant]\label{horizontal:th:walsh}
For four nonconstant Walsh characters on the circle, with arbitrary finite digit sets,
\(\displaystyle |\Q(W_{E_0},W_{E_1},W_{E_2},W_{E_3})|\le1/3.\)
\end{theorem}
\begin{proof}
The \(16\) digit operators act on eight-dimensional real vectors. The inclusion
\(|T_s v|\le M|v|\) and stationarity of \(\pi\) show that all of them preserve the ball \(B=\{v:\sum_c\pi_c|v_c|\le1/3\}\). Remember in a mask \(m\) which sites have occurred so far. For each mask the supplied table specifies a finite list \(V_m\), empty for unlisted masks, and uses the symmetric body
\(\mathcal P_m=\operatorname{conv}(B\cup V_m\cup(-V_m))\).
The list contains \({\bf1}\) for \(m=0\). Its sizes in mask order \(0,5,7,10,11,13,14,15\) are \(1,1,4,1,8,8,4,14\), using bit \(2^i\) for site \(i\). Here are the complete finite checks; the coordinate table and an integer verifier are in \texttt{checks/walsh\_certificate.py}.
\begin{center}
\begin{tabular}{lr}\toprule
Location of \(T_sv\), for \(v\in V_m\) and any \(s\)&Number\\\midrule
Inside \(B\)&572\\
A signed vertex of \(V_{m\cup s}\)&76\\
A mixture of two signed vertices with weights \(1/4,3/4\)&8\\\midrule
Total&656\\\bottomrule
\end{tabular}
\end{center}
In the table all vertex coordinates are multiplied by 24. In these integer units \(v\) belongs to \(B\) if \(\sum(12\pi_c)|v_c|\le96\). Computing \(4T_s v\) thus uses the bound 384. The maximum of \(|\sum (12\pi_c)v_c|\) at mask \(15\) is 96. These tests and convexity imply \(T_s\mathcal P_m\subseteq\mathcal P_{m\cup s}\). After the last digit, every site has occurred and every vector in \(\mathcal P_{15}\) has absolute mean at most \(96/(12\cdot24)\). The number of digits never enters this induction.
\end{proof}

Multilinearity gives a norm bound \( \tfrac13\prod_i\sum_{E\ne\varnothing}|\widehat f_i(E)|\) for centred, absolutely convergent Walsh expansions. Taking individual contributions in absolute value can lose the full cancellation needed for bounded profiles. For the translated semicircle with values \((-1,-1,-1,1,1,1,1,-1)\) on eight equal intervals,
\[
 f=(-z_0-z_0z_1-z_0z_2+z_0z_1z_2)/2 .
\]
Among the \(4^4\) terms in \(\Q(f,f,f,f)\), the positive terms sum to \(2/3\) and the negative terms to \(-1/3\). Their absolute sum is \(1\), although the average equals \(1/3\). Dropping the spacing in the endpoint bound also fails. On the same grid take \(f_0=f_3=(1,1/2,-1/2,-1,-1,-1/2,1/2,1)\) and let \(f_1=f_2\) be their signs. Appendix~\ref{horizontal:sec:cells} gives \(\Q=25/96\), while \(\norm{f_0}_2\norm{f_3}_2=5/8\).

\appendix
\section{Four pure dyadic layers}\label{horizontal:sec:pure}
A circle profile in one layer factors as \(g_i(2^{k_i}t)\), with \(g_i(t+1/2)=-g_i(t)\). There is a second parity test intrinsic to the four directions. Put \(u_i=2^{k_i}(1,i)\), \(L=\sum_i\Z u_i\), and \(v_i=u_i\bmod 2L\). View the \(u_i\) as characters on the dual torus of \(L\); this change preserves their joint law, since restriction of characters from the original torus is surjective. Any pair of directions remains independent. If \(\sum v_i\ne0\), the average vanishes. Indeed all harmonics of each \(g_i\) are odd. If \(\sum v_i=0\), the four residues span \(L/2L\) of dimension two. They are either two copies of each of two independent nonzero residues, or all four elements of \(L/2L\). To see this, a repeated residue must leave two equal residues, and spanning excludes a zero member in such a pair.

In the paired case \(|\Q|\le\min(1/3,P/2)\). To verify it, choose homomorphisms \(L\to\Z/4\Z\) lifting the two coordinate forms dual to the independent residues. Division by four gives translations \(\alpha,\beta\) on the dual torus. A translation by \(\alpha\) changes one pair of inputs by an odd quarter and the other pair by an even quarter; \(\beta\) exchanges their roles. Set \(a_i=g_i(t_i), b_i=g_i(t_i+1/4)\) at the original arguments \(t_i\). Summing over \(0,\alpha,\beta,\alpha+\beta\) gives
\[
 (a_i a_j+\epsilon b_i b_j)(a_p a_q+\epsilon' b_p b_q)
\]
for fixed signs \(\epsilon,\epsilon'\). Indeed a quarter residue can be written as its parity plus twice a sign bit. At each site at most one translation has odd residue, so the two sign bits add when the translations are composed. Applying \(|u\pm v|\le1\pm uv\) leaves the constant and a signed quartet of the functions \(g_i(t)g_i(t+1/4)\). Each such function factors through doubling as an anti-periodic function of \(2t\). Doubling the original Haar point preserves its law; the directions \(u_i\) can therefore be retained in the next estimate. As in \eqref{horizontal:eq:quarter}, \(4M\le1+M\) for the supremum with these fixed directions, and Cauchy--Schwarz gives \(P/2\).

If all four classes occur, the zero-residue site is unchanged up to sign under both translations. The other three have parities \(01,10,11\). After removal of that first factor, the four monomials have the pattern
\[
 a_1a_2a_3,\qquad a_1b_2b_3,\qquad b_1a_2b_3,\qquad b_1b_2a_3 .
\]
Their coefficient signs have product \(-1\), since only the \(11\) site produces a carry upon composing the two translations. At a vertex of the six-dimensional cube the four signed values have product \(-1\), so the absolute value of their sum is at most two. Multiaffinity extends this bound to the cube. This yields the local bound \(1/2\). A sharper estimate for a progression in this case must also reflect the constraints between its different translated fibres.

\section{Exact integration of step profiles}\label{horizontal:sec:cells}
For four profiles constant on \(n\) equal circle intervals, let \(E,A,B,O\) be the four words at sites \(0,1,2,3\). In middle coordinates write \(nu=a+x,\ nv=b+y\), with \(0\le x,y<1\). The outer cells are indexed by \(2a-b+r,\ 2b-a+s\bmod n\), with \(r=\lfloor2x-y\rfloor,\ s=\lfloor2y-x\rfloor\). Define
\[
 L_{rs}=\sum_{a,b\bmod n}A_a B_b E_{2a-b+r}O_{2b-a+s}.
\]
The polygons in Figure~\ref{horizontal:fig:cells} have areas \(4/12\) for \((0,0)\), \(2/12\) for \((-1,1),(1,-1)\), and \(1/12\) for the four axial neighbours. For instance \((0,0)\) has vertices \((0,0),(2/3,1/3),(1,1),(1/3,2/3)\), of area \(1/3\). Hence
\begin{equation}\label{horizontal:eq:grid}
 12n^2\Q=4L_{00}+2(L_{-1,1}+L_{1,-1})+
 L_{-1,0}+L_{0,-1}+L_{1,0}+L_{0,1}.
\end{equation}
A discrete cyclic progression sum using only grid points would miss the six boundary regions.
\begin{figure}[htbp]\centering
\includegraphics[width=.50\linewidth]{cells.pdf}
\caption{The fractional parts of the two middle positions determine the two outer-cell offsets. Each label is the ordered pair \((r,s)\).}\label{horizontal:fig:cells}
\end{figure}
For \(n=2\), let all words be \((1,-1)\), a translate of \(S\). Then \(L_{rs}=4(-1)^{r+s}\). Inserting the seven weights gives \((4+4-4)/12=1/3\). More generally, taking \(n=2^m\), the maxima over centred real step profiles increase to \(\mh\) by conditional expectation and \eqref{horizontal:eq:continuity}. At each even grid size a maximum is attained by balanced sign words. A vertex of \([-1,1]^n\cap\{\sum f_j=0\}\) has at most one interior coordinate. The sum of \(n-1\) signs is odd, ruling out this last interior coordinate as well. Multilinearity allows the choice of a vertex at each site in turn. Consequently \(\mh=1/3\) is equivalent to the bound \(4n^2\) on the absolute numerator in \eqref{horizontal:eq:grid} for all balanced words on all dyadic grids. Each fixed grid gives a lower bound on the unrestricted supremum.

\subsection{Three characters and a free profile}
There is a finite result in which one profile is allowed to be an arbitrary centred measurable function on the circle. For the other three choose any nonconstant Walsh characters on a common grid of size \(n\in\{2,4,8,16,32,64\}\). For these data \(|\Q|\le1/3\), sharply at every listed size. We give the finite procedure and its analytic justification to specify exactly what the grid restriction covers.

Fixing the free position at \(t\) leaves a conditional kernel \(K(t)\). Its best pairing with a centred unit-bounded function is
\(\inf_b\int|K-b|\). Indeed any \(b\) gives the upper bound; the sign of \(K-b\) at a median, with an appropriate value on a possible level set, has mean zero and attains it. Reflection reduces the four free positions to an endpoint and an interior site. With \(v\) Haar, the arguments at the three fixed sites can be taken to be
\[
 (2v-t,\ v,\ 3v-2t)\quad\hbox{or}\quad
 (v,\ 2t-v,\ 2v-t),
\]
respectively. For the free endpoint take \(t=t_0,v=t_1\), and for the free interior site take \(t=t_1,v=t_2\). The displayed triples use the fixed sites in the orders \(2,1,3\) and \(2,0,3\). At the endpoint the interval boundaries in \(v\) have the forms \(j/n,(t+j/n)/2,(2t+j/n)/3\). At the interior site they have the forms \(j/n,2t-j/n,(t+j/n)/2\). The fixed boundaries \(0,1\) are already covered by the first form. Equating two distinct slopes puts every crossing on the grid \(t=l/L\), with \(L=2n\) at the endpoint and \(L=6n\) at the interior. Hence the kernel is continuous and affine between successive knots. At a knot every \(v\)-boundary lies on the \(12n\) grid, so the average of its \(12n\) midpoint values is the exact integral.

The checker applies a Walsh transform to the resulting three-index array, obtaining all \((n-1)^3\) kernels per type. On each affine piece the trapezoid rule bounds \(\int|K-b|\) above; the first test takes \(b=\int K\). The rows exceeding \(1/3\) by this test are integrated exactly at a median. A crossing of the median between endpoints of signed heights \(a,b\) contributes the mean height \((a^2+b^2)/(2(|a|+|b|))\). All operations for the exceptional rows use rational arithmetic. A separate program cuts the \(v\)-interval at the actual boundaries, records lengths for each triple of cells and compares them with the midpoint computation at every knot on all six grids. It also verifies affine interpolation of those length vectors at three rational interior points of each of the \(1\,008\) knot intervals. Piecewise affinity on the whole interval follows from the boundary argument above.
\begin{center}
\begin{tabular}{rrrr}\toprule
\(n\)&Triples per free-site type&Endpoint exceptions&Interior exceptions\\\midrule
2&1&0&0\\ 4&27&0&0\\ 8&343&4&12\\ 16&3\,375&16&32\\
32&29\,791&32&52\\ 64&250\,047&48&72\\\bottomrule
\end{tabular}
\end{center}
In total \(567\,168\) triples enter the first test and 268 enter the median test. Equality is attained by the common first digit. The arbitrary-depth result of Theorem~\ref{horizontal:th:walsh} requires all four profiles to be characters; the finite result here frees one entire profile.

\paragraph{AI assistance and verification.}
OpenAI language models assisted the mathematical development, drafting, bibliographic comparison, and preparation of the verification programs. The source archive includes the integer invariant, the median computation, and exact checks of the residue projections, cell areas, rational bounds and examples. The finite procedures reported here were run on the supplied inputs. The ergodic disintegration and semicircle classification are used as the published theorems cited in the text.

\clearpage
\endgroup
\end{document}